\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,amscd}
\usepackage{mathrsfs}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{needspace}
\usepackage{hyperref}
\hypersetup{colorlinks,	linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}}
\hypersetup{pdftitle={Cluster R-Matrices and Affine Coenergy},pdfauthor={JiaRui Fei}}
\hypersetup{bookmarksdepth=2}
\numberwithin{equation}{section}
\allowdisplaybreaks

\definecolor{quiverLeft}{RGB}{178,46,51}
\definecolor{quiverSeam}{RGB}{122,55,156}
\definecolor{quiverRight}{RGB}{36,88,160}
\definecolor{quiverBoundary}{RGB}{0,111,66}
\tikzset{
  crystal quiver/.style={font=\small, line width=.5pt},
  q vertex/.style={circle, draw, fill=white, minimum size=5.7mm, inner sep=1.2pt},
  q frozen/.style={rectangle, draw, fill=white, minimum size=5.7mm, inner sep=1.2pt},
  q left/.style={q vertex, fill=red!28},
  q seam/.style={q vertex, fill=quiverSeam!32, double, double distance=.75pt},
  q right/.style={q vertex, fill=blue!22},
  q right frozen/.style={q frozen, fill=quiverRight!33},
  q arrows/.style={-{Stealth[length=1.7mm,width=1.15mm]}, shorten <=.55pt, shorten >=.65pt},
  q left edge/.style={q arrows, draw=quiverLeft},
  q joint edge/.style={q arrows, draw=quiverSeam},
  q right edge/.style={q arrows, draw=quiverRight},
  q boundary edge/.style={q arrows, draw=quiverBoundary}
}

\DeclareMathOperator{\Gr}{Gr}

\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\supp}{supp}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\tw}[2]{{}^{#1}\!#2}
\newcommand{\Sm}{\mathscr B}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\theoremstyle{plain}
\newtheorem*{introA}{Theorem A}
\newtheorem*{introB}{Theorem B}
\newtheorem*{introC}{Theorem C}
\newtheorem*{introD}{Theorem D}
\newtheorem*{introE}{Theorem E}
\begin{document}
\raggedbottom
\title[Cluster $R$-matrices and affine coenergy]{Cluster $R$-Matrices and Affine Coenergy}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No. 12571038).}

\date{}
\dedicatory{}

\begin{abstract}
We construct a cluster $R$-matrix for seeds with reddening sequences and compatible exact boundary pairs. For a finite-type boundary it exchanges the coupled theta bases. For nondegenerate Jacobi-finite realizations we relate the inverse exchange to the switch on presentation weights.

For a connected affine boundary we characterize the exchange by requiring it to send $x\otimes1$ to $1\otimes x$ and $1\otimes y$ to $y\otimes1$. The resulting isomorphisms satisfy the symmetric group relations on seeds and on affinizations. A single dual principal $F$-polynomial gives the local coenergy on all connected components.

The affine degree gained by moving a subset of factors to the front is submodular in the subset. Each local coenergy is the difference between the two sides of a submodular inequality. In a paired chart we express the gain by tropicalizing a single polynomial. The linear terms before and after reflection are the maximum gains with the letters on either side of the partition fixed.

When the reference lies on the side toward which the factor moves, the existence of a shifted polynomial formula for total coenergy reduces to the individual factors. When their intrinsic terms are linear in suitable charts, we give a product formula in every chart. Motion to the front with the reference on the right can violate concavity in type $G_2^{(1)}$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

Can cluster mutations reverse the factors in a tensor product of crystals? In type $A$, Inoue, Lam, and Pylyavskyy~\cite{ILP} constructed cluster $R$-matrices on cylindrical triangular grids and related them to the geometric $R$-matrix for symmetric powers. We study this question for tensor products obtained by gluing seeds along frozen vertices~\cite{Tensor}.

The order of the factors matters. At each glued color the first frozen vertex becomes mutable and the second stays frozen. In suitable charts the two orders give the same mutable exchange matrix. To reverse the factors we must also match the frozen vertices and their incident arrows. A single reddening sequence does this for all colors of a full gluing. In affine type, following one additional frozen vertex through the same mutations records the transfer of affine degree.

Let $\Sigma_1,\Sigma_2$ be skew-symmetrizable ice seeds with polynomial frozen variables. Assume that each seed admits a reddening sequence and that each frozen vertex has a sink chart and an \emph{exact source partner} in the sense of~\cite{FeiTheta}. Raising at a frozen vertex and lowering at its partner are the two crystal operators of one color. Identify the frozen vertices of each factor with a common set $I$ of colors so that the boundary Cartan matrices and the symmetrizing integers agree. Let $p_a$ be the partner permutation of factor $a$. Under these assumptions every connected component of the boundary diagram has finite or affine type~\cite[Theorem~6.8 and Corollary~6.11]{FeiTheta}.

Gluing along every color gives two \emph{full $\tau$-amalgamations}, $\Sigma_{12}=\Sigma_1*\Sigma_2$ and $\Sigma_{21}=\Sigma_2*\Sigma_1$. Both admit reddening sequences by~\cite[Theorem~6.2]{Tensor}. In each order an integral shear $\Phi_{ab}$ identifies the regular tropical points of $\Sigma_{ab}$ with the tensor product of the two crystals in that order~\cite[Theorem~2.3]{Tensor}.

\begin{introA}[Theorem~\ref{thetaR:full}]
In suitable charts a normalized reddening sequence followed by a relabeling gives a cluster isomorphism $R_{12}:\Sigma_{12}\to\Sigma_{21}$. It carries regular theta functions to regular theta functions and intertwines the crystal operators with color permutation $p_2^{-1}$. The composite $R_{21}R_{12}$ is the inverse of the relative Donaldson--Thomas square $\Psi_{12}$ of $\Sigma_{12}$ defined in Section~\ref{thetaR:section}.
\end{introA}

We call $R_{12}$ the \emph{seed $R$-matrix}. Interchanging the factors in the construction and taking the inverse gives a second map $R_{21}^{-1}:\Sigma_{12}\to\Sigma_{21}$. The two agree exactly when $\Psi_{12}$ is the identity. On tensor product crystals the first map acts by $r_{12}=\Phi_{21}R_{12}^{\rm trop}\Phi_{12}^{-1}$, where the superscript denotes the action on tropical points. We write $(x,y)$ and $x\otimes y$ for the same tensor.

\subsection*{The action on the two factors}

We first describe a region on which the first factor passes to the right unchanged. Write $1$ for the \emph{crystal unit}, the point with all coordinates zero. We call each entry of a tensor a \emph{letter}. For a regular tropical point $x$, write $\nu_i(x)$ for the order of vanishing of its theta function along the frozen divisor of color $i$. Let $\epsilon_i(x)$ and $\varphi_i(x)$ be the upper and lower string lengths in this color. Write $\wt_i(x)=\varphi_i(x)-\epsilon_i(x)$ for the corresponding coroot pairing. Adding $\wt(x)$ to a tropical point means adding $\wt_i(x)$ to each frozen coordinate $i$. Let $\psi_2=(\Psi_2^{-1})^{\rm trop}$ be the action of the inverse relative Donaldson--Thomas square of the second factor.

\begin{introB}[Theorem~\ref{thetaR:frozen-cone}]
For regular tropical points $x,y$ of the two factors, we have
\[ \nu_{p_2(i)}(y)\ge\epsilon_i(x)\quad(i\in I)\qquad\Longrightarrow\qquad r_{12}(x,y)=\bigl(\psi_2(y)+\wt(x),x\bigr). \]
The image of this region consists of the regular pairs $(z,x)$ satisfying $\nu_i(z)\ge\varphi_i(x)$ for all $i\in I$.
\end{introB}

Taking $x=1$ gives $r_{12}(1\otimes y)=\psi_2(y)\otimes1$ for every $y$. A single cluster of $\Sigma_{12}$ represents all $1\otimes y$ as $y$ ranges over the monomials of any fixed cluster of the second factor~\cite[Corollary~2.17]{Tensor}. For arbitrary regular points, the image inequalities in Theorem~B say exactly when the pure tensor of the two theta functions belongs to the upper algebra of the reversed gluing in the coordinates of the shear. In that case the pure tensor is itself the glued theta function~\cite[Theorem~2.15 and Proposition~2.16]{Tensor}.

For three factors we must account for the colors after each crossing. Write $\tw pB$ for $B$ with new color $i$ denoting old color $p(i)$. For a factor $A$ with partner permutation $p_A$, the map
\[ \Sm_{A,B}\colon A*B\longrightarrow(\tw{p_A}B)*A \]
uses $R_{BA}^{-1}$ followed by this reindexing on $B$ and by $\Psi_A^{-1}$ on $A$. These maps satisfy the braid relation on the full ice seeds. Crossing one factor with a glued pair in either direction agrees with the two successive crossings (Theorem~\ref{thetaR:triple-braid}). The proof applies Theorem~B on a region containing the generators of a paired chart.

\subsection*{Coupled theta functions and the group case}
Suppose the boundary Cartan matrix has finite type. The algebraic tensor factorization of~\cite[Theorems~3.3 and~4.1]{Tensor} identifies the regular middle algebra of each gluing with the tensor product of the two factor middle algebras. Transporting the regular theta functions to this tensor product gives the \emph{coupled theta basis}. Each basis element has a unique leading pure tensor of greatest right weight, with coefficient one. The seed $R$-matrix carries one coupled basis to the other. It can change the greatest right weight by arbitrarily large amounts. After we identify the colors by $p_2^{-1}$, both shifts $\pm m\alpha_i$ occur for each simple root $\alpha_i$ and each $m\ge1$ (Corollary~\ref{thetaR:weight-shifts}).

For two copies of the double Bruhat seed of a simply connected complex semisimple group $G$, we restore the colors by the same symmetry on both factors. The corrected maps $R_{21}^{-1}$ and $R_{12}$ act on points by $F$ and $F^{-1}$, respectively. If $V=(F^{-1})^*$ denotes transport of functions along $F$, then
\[ F(g,h)=(gh^{-1}g,g),\qquad (Vf)(g,h)=f(h,hg^{-1}h). \]
The map $F$ moves $g$ to the second position and preserves the relative element $g^{-1}h$. These properties determine it. We deduce them from the frozen minors and the left and right actions of $G$ (Theorem~\ref{group:all-types-points}). The first component $gh^{-1}g$ is the operation of the core quandle of $G$~\cite{Bergman}. Its braid relation lifts to the threefold amalgamated seed, including the exterior variables (Corollary~\ref{group:all-types-braid}).

Write $A=\mathcal O(G)$ and let $A^G$ be the algebra of conjugation-invariant functions. For every nonzero integer $m$, the fixed algebra of $V^m$ is $A\otimes_{A^G}A$. The two copies of $A$ are evaluated at $g^{-1}h$ and $hg^{-1}$, respectively. The coupled theta functions fixed individually by $V$ form a basis of this algebra (Theorem~\ref{group:fixed-algebra}).

For quivers with potential, passage between projective and injective presentations gives a \emph{switch} $\mathcal S_{12}$ of the two factors. In the nondegenerate Jacobi-finite realizations of Section~\ref{sec:exact-binary}, negation identifies presentation weights with tropical degrees. Under this identification the switch is $\Sm_{\Sigma_1,\Sigma_2}$ on every regular pair. Theorem~\ref{pres:connected-comparison} proves the corresponding rational identity on independent coefficient tori.

\subsection*{The affine degree}
Suppose the common boundary diagram is connected and affine. The unit now allows us to exchange the original factors without reindexing either crystal. For seeds $X,Y$ let $k=p_Y^{-1}(0)$, where $0$ denotes the affine node. Write $s_i$ for the vertex made mutable by gluing at color $i$. In the charts of Theorem~A let $F_i^\vee$ be the principal $F$-polynomial at the terminal position of the joining vertex $s_i$ in the Langlands dual seed. For the mutable coordinates $v$ of $\Phi_{XY}^{-1}(x,y)$ write
\[ D_i(x,y)=\max_{\alpha\in\supp F_i^\vee}\langle\alpha,v\rangle. \]
The \emph{affinization} has a copy $z^n x$ of each vertex in every integer degree $n$. Raising in color $0$ increases the degree by one. We call the integer transferred from the first factor to the second in an affinized exchange its \emph{local coenergy}.

\begin{introC}[Theorems~\ref{energy:unit-criterion}, \ref{global:top-linear} and~\ref{global:affine-braid}]
There is a unique direct cluster isomorphism $\check R_{XY}:X*Y\to Y*X$ satisfying
\[ \check R_{XY}(x,1)=(1,x),\qquad \check R_{XY}(1,y)=(y,1). \]
Its tropical action is obtained from $r_{XY}$ by automorphisms of the two factors. If $\check R_{XY}(x,y)=(y',x')$, then
\[ z^p x\otimes z^q y\ \longmapsto\ z^{q+H_{XY}(x,y)}y'\otimes z^{p-H_{XY}(x,y)}x',
   \qquad H_{XY}(x,y)=D_k(x,1)-D_k(x,y) \]
intertwines the crystal operators. The local coenergy is nonnegative and vanishes whenever either letter is the unit. The exchanges satisfy the symmetric group relations on the seeds and on the affinizations.
\end{introC}

Theorem~B determines $r_{XY}(1,y)$. To compute $r_{XY}(x,1)$ we compare the splittings of the extremal monomials of the two gluings~\cite[Section~6]{Tensor}. Divisibility at the largest finite weight forces $R_{YX}R_{XY}$ to take each joining variable into the left factor. Counting the vertices still connected to the exterior after deleting the joining variables shows that the composite permutes them. This determines the correction without a choice of widths or highest vertices.

The local rule alone leaves one additive constant on each connected component. We follow two frozen rows through the inverse word to prove that $D_k(x,1)$ is an integral grading in every chart of $X$. Subtracting $D_k(x,y)$ then fixes all these constants at once. The common zeros of the $D_i$ are exactly the pairs in the region of Theorem~B. For such pairs $H_{XY}$ attains its largest value with $x$ fixed.

How much of a polynomial does coenergy determine once we fix the component constants? Fix one chart of each factor. For a pair of regular factor points write $g=(v,z)$ for its degree under the inverse shear, with mutable part $v$ and exterior part $z$. Let $\Omega$ be the set of such $v$.

\begin{introD}[Theorem~\ref{energy:full-reconstruction}]
Let $H$ be an integer-valued function on regular pairs and set $c_j=H(e_j)$, where $e_j$ is the coordinate vector at vertex $j$. There is a polynomial $P$ with nonnegative integral coefficients and constant term one satisfying
\[ H(g)=\langle c,g\rangle+\min\{\langle a,v\rangle:Y^a\text{ occurs in }P\} \]
on all regular pairs if and only if $H(g)-\langle c,g\rangle$ depends only on $v$ and the resulting function $h$ on $\Omega$ is nonpositive, positively homogeneous and superadditive, with first differences $h(v+e_j)-h(v)$ bounded above in each mutable direction. The shift is unique. The first differences determine the vertices of the smallest possible Newton polytope.
\end{introD}

Theorem~D requires no reddening sequence. It concerns functions on pairs of regular factor points and assumes no identification with the regular points of the gluing. If $\Omega$ is the full lattice, the bounds follow from the other conditions and every solution has the same Newton polytope. Both conclusions can fail for connected seeds with boundary of type $A_1^{(1)}$ (Appendix~\ref{app:reconstruction}).

\subsection*{Total coenergy}

Index the factors of a tensor of degree $g$ by their original positions. Moving the factors in a subset $S$ to the front gives them a total gain $C_g(S)$ in affine degree. This gain is independent of the final orders within $S$ and its complement. The submodular inequalities for $C_g$ express precisely the nonnegativity of local coenergy (Corollary~\ref{global:subsets}). In a paired chart the dual principal polynomial at the cut after $S$ gives the gain. Before reflection its linear term is the maximum gain with the letters outside $S$ fixed. After reflection the shift is the maximum gain with the letters in $S$ fixed. Their difference gives the greatest exponent of the polynomial directly from the factor gradings (Theorem~\ref{global:sharp-shift}).

To compute \emph{total coenergy}, we start afresh with the original tensor for each factor and move that factor to the chosen end. We add the local coenergies along its path and evaluate an intrinsic term at its final letter. We then sum over the factors. The intrinsic term pairs the letter with a fixed reference at its grade, as in~\eqref{kr:reference}. For $D_{\rightarrow}$ we move to the right and place the reference on the right. For $D_{\leftarrow}$ we move to the left and place the reference on the left.

We call a sum of an integral linear form in the full degree and the minimum tropicalization of a polynomial in the mutable coordinates a \emph{shifted polynomial formula}. The polynomial must have nonnegative integral coefficients and constant term one. One formula must work at all grades.

\begin{introE}[Theorems~\ref{kr:right-reduction} and~\ref{kr:right-explicit}]
For $D_{\rightarrow}$ and $D_{\leftarrow}$ a shifted polynomial formula exists in every chart of the gluing if and only if one exists in every chart of each factor. For a prescribed paired chart, the same equivalence holds using the original factor charts for $D_{\rightarrow}$ and the charts transported by the automorphisms of Theorem~\ref{kr:right-reduction} for $D_{\leftarrow}$. If each intrinsic term is linear in some factor chart, a product of reflected dual principal $F$-polynomials with nonnegative exponents gives the formula in any starting chart.
\end{introE}

The interaction terms are sums of $C_g(S)$ over singletons or their complements. In each sum the contributions from the initial cuts cancel (Theorem~\ref{global:prefix-cancel}). To prove concavity at fixed grade we adjoin the reference as one more factor at the chosen end. Directions of grade zero transverse to the mutation walls then allow us to compare slopes across grades.

What happens if we move to the front but keep the reference on the right? For this total $D_{\rm front}$, four cluster monomials in a product of two short-node Kirillov--Reshetikhin (KR) crystals of type $G_2^{(1)}$ obstruct concavity in every chart (Proposition~\ref{kr:g2-obstruction}). When the intrinsic terms are linear in suitable charts, Proposition~\ref{kr:total-linear} gives an exact criterion for cancellation in terms of Newton polytopes.

For $\Gr(2,6)$ and $\Gr(3,6)$ we compute the map explicitly. Adjoining two spectral parameters gives a lift of Frieden's geometric $R$-matrix~\cite{FriedenR} and expresses his geometric coenergy as a ratio of cyclic minors (Section~\ref{grass:mixed-section}).

\subsection*{Conventions}
Maps compose from right to left. We list mutations in the order in which we perform them. We transport functions by pullback along the inverse point map, so $F^*=V^{-1}$. On $b\otimes c$ the raising operator of color $i$ acts on $b$ if $\epsilon_i(b)>\varphi_i(c)$ and on $c$ otherwise. A strict crystal map commutes with the crystal operators, including their null values, with any permutation of colors indicated explicitly. We use $\check R_{XY}$ for the affine exchange characterized by the unit identities of Theorem~C. Section~\ref{global:kr-setting} identifies it with the combinatorial $R$-matrix on KR crystals.

For a positive Laurent polynomial, maximum and minimum tropicalization take the maximum and minimum of the pairings with its exponent vectors, respectively. For a subtraction-free quotient we subtract the tropicalization of the denominator from that of the numerator.

\section{Cluster \texorpdfstring{$R$}{R}-matrices for \texorpdfstring{$\tau$}{tau}-amalgamated seeds}
\label{thetaR:section}

A \emph{cluster realization} of a crystal map is a sequence of mutations followed by a relabeling that induces the given map on regular tropical points. We construct a realization of $r_{12}$ by comparing the frozen rows of the two amalgamations. For a partial gluing the same argument identifies certain restrictions of the seeds. Proposition~\ref{thetaR:all-residual-rows} gives the precise condition under which it identifies all frozen rows. We discuss the obstruction from exact partners in Appendix~\ref{app:matching-calculations}.

\subsection{The mutation word and the composite \texorpdfstring{$R_{21}R_{12}$}{R21 R12}}

We work over a field of characteristic zero and follow the conventions of~\cite[Sections~1--2]{Tensor}. Let $\Sigma_a$, $a=1,2$, be skew-symmetrizable ice seeds with sets $F_a$ of frozen vertices. We do not invert frozen variables. In a chart with exchange matrix $B$, row $k$ gives the exchange relation at $k$, and the symmetrizing integers satisfy $B_{ij}d_j=-B_{ji}d_i$. Write $B_{\rm mut}$ for the principal submatrix on the mutable vertices. To compute the $c$-matrix we append an identity matrix below $-B_{\rm mut}^{\mathsf T}$ and mutate in the column convention. The coefficient rows then form the $c$-matrix. Each factor is assumed to admit a \emph{reddening sequence}, a mutation sequence whose terminal $c$-matrix is a negative permutation matrix.

\paragraph{Tropical points and frozen orders.}
An \emph{integral tropical point} is a choice of integer coordinates in every chart, compatible with tropical mutation. We usually specify a point by its coordinate vector in one chart. The \emph{degree} $g(Z)$ of a cluster monomial $Z$ has the exponents of $Z$ as its coordinates in a chart containing $Z$. We write $e_j$ for the coordinate vector at $j$, $[a]_+=\max(a,0)$ and $\mathbb N=\mathbb Z_{\ge0}$. At a mutation in direction $k$ the coordinate $g_k$ changes sign and each $g_j$ with $j\ne k$ increases by $[B_{kj}]_+g_k-B_{kj}[g_k]_+$.

In a fixed chart, adjoin independent principal coefficients and extend the degree by zero in these coordinates. The theta series of the extended degree is the \emph{principal lift}. We call the point \emph{regular} if its lift is a Laurent polynomial and setting the principal coefficients equal to one gives a theta function regular along every frozen divisor. The \emph{frozen order} $\nu_f$ is the order of vanishing along $x_f=0$. In an $f$-source chart, where $B_{fu}\ge0$ for all mutable $u$, this order equals the degree coordinate at $f$~\cite[Section~1]{FeiTheta}. In an $f$-sink chart the inequalities are reversed.

\paragraph{Boundary colors.}
We assume that each frozen vertex $i$ of $\Sigma_a$ has a sink chart and an \emph{exact source partner} $p_a(i)$. The two \emph{boundary monomials} for color $i$ are
\[ M_i^a=\prod_u x_u^{-B_{iu}}\quad\text{in an $i$-sink chart},\qquad N_i^a=\prod_u x_u^{B_{p_a(i),u}}\quad\text{in a $p_a(i)$-source chart}. \]
Here $u$ ranges over the mutable vertices, $x_u$ is the corresponding cluster variable, and $B$ is the matrix in the indicated chart. The monomials $M_i^a$ and $N_i^a$ determine raising and lowering, respectively. Exactness means that in an $i$-sink chart we have $g(N_i^a)=e_i+e_{p_a(i)}-g(M_i^a)$. We call $(i,p_a(i))$ an \emph{exact boundary pair}. The \emph{boundary Cartan matrix} has diagonal entries two. For $i\ne j$ its $(i,j)$-entry is the negative of the greatest exponent of $x_i$ in the expansion of $M_j^a$ in an $i$-sink chart~\cite[Section~2.3]{FeiTheta}. The partner map $p_a$ is injective~\cite[Proposition~4.2]{FeiTheta}. It therefore permutes $F_a$, so every frozen vertex has a source chart.

Identify subsets of $F_1$ and $F_2$ with a common set $I$ of colors on which the boundary Cartan matrices and the symmetrizing integers agree. For $ab=12,21$, denote the $\tau$-amalgamation along $I$ by $\Sigma_{ab}=\Sigma_a*_I\Sigma_b$. We write $\Sigma_{ab}^I$ when the choice of $I$ matters. The left vertex of color $i\in I$ becomes mutable. We denote this \emph{joining vertex} by $s_i$ in either order. We call the frozen vertices of the amalgamation \emph{exterior vertices}. The right exterior vertex of color $j$ is $f_j$ in $\Sigma_{12}$ and $f'_j$ in $\Sigma_{21}$, whether or not $j$ is selected. A \emph{direct cluster isomorphism} identifies two charts by a bijection preserving mutable and frozen vertices, the symmetrizing integers and all exchange entries with at least one mutable index.

For a seed $E$ and a set $A$ of its frozen vertices, the restriction $E|_A$ sets every frozen variable outside $A$ equal to one. For $\Sigma_{ab}|_A$ we may specify $A$ by the colors of the right exterior vertices. Write $p_{ab}(i)$ for the exact source partner of the right vertex of color $i\in I$ in $\Sigma_{ab}$~\cite[Theorem~2.3]{Tensor}. For \emph{full gluing}, $I=F_1=F_2$ and the partner permutations are $p_{12}=p_2p_1$ and $p_{21}=p_1p_2$.

\paragraph{Paired charts and the shear.}
The original mutable vertices of the two factors are the \emph{inner vertices}. Mutating only at these vertices gives the \emph{paired charts}, one for each pair of factor charts. In factor $a$ let $H_i^a$ be the linear form whose value on $e_j$ is the lower string length of $x_j$ in color $i$. On monomials in this chart $H_i^a$ equals $\varphi_i$, since the greatest exponents in a source chart add under multiplication. In a $p_a(i)$-source chart it extracts the coordinate at $p_a(i)$.
The \emph{shear} $\Phi_{12}(z)=(x,y)$ leaves all coordinates unchanged except at the vertices $s_i$, where $x_i=z_{s_i}+H_i^2(y)$. Applying the shear to exponents identifies the glued function field with the product field. We call the resulting coordinates \emph{factor coordinates}. Reversing the factors gives $\Phi_{21}$.
By~\cite[Theorems~2.3 and~6.2]{Tensor}, both amalgamations admit reddening sequences, and the shear identifies their regular tropical points with the tensor product crystals in the selected colors. The partners of these colors may lie outside $I$. We say that a cluster monomial $Z$ of $\Sigma_{12}$ \emph{represents} $x\otimes y$ if $\Phi_{12}(g(Z))=(x,y)$.

\paragraph{Normalized reddening.}
We \emph{normalize} a reddening sequence by relabeling the terminal vertices so that the $c$-matrix becomes $-\Id$. For a principal matrix $B$, write $\Gamma_B$ for the resulting change of mutable degree. The \emph{codegree} of a theta function is its degree in the opposite seed, with exchange matrix $-B$. Let $\eta_B$ denote the change from mutable degree to mutable codegree and let $N(v)=-v$. Write $a_f$ for the row at a frozen vertex $f$ restricted to the mutable columns. Normalized reddening transforms these rows by $T_B=N\Gamma_B N$. For a partner map $p$ we use the identities
\begin{equation}\label{thetaR:dt-data}
 \Gamma_B^{-1}=N\eta_B,\qquad
 \eta_{-B}=\eta_B^{-1},\qquad
 T_B(v)=-v\ (v\geq0),\qquad
 a_{p(i)}=T_B^{-2}a_i .
\end{equation}
For the first identity see~\cite[Section~5.3]{FeiTheta}. The last follows from exactness by~\cite[Corollary~4.4]{FeiTheta}. We also have $d_{p(i)}=d_i$ by~\cite[Theorem~6.8]{FeiTheta}. For a seed $E$ with reddening and exact pairs $i\mapsto p(i)$ for $i\in I$, take two inverse normalized reddening sequences and relabel the frozen vertices by $i\mapsto p(i)$. This gives the \emph{relative Donaldson--Thomas square} $\Psi_E:E|_I\to E|_{p(I)}$~\cite[Section~8.2]{FeiTheta}. Write $\Psi_{ab}$ for the relative square of $\Sigma_{ab}$ at the selected right exterior vertices. For full gluing this is an automorphism.

\begin{theorem}\label{thetaR:full}
In the symmetric charts of~\cite[Lemma~2.4]{Tensor}, one normalized reddening sequence followed by a relabeling gives a direct cluster isomorphism
\begin{equation}\label{thetaR:mixed}
 \Sigma_{12}|_{p_2(I)}\ \longrightarrow\ \Sigma_{21}|_I,\qquad f_{p_2(i)}\longmapsto f'_i\quad(i\in I).
\end{equation}
For full gluing this gives a map $R_{12}:\Sigma_{12}\to \Sigma_{21}$ independent of the choice of factor charts. It takes regular theta
functions to regular theta functions and intertwines raising and
lowering with color permutation $p_2^{-1}$. The map constructed
in reverse order satisfies
\begin{equation}\label{thetaR:round-trip}
 R_{21}R_{12}=\Psi_{12}^{-1},\qquad R_{12}R_{21}=\Psi_{21}^{-1}.
\end{equation}
In particular $R_{21}^{-1}:\Sigma_{12}\to \Sigma_{21}$ has color permutation $p_1$.
\end{theorem}

\begin{proof}
Choose factor charts $t_1,t_2$. Let $\mathcal D_a t_a$ be the chart obtained by normalized reddening in factor $a$ and write $T_a$ for the resulting change of frozen rows. In the symmetric charts
\[ \Sigma_{12}(t_1,\mathcal D_2t_2),\qquad \Sigma_{21}(t_2,\mathcal D_1t_1), \]
both principal matrices are the sum along $I$ of the two completed factor matrices~\cite[Lemma~2.4]{Tensor}. The permutation $P$ exchanging the two sets of inner vertices and fixing each $s_i$ identifies these matrices. If $B$ is the first principal matrix, normalized reddening followed by $P$ acts on mutable degrees by $P\Gamma_B$.

We compare the frozen rows one color at a time. Fix $i\in I$ and choose an $i$-source chart $t_1$ and an $i$-sink chart $t_2$. The row $a_i^1\geq0$ becomes $-a_i^1$ in
$\mathcal D_1t_1$. The row of $p_2(i)$ in $\mathcal D_2t_2$
is $T_2a_{p_2(i)}^2=T_2^{-1}a_i^2=-a_i^2\geq0$.
Thus at $s_i$ we have the paired source chart in $\Sigma_{12}$ and the paired sink chart in $\Sigma_{21}$ of~\cite[Lemma~2.2]{Tensor}. Mutate $s_i$ in both. The rows of $f_{p_2(i)}$ and $f'_i$ on the mutable vertices are now $e_{s_i}$ and $-e_{s_i}$, respectively.
Normalized reddening takes $e_{s_i}$ to $-e_{s_i}$ by~\eqref{thetaR:dt-data}. We explain why we may check the rows in these different charts. Simultaneous mutation of a chart and its normalized successor gives another normalized pair~\cite[proof of (2.6)]{Tensor}. Thus changes of factor charts induce matching inner mutations on the two symmetric charts.

Write $B'=\mu_k B$ and let $m_B$ be degree mutation at $k$. The mutation $r_B=Nm_BN$ of a frozen row is degree mutation for $-B$. Since codegrees are degrees in the opposite seed, $\eta_{B'}m_B=r_B\eta_B$. Using~\eqref{thetaR:dt-data} we obtain
\[ T_{B'}^{-1}r_B=r_BT_B^{-1},\qquad \Gamma_{B'}^{-1}m_B=m_B\Gamma_B^{-1}. \]
The first identity transports the row comparison back through the mutation at $s_i$ and the inner mutations. Thus the same normalized word in the original charts matches every row. The symmetrizing integers determine the reciprocal entries, proving~\eqref{thetaR:mixed}.

For full gluing these are all the frozen rows. The second identity shows that the mutable action is independent of the factor charts. The image of each mutable variable has zero frozen orders. These orders and the mutable degree determine the full degree, hence the variable~\cite[Section~5]{FeiTheta}. This proves independence of the map itself. Naturality of theta functions and of the exact boundary operators under a direct identification gives the action on colors and strings~\cite[Sections~5 and~8]{FeiTheta}.

In the same symmetric charts $R_{21}$ applies normalized reddening with the factors reversed. The composite acts by $\Gamma_B^2$ on mutable degrees and by $p_1^{-1}p_2^{-1}=p_{12}^{-1}$ on the frozen vertices. These are the actions of $\Psi_{12}^{-1}$, so the maps agree on all seed variables. Interchanging the factors gives the second identity of~\eqref{thetaR:round-trip}.
\end{proof}

For partial gluing, \eqref{thetaR:mixed} identifies the restrictions to the selected right vertices whenever $p_2(I)=I$. The reverse construction works whenever $p_1(I)=I$.

Write $\ell_r$ for the unglued left vertex of $\Sigma_{12}$ at $r\in F_1\setminus I$, and $\ell'_h$ for its analogue in $\Sigma_{21}$ at $h\in F_2\setminus I$. Let $C^2=(c^2_{hi})$ be the boundary Cartan matrix of the second factor.

\begin{proposition}\label{thetaR:all-residual-rows}
Under the hypotheses of Theorem~\ref{thetaR:full}, fix its normalized reddening sequence and its identification $P$ of mutable vertices. The resulting identification extends to all frozen rows by a permutation preserving the symmetrizing integers if and only if
\begin{equation}\label{thetaR:no-cut}
 c^2_{hi}=0\qquad(h\in F_2\setminus I,\ i\in I).
\end{equation}
Equivalently, $I$ is a union of connected components of the boundary Cartan diagram of the second factor.
\end{proposition}

\begin{proof}
We work in the symmetric charts of Theorem~\ref{thetaR:full}. As in its proof, we may vary the factor charts for each comparison. We use the attachment formula and the mixed string identity of~\cite[(2.1) and (2.3)]{Tensor}. By skew-symmetrizability, an entry vanishes exactly when its reciprocal entry does.

For $r\in F_1\setminus I$, choose an $r$-source chart $t_1$. The row at $\ell_r$ is nonnegative on the left inner vertices and zero elsewhere. Indeed $b_{s_i,\ell_r}=-g_{t_1}(M_i^1)_r=0$, since in this chart the $r$-coordinate is the frozen order at $r$. Reddening negates the row, and $P$ moves it to the right inner vertices of $\Sigma_{21}$. It agrees there with the row at $f'_r$. In the $r$-sink chart $\mathcal D_1t_1$ the remaining entries agree as well, since
\[ b_{s_i,f'_r}=\delta_{r,p_1(i)}-g_{\mathcal D_1t_1}(N_i^1)_r=\delta_{r,p_1(i)}-(\delta_{ri}+\delta_{r,p_1(i)})=0. \]

Compare the two multisets of frozen rows, each paired with its symmetrizing integer. Cancel the matches just found and those in~\eqref{thetaR:mixed}. This preserves equality of multisets even when rows repeat. The remaining vertices are $f_{p_2(j)}$ in $\Sigma_{12}$ and $\ell'_h$ in $\Sigma_{21}$, with $j,h\in F_2\setminus I$.

For a proposed match choose a $j$-sink chart $t_2$ and write $a_k=B^2_{k,\mathrm{mut}}(t_2)$. By~\eqref{thetaR:dt-data}, the row at $p_2(j)$ in $\mathcal D_2t_2$ is $T_2a_{p_2(j)}=T_2^{-1}a_j=-a_j\ge0$. Thus $p_2(j)$ is a source, and for $i\in I$ we have
\[ b_{s_i,f_{p_2(j)}}=\delta_{ij}-g_{\mathcal D_2t_2}(N_i^2)_{p_2(j)}=0 \]
by frozen order zero. The sequence followed by $P$ gives $a_j$ on the left inner vertices of $\Sigma_{21}$ and zero at every $s_i$.

A match requires $a_h=a_j\le0$, so the same $t_2$ is an $h$-sink chart. The $h$-coordinate of $g_{t_2}(M_i^2)$ is therefore the greatest exponent of $x_h$ in $M_i^2$. By the definition of the boundary Cartan matrix~\cite[Section~1]{Tensor},
\[ 0=b_{s_i,\ell'_h}=-g_{t_2}(M_i^2)_h=c^2_{hi}\qquad(i\in I). \]
Every $h$ occurs in a complete matching, proving~\eqref{thetaR:no-cut}. Conversely, under~\eqref{thetaR:no-cut} we can take $h=j$ for every $j$, since exact partners have the same symmetrizing integer.
\end{proof}

\subsection{The action on the coupled theta basis}\label{thetaR:coupled-section}

For the comparison of coupled bases, assume the common Cartan matrix on $I$ has finite type. For a given cluster isomorphism we can weaken the hypotheses on the frozen vertices. Every frozen vertex must have a source chart, but only the selected vertices need sink charts and exact source partners.

Write $M_a$ for the \emph{regular middle algebra} of the $a$th
factor, spanned by its regular theta functions, and $M_{12},M_{21}$ for
the corresponding algebras of the two amalgamations. By
\cite[Theorems~3.3 and~4.1]{Tensor}, we have
\[ P_{12}:M_1\otimes M_2\xrightarrow{\sim}M_{12},\qquad P_{21}:M_2\otimes M_1\xrightarrow{\sim}M_{21}. \]
These isomorphisms require no rank assumption. It is useful to distinguish $P_{12}$ from $\Phi_{12}$. The shear changes monomial coordinates in a paired chart. In those coordinates the algebra map $P_{12}$ fixes the left factor and acts on the right by a unipotent substitution depending on the left factor~\cite[Theorem~3.3]{Tensor}. Denote the theta functions of a factor and of an amalgamation by $\vartheta^a_x$ and $\vartheta^{ab}_z$, respectively. For regular points $x,y$ in order $12$, the
\emph{coupled theta function} is
$C^{12}_{x,y}=P_{12}^{-1}\vartheta^{12}_{\Phi_{12}^{-1}(x,y)}$.
By the \emph{right weight} of a homogeneous tensor we mean the weight of its second factor. The component of $C^{12}_{x,y}$ of greatest right weight is $\vartheta_x^1\otimes\vartheta_y^2$. All other right weights are strictly lower in the dominance order for $I$. We define $C^{21}_{y',x'}$ in order $21$ in the same way.

Let $D:\Sigma_{12}\to \Sigma_{21}$ be a direct cluster isomorphism carrying the selected
right frozen vertices to their counterparts by a permutation $q$
of $I$ preserving the Cartan matrix and symmetrizing integers.
We denote the forward action on functions by the same letter. Write
\[ r_D=\Phi_{21} D^{\rm trop}\Phi_{12}^{-1},\qquad \mathsf R_D=P_{21}^{-1}D P_{12}. \]

\begin{proposition}\label{thetaR:coupled}
The algebra isomorphism $\mathsf R_D:M_1\otimes M_2\to M_2\otimes M_1$
intertwines the diagonal actions up to $q$ and satisfies
$\mathsf R_D(C^{12}_{x,y})=C^{21}_{r_D(x,y)}$.
Thus the bijection $r_D$ of indexing sets preserves the structure constants of the coupled bases. For full gluing and $D=R_{12}$,
write $r_{12}=r_D$ and $\mathsf R_{12}=\mathsf R_D$. Then
$\mathsf R_{21}\mathsf R_{12}=P_{12}^{-1}\Psi_{12}^{-1}P_{12}$.
\end{proposition}

\begin{proof}
The chart identification transports regular theta functions with
their tropical points. In a sink chart it transports the boundary
monomial and the partial derivative in the selected frozen variable
to those of color $q(i)$. It likewise transports the exact source
partner by uniqueness, hence also the lowering operator. Conjugating
by the two algebraic factorizations gives the assertions about the
bases and actions. The composite follows from~\eqref{thetaR:round-trip}.
\end{proof}

For a triple in finite type, Lemma~\ref{thetaR:adjacent-locality} will identify the adjacent lifts in the algebraic tensor coordinates. Two lifted braid words then agree on the coupled theta basis precisely when they agree on the indexing triples.

\subsection{A formula in terms of frozen orders}

We return to full gluing under the general hypotheses of this section. The crystal unit $1$ corresponds to the zero tropical point. For a regular point $d$ of either factor, let $\nu_i(d)$ be its frozen order at $i$. The upper string length $\epsilon_i(d)$ is the greatest exponent of the frozen variable at $i$ in an $i$-sink chart. The lower string length $\varphi_i(d)$ is the greatest exponent at its partner $p(i)$ in a $p(i)$-source chart~\cite[Theorem~7.2 and Corollary~7.7]{FeiTheta}. In particular,
\[ \nu_i(d)\le\epsilon_i(d),\qquad \nu_{p(i)}(d)\le\varphi_i(d). \]
Write $\wt_i=\varphi_i-\epsilon_i$. For $u\in\mathbb Z^I$, the translation $d\mapsto d+u$ adds $u_i$ to the frozen coordinate at $i$ in every chart. Let $\psi_2=(\Psi_2^{-1})^{\rm trop}$.

\begin{theorem}\label{thetaR:frozen-cone}
For regular points $x,y$ of the first and second factors, respectively, we have
\[ \nu_{p_2(i)}(y)\ge\epsilon_i(x)\quad(i\in I)\qquad\Longrightarrow\qquad r_{12}(x,y)=\bigl(\psi_2(y)+\wt(x),x\bigr). \]
The image of this region consists of the regular pairs $(z,x)$ satisfying $\nu_i(z)\ge\varphi_i(x)$ for every $i$. A regular pair belongs to the image exactly when the principal lift at $\Phi_{21}^{-1}(z,x)$ is independent of all the principal coefficients at the joining vertices in a paired chart. In that case the lift is the product of the two factor lifts in the coordinates obtained by freezing these vertices.

Fix a cluster in each factor. Among the pairs of monomials in these clusters, those satisfying the inequalities correspond under $\Phi_{12}^{-1}$ to all the monomials of a single cluster of $\Sigma_{12}$.
\end{theorem}

\begin{proof}
We first identify the principal lifts on the proposed image. Their codegrees then determine the mutable coordinates of the preimages.

Write $a\rightsquigarrow b$ for a normalized reddening sequence between charts. Choose
\[ \ell\rightsquigarrow\ell'\quad\text{in }\Sigma_1,\qquad t\rightsquigarrow v\rightsquigarrow w\quad\text{in }\Sigma_2. \]
We may prescribe $\ell',w$ since each chart has a predecessor~\cite[Section~2.3]{Tensor}. We use the symmetric charts $(\ell,v)$ and $(t,\ell')$ of Theorem~\ref{thetaR:full}. The map $\psi_2$ reads the coordinates in $w$ as coordinates in $t$, permuting the frozen indices by $p_2^{-1}$.

\emph{Degrees and string lengths.}
For a regular point $d$, denote its coordinates in chart $a$ by $g_a(d)$ and the codegree of its theta function by $c_a(d)$. A bar denotes restriction to mutable coordinates. We write $H_{i,a}$ for the linear form used in the shear in chart $a$.

For $a\rightsquigarrow b$ in a factor with partner permutation $p$, let $G_{ab}$ have as columns the degrees in $a$ of the variables of $b$. The frozen columns are coordinate vectors. The column for a mutable variable $Z_j$ is $-e_j+\xi_j$ with $\xi_j$ supported on the frozen vertices. By~\cite[(2.10)]{Tensor},
\[ (\xi_j)_i=\epsilon_i(Z_j),\qquad (\xi_j)_{p(i)}=H_{i,a}(e_j). \]
Indeed, $H_{i,a}$ vanishes on this column and extracts the $p(i)$-coordinate on the frozen sublattice.

To prove $g_a(d)=G_{ab}c_b(d)$, apply~\cite[Proposition~3.3.12]{QinBases} to the principal lift at $a$, taking $b$ as the reference chart and $a$ as its normalized predecessor. The principal extension has full mutable rank. Projecting away the auxiliary coordinates sends the auxiliary columns to zero and the other columns to those of $G_{ab}$. Degree and codegree project to those of the specialized theta function~\cite[Propositions~1.4 and~1.6]{FeiTheta}. The column formulas now give
\begin{equation}\label{thetaR:swap}
 \bar g_a(d)=-\bar c_b(d),\qquad
 H_{i,a}(g_a(d))=c_b(d)_{p(i)},\qquad
 H_{i,b}(c_b(d))=g_a(d)_i+\wt_i(d).
\end{equation}
For the middle equality, the contribution of each mutable column to $H_{i,a}$ cancels because $H_{i,a}(\xi_j)=(\xi_j)_{p(i)}$. For the last equality use $\varphi_i=\epsilon_i+\wt_i$ on each variable of $b$. The weight is linear and agrees on degree and codegree since it annihilates the mutable exchange rows.

\emph{The image under the shear.}
Set $z=\psi_2(y)+\wt(x)$. Since $\nu_i(z)=\nu_{p_2(i)}(y)+\wt_i(x)$, the proposed map $(x,y)\mapsto(z,x)$ takes the first region bijectively onto the second. The inverse recovers $y=\psi_2^{-1}(z-\wt(x))$. The inequalities ensure regularity in both directions.

For any regular pair $(z,x)$ let $h=\Phi_{21}^{-1}(z,x)$. Apply~\cite[Theorem~2.15 and Proposition~2.16]{Tensor} in the order $21$. The inequalities $\nu_i(z)\ge\varphi_i(x)$ for all $i$ say exactly that $\vartheta_z^2\otimes\vartheta_x^1$ belongs to the upper algebra of $\Sigma_{21}$ in factor coordinates. Equivalently, the principal lift of $h$ is independent of the coefficients at all $s_i$. It is then the product of the two factor lifts. In particular,
\begin{equation}\label{thetaR:factor-codegree}
 c_{(t,\ell')}(h)=\Phi_{21}^{-1}\bigl(c_t(z),c_{\ell'}(x)\bigr).
\end{equation}
Indeed, the two lifts use disjoint sets of principal coefficients. Their componentwise greatest exponents occur together, with zero exponents at the $s_i$-coefficients. The shear fixes all principal coefficients, so the corresponding monomial gives the inverse shear of the two codegrees~\cite[Proposition~1.6]{FeiTheta}.

\emph{Recovering the preimage.}
Now take $z=\psi_2(y)+\wt(x)$ in this region. The inverse square acts on codegrees by the same chart change and frozen permutation as on degrees. By~\eqref{thetaR:factor-codegree} and~\eqref{thetaR:swap} the codegree of $h$ at $s_i$ is
\[ c_w(y)_{p_2(i)}+\wt_i(x)-H_{i,\ell'}(c_{\ell'}(x))=H_{i,v}(g_v(y))-g_\ell(x)_i. \]
By~\eqref{thetaR:dt-data} the inverse map exchanges the two inner vertex sets and negates the mutable codegree. Thus the preimage has coordinate $g_\ell(x)_i-H_{i,v}(g_v(y))$ at $s_i$. Its inner coordinates are $\bar g_\ell(x)$ and $\bar g_v(y)$ by~\eqref{thetaR:swap}. These are precisely the mutable coordinates of $\Phi_{12}^{-1}(x,y)$.

We compare the frozen orders using~\cite[(2.4)]{Tensor}. At $f_{p_2(i)}$ the order of $\Phi_{12}^{-1}(x,y)$ is $\nu_i(x)$ since $\nu_i(x)\le\epsilon_i(x)\le\nu_{p_2(i)}(y)$. At $f'_i$ the order of $h$ is also $\nu_i(x)$. Indeed, for $j=p_1^{-1}(i)$ we have $\nu_i(x)\le\varphi_j(x)\le\nu_j(z)$. The orders therefore agree under $f_{p_2(i)}\mapsto f'_i$. Together with the mutable coordinates they determine the point, since frozen translations commute with mutation.

The assertion about a single cluster follows from~\cite[Corollary~2.17]{Tensor}. The formula also identifies this cluster explicitly. If $x,y$ have exponents $(A,u),(B,n)$ in $\ell',w$, respectively, then $h$ has exponents $(B,k,A;u)$ in $(t,\ell')$, where $k_i=n_{p_2(i)}-\epsilon_i(x)$. Indeed, $H_{i,\ell'}(g_{\ell'}(x))=\varphi_i(x)$. We can prescribe $A,k,B,u$ independently and recover $n$. Thus the desired cluster is the pullback of $(t,\ell')$ by $R_{12}$.
\end{proof}

For $u\in\mathbb N^I$, let $b_a(u)$ be the tropical point of the frozen monomial with exponent $u$ in factor $a$. If $u_i\le v_{p_2(i)}$ for every $i$, the theorem gives
\[ r_{12}\bigl(b_1(u),b_2(v)\bigr)=\bigl(b_2(w),b_1(u)\bigr),\qquad w_i=v_{p_2(i)}-u_i+u_{p_1(i)}. \]
In finite type, Proposition~\ref{thetaR:coupled} identifies the corresponding algebra of coupled functions. For fixed $\ell',w$ as in the proof, the map $P_{21}\mathsf R_{12}$ takes the coupled functions in the cluster calculation to all monomials of the cluster $(t,\ell')$. They therefore form a monomial basis of a polynomial algebra. The frozen pairs alone correspond to the polynomial subalgebra on the $2|I|$ variables at $s_i,f'_i$.

Taking $x=1$ gives $r_{12}(1,y)=(\psi_2(y),1)$ for every regular $y$. In finite type we also have $\mathsf R_{12}(C^{12}_{1,y})=\vartheta^2_{\psi_2(y)}\otimes1$ since $P_{21}$ fixes the left field.

In any type, let $\bar s_i$ denote the variable at $s_i$ in the reversed paired chart. Its pullback $V_i=R_{12}^*\bar s_i$ represents $1$ tensored with the frozen variable of color $p_2(i)$ in the second factor. Indeed, $\Phi_{21}(e_{s_i})=(e_i,0)$, so the unit formula and the inverse shear give, in every paired chart,
\begin{equation}\label{energy:primitive-seam}
 g(V_i)=e_{f_{p_2(i)}}-e_{s_i},\qquad \Phi_{12}(g(V_i))=(0,e_{p_2(i)}).
\end{equation}
Here we use $H_j^2(e_{p_2(i)})=\delta_{ij}$. The variables $V_i$ all lie in the same cluster, and their orders at every exterior divisor vanish.

\begin{corollary}\label{thetaR:weight-shifts}
In finite type let $q=p_2^{-1}$. For a coupled theta function $C$,
let $\lambda$ and $\lambda'$ be the greatest right weights of $C$ and
$\mathsf R_{12}(C)$, respectively. As $C$ varies, the difference
$\lambda'-q\lambda$ takes both values $\pm m\alpha_{q(i)}$ for each
$i\in I$ and $m\ge1$. In particular, the isomorphism does not preserve the filtration by right weight,
even after the permutation of colors.
\end{corollary}

\begin{proof}
Take $v_j=m$ for every $j$. The frozen monomial $b_2(v)$ has
upper and lower string lengths $m$ in each color, hence weight zero.
Starting from $(1,b_2(v))$, raise or lower $m$ times in color $i$.
The right weights become $m\alpha_i$ and $-m\alpha_i$, respectively.
Both images have right factor $1$, hence right weight zero.
Proposition~\ref{thetaR:coupled} and the leading term of the coupled
basis give the result.
\end{proof}

\subsection{Tropical maps and the permutation of the frozen vertices}
\label{trop:seed-directions}\label{trop:frozen-test}

For full gluing, the two maps $R_{12},R_{21}^{-1}:\Sigma_{12}\to\Sigma_{21}$ induce the following maps on tensor product crystals.
\begin{equation}\label{trop:two-directions}
\begin{aligned}
 r_{12}&=\Phi_{21} R_{12}^{\mathrm{trop}}\Phi_{12}^{-1},\\
 r_{21}^{-1}&=\Phi_{21}(R_{21}^{-1})^{\mathrm{trop}}\Phi_{12}^{-1}.
\end{aligned}
\end{equation}
The first sends color $i$ to $p_2^{-1}(i)$, the second to $p_1(i)$. By~\eqref{thetaR:round-trip}, the intermediate shears cancel in the composite
$r_{21}r_{12}=\Phi_{12}(\Psi_{12}^{-1})^{\mathrm{trop}}\Phi_{12}^{-1}$.
Thus the two maps in~\eqref{trop:two-directions} agree at a tensor precisely when the right-hand side fixes it.

To compute $r_{12}(x,y)$, start with $\Phi_{12}^{-1}(x,y)$ and use inner mutations to reach the symmetric paired chart of Theorem~\ref{thetaR:full}. Apply its normalized word and relabeling, then use inner mutations to reach the chosen paired chart in order $21$. At every step use the degree mutation rule of Section~\ref{thetaR:section} on all coordinates, including the frozen ones. Finally apply $\Phi_{21}$. For $r_{21}^{-1}$ reverse the construction of $r_{21}$. Both maps are integral piecewise linear on the full lattice. Section~\ref{group:sl2} illustrates the color correction for $r_{21}^{-1}$.

The string lengths of the frozen variables give a necessary condition for a cluster realization with a prescribed action on colors. As before, $f_i,f'_i$ are the exterior vertices of $\Sigma_{12},\Sigma_{21}$, respectively.

\begin{proposition}\label{prop:exact-frozen-obstruction}
Let $r$ be a strict crystal isomorphism between the regular tropical points of the two full amalgamations, with color permutation $q$. If $r$ sends every exterior coordinate vector to a vector supported on the exterior vertices, then $r(e_{f_j})=e_{f'_{q(j)}}$ and $q\,p_{12}=p_{21}\,q$. In particular, a cluster realization with $q=\operatorname{Id}$ requires $p_1p_2=p_2p_1$.
\end{proposition}
\begin{proof}
Mutation leaves a degree vector supported on the exterior vertices unchanged. In the sink chart for color $i$, its coordinate at $f_i$ is therefore its upper string length. Those lengths for $r(e_{f_j})$ form the coordinate vector at $q(j)$, so $r(e_{f_j})=e_{f'_{q(j)}}$. The lower string of a frozen variable of color $j$ has length one in color $p^{-1}(j)$, where $p$ is the partner of the amalgamation. Comparing these strings for $p_{12}$ and $p_{21}$ gives the conjugation equation. A cluster realization acts on the exterior lattice by its terminal relabeling, so it satisfies the hypothesis.
\end{proof}

Equivalently, $p_2q$ commutes with $p_{12}$, so $q$ belongs to the coset $p_2^{-1}\operatorname{Cent}_{\operatorname{Sym}(I)}(p_{12})$.
The two maps in~\eqref{trop:two-directions} give $q=p_2^{-1}$ and $q=p_1$. For the group seed, $p_1=p_2$ is an involution. For the Grassmannians in Example~\ref{grass:mixed-exchange}, the partners rotate the six colors by $-2$ and $-3$. In both cases the partners commute, and composing $R_{12}$ with a symmetry of $\Sigma_{21}$ restores the original colors.

\subsection{Threefold amalgamations and the braid relation}
\label{thetaR:triple}

Suppose $\Sigma_1,\Sigma_2,\Sigma_3$ have the same boundary colors, Cartan matrix and symmetrizing integers, and that every boundary color has an exact source partner. We use full $\tau$-amalgamations. Assume that the three factors admit reddening sequences. Theorem~6.2 of~\cite{Tensor} gives reddening for all intermediate gluings in every order. The partner permutations of $\Sigma_{12},\Sigma_{23}$ are $p_{12}=p_2p_1$ and $p_{23}=p_3p_2$ by~\cite[Theorem~2.3]{Tensor}.

Write $\Sigma_{123}$ for the threefold amalgamation. In the original vertex coordinates the extended exchange matrix and the shear are independent of parenthesization~\cite[Theorem~5.3]{Tensor}.

\begin{lemma}\label{thetaR:adjacent-locality}
Let $D$ be a direct cluster isomorphism from an adjacent pair to any other glued pair with the same exterior colors. If $D$ fixes the exterior colors, it lifts to the threefold gluing. In tensor coordinates the lift acts by $r_D$ on the pair and fixes the remaining factor. In finite type the same holds for $\mathsf R_D$ in the algebraic tensor coordinates.
\end{lemma}
\begin{proof}
Group the adjacent pair as one factor. Theorem~5.3 of~\cite{Tensor} applied to $D$ and the identity on the remaining factor gives the lift and its action on tropical points. In finite type, Theorem~5.6 of~\cite{Tensor} intertwines the lift with the tensor product of the two algebra maps. Conjugating $D$ by the factorizations of the pair gives $\mathsf R_D$.
\end{proof}

Write $A,B,C$ for the three factors and their regular tropical crystals. Let $p,q$ be the partners of $A,B$, respectively. Products of permutations act from right to left.

Write $\tw pB$ for the same seed with color $i$ now denoting the original color $p(i)$, and $\tw py$ for $y$ with this convention. Write $(p^*u)_i=u_{p(i)}$ for an indexed vector. Thus $\tw s{(\tw pB)}=\tw{ps}B$, the partner of $\tw pB$ is $p^{-1}qp$, and the weight of $\tw py$ is $p^*\wt(y)$. The permutation $p$ preserves the boundary data since the relative Donaldson--Thomas square $\Psi_A$ induces it.

Let $r_{BA}$ be the tensor map of Theorem~\ref{thetaR:full} in order $BA$. We use the same symbol $\Sm_{A,B}$ for the following map on pairs and its seed lift.
\[ \Sm_{A,B}(x,y)=(\tw py',(\Psi_A^{-1})^{\rm trop}x'),\qquad (y',x')=r_{BA}^{-1}(x,y). \]
This is a color-preserving direct cluster isomorphism $A*B\to(\tw pB)*A$. Indeed, the inverse word has color permutation $p$. Reindex both factors of $B*A$ by $p$ and then apply the identity on $\tw pB$ and $\Psi_A^{-1}\colon\tw pA\to A$. The common color map is now the identity, so Theorem~5.3 of~\cite{Tensor} gives both the seed map and its lift to any adjacent pair.

For an integral vector $u$, $x-u$ denotes subtraction from the frozen coordinates. Write $\nu,\epsilon,\varphi$ for frozen orders and upper and lower string lengths, with $\wt=\varphi-\epsilon$. Inequalities of vectors are componentwise. The image assertion and inverse formula of Theorem~\ref{thetaR:frozen-cone} in order $BA$ give
\begin{equation}\label{thetaR:twisted-rule}
 \nu(x)\ge\varphi(y)\quad\Longrightarrow\quad
 \Sm_{A,B}(x,y)=(\tw py,x-\wt(y)).
\end{equation}
Indeed, on this region $r_{BA}^{-1}$ gives $(y,\Psi_A^{\rm trop}(x-\wt(y)))$.

\begin{theorem}\label{thetaR:triple-braid}
For any three factors $A,B,C$, the two adjacent words $121$ and $212$ formed from $\Sm$ give the same direct cluster isomorphism
\[ A*B*C\longrightarrow (\tw{qp}C)*(\tw pB)*A. \]
Here $1$ and $2$ exchange positions $(1,2)$ and $(2,3)$ with their current color indexing. Moreover
\[
\begin{aligned}
 \Sm_{A,B*C}&=(\Id_{\tw pB}*\Sm_{A,C})(\Sm_{A,B}*\Id_C),\\
 \Sm_{A*B,C}&=(\Sm_{A,\tw qC}*\Id_B)(\Id_A*\Sm_{B,C}).
\end{aligned}
\]
We identify $\tw p{(B*C)}$ with $(\tw pB)*(\tw pC)$ by reindexing the joining vertices as well as the exterior ones. The stars between maps denote lifts to the adjoining factors.
\end{theorem}

\begin{proof}
It suffices to compare the two braid words and the two sides of each product identity on the region
\begin{equation}\label{thetaR:triple-cone}
 \nu(x)\ge\varphi(y),\qquad \nu(y)\ge\varphi(z).
\end{equation}
Indeed, it contains the degrees of all generators in the reference paired chart, including the exterior variables. For a monomial in this chart, write its nonnegative exponents as $(\ell_1,\ell_2,\ell_3)$ in the original vertex sets. The shear of Theorem~5.3 of~\cite{Tensor} gives
\[ x=\ell_1+\iota_1\varphi(y),\qquad y=\ell_2+\iota_2\varphi(z),\qquad z=\ell_3. \]
Here $\iota_a$ embeds a vector in the frozen positions of factor $a$. This follows successively from the right, since the linear forms of the shear give the lower lengths on chart monomials. The $\ell_a$ are nonnegative, so frozen divisibility gives~\eqref{thetaR:triple-cone}. The full degree of the image of a generator determines its theta function, since a direct cluster map takes that generator to a cluster variable or a frozen variable. Equality on these degrees therefore gives equality on the generators of the function field.

For a frozen translation in $B$ we have
\[ \nu(y-u)=\nu(y)-u,\qquad \varphi(y-u)=\varphi(y)-q^*u,\qquad
 \wt(y-u)=\wt(y)-q^*u+u . \]
These follow from the source and sink formulas. Set $v=\wt(y)$ and $w=\wt(z)$. For the word $121$, the first crossing gives $(\tw py,x-v,z)$. The next one is allowed by~\eqref{thetaR:twisted-rule} since
\[ \nu(x-v)\ge\epsilon(y)\ge\nu(y)\ge\varphi(z). \]
This gives $(\tw py,\tw pz,x-v-w)$. The last crossing is allowed by $p^*\nu(y)\ge p^*\varphi(z)$. Since $p(p^{-1}qp)=qp$, the result is
\[ \bigl(\tw{qp}z,\tw p{(y-w)},x-v-w\bigr). \]

For the word $212$, first obtain $(x,\tw qz,y-w)$. We have
\[ \nu(x)\ge\varphi(y)\ge q^*\nu(y)\ge q^*\varphi(z), \]
so the next step gives $(\tw{qp}z,x-q^*w,y-w)$. Now
$\nu(x-q^*w)\ge\varphi(y)-q^*w=\varphi(y-w)$. The final right entry is $x-q^*w-\wt(y-w)=x-v-w$, proving the braid relation.

For the two product identities, $\varphi(y,z)=\varphi(y)$ on~\eqref{thetaR:triple-cone}, since $\epsilon(y)\ge\varphi(z)$. Since $\wt(y,z)=v+w$, the single crossing $\Sm_{A,B*C}$ gives $(\tw py,\tw pz,x-v-w)$, as does $12$. By~\cite[(2.4)]{Tensor} we also have $\nu_i(x,y)=\min\{\nu_{q^{-1}i}(x),\nu_i(y)\}=\nu_i(y)$ there. Subtracting $w$ from the exterior coordinates of $A*B$ subtracts $q^*w$ from $x$ and $w$ from $y$ by the shear. Since the partner of $A*B$ is $qp$, the map $\Sm_{A*B,C}$ agrees with $21$. The generator argument above proves both identities on seeds.
\end{proof}

\begin{corollary}\label{thetaR:fixed-braid}
For each ordered pair choose a direct automorphism $d_{B,A}$ of $B$ with color permutation $p_A^{-1}$, where $p_A$ denotes the partner of $A$. Then
\[ T_{A,B}=(d_{B,A}^{\rm trop}\times(\Psi_A^{-1})^{\rm trop})\, r_{BA}^{-1} \]
lifts to a color-preserving cluster isomorphism $A*B\to B*A$. On $A*B*C$ these maps satisfy the braid relation if and only if $d_{C,B}$ and $d_{C,A}$ commute on $C$. In particular, for repeated copies of any one seed we may take every $d$ to be its inverse relative square.
\end{corollary}

\begin{proof}
The two factor automorphisms induce the same permutation, so Theorem~5.3 of~\cite{Tensor} applies. On the region in~\eqref{thetaR:twisted-rule} the new formula is $(d_{B,A}^{\rm trop}y,x-\wt(y))$. The map $d_{B,A}^{\rm trop}$ acts on the string lengths, orders and weights by $p^*$ and takes a frozen translation by $u$ to one by $p^*u$. Thus all inequalities in the preceding proof still hold. Omitting tropicalization superscripts, the two results on~\eqref{thetaR:triple-cone} are
\[ \bigl(d_{C,B}d_{C,A}z,d_{B,A}(y-w),x-v-w\bigr),\qquad \bigl(d_{C,A}d_{C,B}z,d_{B,A}(y-w),x-v-w\bigr). \]
This proves sufficiency. Conversely, for any regular $z$, choose $y$ and then $x$ to be sufficiently large frozen monomials. Equality of the first entries gives commutation on all regular $z$, in particular on the degrees of all initial generators of $C$.
\end{proof}

\section{Geometric and representation-theoretic interpretations}\label{group:section}

Let $G$ be a simply connected complex semisimple group with a fixed pinning. Gluing two copies of its double Bruhat seed in the two possible orders gives two coupled theta bases of $\mathcal O(G\times G)$. We show that, after correcting the colors, $R_{21}^{-1}$ acts on points by $(g,h)\mapsto(gh^{-1}g,g)$. Among maps equivariant for simultaneous left and right translation, two properties determine it. It moves $g$ to the second position and preserves the principal minors of $hg^{-1}$. We use the formula to establish the braid relation on the threefold amalgamation and to compute the fixed algebra.

The decomposition of $G$ into simply connected simple factors~\cite[Chapter~24, (155)]{MilneAG} gives a disjoint union of double Bruhat seeds. Gluing and the color correction respect this decomposition. In particular we can compute the map one simple factor at a time. We give the mutation sequence for $\mathrm{SL}_2$ in Section~\ref{group:sl2}.

\subsection{Exterior minors and the group \texorpdfstring{$R$}{R}-matrix}
\label{thetaR:group}

Let $H$ be the pinned maximal torus, $W$ its Weyl group and $w_0$ the longest element of $W$. Index the simple roots $\alpha_i$ and fundamental weights $\omega_i$ by $I_G$. On each copy of $A=\mathcal O(G)$ we take the double Bruhat seed $\Sigma_G=\Sigma(w_0,w_0)$ of~\cite{GroupBFZ} and keep the frozen variables polynomial. In the notation for generalized minors of~\cite{GroupFZ}, they are
\[ L_i=\Delta_{\omega_i,w_0\omega_i},\qquad R_i=\Delta_{w_0\omega_i,\omega_i}\qquad (i\in I_G). \]
Write $J=\{L_i,R_i:i\in I_G\}$ for the set of boundary colors and define $i^*$ by $w_0\alpha_i=-\alpha_{i^*}$. We glue along $J$, identifying the corresponding minors. Denote the resulting seeds by $\Sigma_{12}$ and $\Sigma_{21}$, and the two copies of $A$ by $A_1$ and $A_2$.

\paragraph{The boundary derivations of the double Bruhat seed.}
We verify the hypotheses of Theorem~\ref{thetaR:full}. Weng's cluster Donaldson--Thomas transformation gives a reddening sequence for the mutable matrix~\cite[Theorem~1.1]{WengDT}. This conclusion is independent of the overall sign convention. Indeed, if the terminal $c$-matrix is $-P$ and the terminal exchange matrix is $B_t$, the reverse word starting at $-B_t$ has $c$-matrix $-P^{-1}$ by~\cite[Theorem~1.2, (1.12)]{NZ}. The terminal mutable matrix agrees with the initial one up to permutation.

Write $E_i,F_i$ for the pinned Chevalley generators and $r_i$ for the simple reflection of color $i$. A double reduced word interleaves a negative and a positive reduced word for $w_0$. The occurrences of $i$ with either sign divide the word into intervals. Choose a cut in such an interval. Read the negative letters before the cut from left to right and the positive letters after it from right to left. Let $u$ and $v$, respectively, be the products of the corresponding simple reflections in these orders. The chamber minor of color $i$ is $\Delta_{u\omega_i,v\omega_i}$~\cite[Section~2]{GroupBFZ}. All these charts are related by mutations at mutable vertices~\cite[Propositions~3.7 and~3.25]{GroupSW}.

Let $\partial_X^{\rm L}$ and $\partial_X^{\rm R}$ denote differentiation at $t=0$ along $\exp(tX)g$ and $g\exp(tX)$, respectively. Choose the sign of the exchange matrix so that $L_i$ is a sink for a word beginning with $-i$. The exchange rule~\cite[Definitions~2.2 and~2.3]{GroupBFZ} gives a single mutable neighbor of multiplicity one at each of the four ends below. The corresponding boundary derivations are
\[
\begin{array}{c|cc}
 &\text{sink chart and derivation}&\text{source chart and derivation}\\ \hline
 L_i & \text{first letter }-i,\ \partial^{\rm L}_{E_i}
     & \text{first letter }+i,\ \partial^{\rm R}_{E_{i^*}}\\
 R_i & \text{last letter }+i,\ \partial^{\rm R}_{F_i}
     & \text{last letter }-i,\ \partial^{\rm L}_{F_{i^*}}
\end{array}
\]

For the first entry, $\partial^{\rm L}_{E_i}$ takes $L_i$ to the adjacent chamber minor $\Delta_{r_i\omega_i,w_0\omega_i}$. It kills the remaining variables. Indeed, a nonempty negative prefix $u$ begins with $r_i$, so $u^{-1}\alpha_i<0$ and precomposition of the extremal covector with $E_i$ gives zero. For the empty prefix, only $\omega_i$ pairs positively with $\alpha_i^\vee$. At a final $-i$, every earlier negative prefix $u$ is a prefix of $w_0r_i$, so $u^{-1}\alpha_{i^*}>0$. Thus $\partial^{\rm L}_{F_{i^*}}$ kills the earlier minors and takes $R_i$ to $\Delta_{w_0r_i\omega_i,\omega_i}$. Applying the same root-string argument to the reversed positive suffix on the vector index gives the two right derivatives.

It follows that the sink derivations at $L_i$ and $R_i$ form Chevalley triples with the source derivations at $R_{i^*}$ and $L_{i^*}$, respectively. The pairs are exact by~\cite[Theorem~6.5]{FeiTheta}. The two translation actions commute, and the coroot pairings within each action are those of $G$. Thus the boundary Cartan matrix is $C_G\oplus C_G$, where $C_G$ is the Cartan matrix of $G$.

\begin{proposition}\label{thetaR:group-exchange}
The seed $R$-matrix $R_{12}:\Sigma_{12}\to\Sigma_{21}$ of Theorem~\ref{thetaR:full} induces the same involution $p$ on the exterior vertices and the boundary colors, given by $p(L_i)=R_{i^*}$ and $p(R_i)=L_{i^*}$. In each order the coupled theta functions form a basis of the entire tensor product. The algebra isomorphism
\[ \mathsf R_{12}=P_{21}^{-1}R_{12}P_{12}: A_1\otimes A_2\longrightarrow A_2\otimes A_1 \]
takes one basis to the other by $r_{12}=\Phi_{21}R_{12}^{\rm trop}\Phi_{12}^{-1}$, and
$\mathsf R_{21}\mathsf R_{12}=P_{12}^{-1}\Psi_{12}^{-1}P_{12}$.
In particular, if $e_c$ denotes the tropical point of a boundary minor, then $r_{12}(e_{p(c)},e_c)=(e_c,e_{p(c)})$.
\end{proposition}

\begin{proof}
The boundary calculation above gives the partner permutation $p$. By Theorem~\ref{thetaR:full}, the color permutation of $R_{12}$ is $p^{-1}=p$.

By~\cite[Theorem~B.1]{GroupQY} applied to each simple factor, the upper cluster algebra with polynomial frozen variables is $A$. The extended exchange matrix has full row rank in our convention of mutable rows~\cite[Proposition~2.6]{GroupBFZ}. Together with reddening, this gives a theta basis after inverting the frozen variables~\cite[Proposition~1.3]{FeiTheta}. The theta functions of nonnegative order along every frozen divisor form a basis of $A$~\cite[Lemma~1.1 and Remark~1.2]{FeiTheta}. Thus $\operatorname{Mid}(\Sigma_G)=A$.

Theorem~3.3 of~\cite{Tensor} identifies both the middle and the upper algebra of each amalgamation with the full tensor product. Proposition~\ref{thetaR:coupled} gives the action on the bases and the formula for the composite. For the last assertion, apply the two shears to $R_{12}(f_c)=f'_{p(c)}$, using $\Phi_{12}(e_{f_c})=(e_{p(c)},e_c)$ and $\Phi_{21}(e_{f'_{p(c)}})=(e_c,e_{p(c)})$.
\end{proof}

\begin{corollary}
\label{group:color-correction}
Let $t$ be the Chevalley transposition for the chosen pinning and $\delta$ the pinned diagram automorphism $i\mapsto i^*$. For $\tau=\delta\circ t$, both $(\tau\times\tau)R_{12}$ and $(\tau\times\tau)R_{21}^{-1}$ preserve the colors.
\end{corollary}
\begin{proof}
By~\cite[Proposition~2.7]{GroupFZ}, transposition interchanges the
indices of each pinned generalized minor. It identifies the seed of
$(i_1,\ldots,i_m)$ with that of $(-i_m,\ldots,-i_1)$, including
the frozen minors~\cite[Propositions~3.9 and~3.27]{GroupSW}.
The pinned automorphism $\delta$ permutes the simple roots by $i\mapsto i^*$ and commutes with $t$. Thus $\tau$ interchanges $L_i$ and $R_{i^*}$. Applying this involution to both factors preserves the identification of colors and the boundary monomials in the attachment formula. The shear commutes with this simultaneous relabeling. Conjugation by $\tau\times\tau$ permutes the defining equations of the unipotent substitution, so uniqueness in~\cite[Theorem~3.3]{Tensor} identifies the correction in product coordinates with the factorwise action of $\tau$. Since both $R_{12}$ and $R_{21}^{-1}$ act on colors by $p$, the two corrected maps preserve all colors.
\end{proof}

\subsection{Determination of the point map}
\label{group:uniform}

Identify the two copies of $G$ by their pinnings. In either order we write $(g,h)$ with $g$ in the first position. Let $U=\mathsf R_{21}^{-1}$ be the action of $R_{21}^{-1}$ on functions in tensor coordinates. We write $\tau$ also for pullback by the pinned anti-involution. The corrected action on functions is $V=(\tau\times\tau)U$. The point map $F$ satisfies $(Vf)(F(g,h))=f(g,h)$, and the crystal map $v_{\rm cr}$ sends $(x,y)$ to $(z,d)$ when $V(C^{12}_{x,y})=C^{21}_{z,d}$. The principal minor $D_i=\Delta_{\omega_i,\omega_i}$ restricts to the character $\omega_i$ on $H$.

We use the following consequence of the Peter--Weyl decomposition. An algebra map from $\mathcal O(G^m)$ to a $G\times G$-algebra, equivariant for simultaneous left and right translation, is determined by the images of $D_i(g_a)$ for all $i$ and all positions $a$. Indeed, the two-sided translates of $D_i(g_a)$ span the matrix coefficients of the fundamental module $V_{\omega_i}$ at position $a$. Every simple module occurs in a tensor product of fundamental modules, since its highest weight is a sum of fundamental weights. Thus the translates generate the entire coordinate ring.

\begin{lemma}\label{group:left-transfer}
For every $a\in\mathcal O(G)$ and every crystal element $x$, we have
\[ V(a\otimes1)=1\otimes a,\qquad v_{\rm cr}(x,1)=(1,x). \]
\end{lemma}
\begin{proof}
The unit formula in Theorem~\ref{thetaR:frozen-cone} in order $21$ takes the set of pairs $(1,x)$ bijectively onto the pairs $(x,1)$. After inversion and color correction we therefore have $v_{\rm cr}(x,1)=(1,\gamma(x))$ for a strict color-preserving automorphism $\gamma$ of the factor crystal. The Peter--Weyl decomposition of $A$ is multiplicity-free for $G\times G$. Consequently each highest weight occurs in just one crystal component. The map $\gamma$ preserves string lengths and hence weights, so it fixes each highest vertex and, by strictness, every vertex.

For the function identity choose a double word with all positive letters before the negative ones. The chart contains all $D_i$ at the cut between the two sequences. We claim
\[ C^{12}_{D_i,1}=D_i\otimes1,\qquad C^{21}_{1,D_i}=1\otimes D_i, \]
where a minor in a subscript denotes its crystal element. The first equality holds because the algebraic tensor factorization fixes the left field. For the second, the lower unipotent subgroup fixes the highest-weight coordinate functional and the upper unipotent subgroup fixes the highest vector of $V_{\omega_i}$. Thus the lower string lengths of $D_i$ vanish and the unipotent substitution of~\cite[Lemma~3.7]{Tensor} fixes $D_i$. The inverse shear therefore places the minor in the second factor without a monomial multiplier, proving the claim.

It follows that $V(D_i\otimes1)=1\otimes D_i$. By Proposition~\ref{thetaR:coupled}, $V$ intertwines the diagonal Chevalley actions. Since the root subgroups generate $G$, the maps $a\mapsto V(a\otimes1)$ and $a\mapsto1\otimes a$ are equivariant for simultaneous left and right translation. Their agreement on the $D_i$ proves equality on $A$.
\end{proof}

\paragraph{Principal minors in the second factor.}
For a dominant integral weight $\lambda=\sum_i m_i\omega_i$ write $D^\lambda=\prod_iD_i^{m_i}$ and $\lambda^*=\sum_i m_i\omega_{i^*}$. Theorem~\ref{thetaR:frozen-cone} gives
\[ v_{\rm cr}(1,D^\lambda)=\left(D^{\lambda^*},\prod_i(L_iR_i)^{m_i}\right). \]
Indeed the minors $D_i$ occur in one chart. Their lower string lengths vanish as in the proof of Lemma~\ref{group:left-transfer}. On $D_i$, both $\partial^{\rm L}_{E_j}$ and $\partial^{\rm R}_{F_j}$ have string length $\langle\omega_i,\alpha_j^\vee\rangle=\delta_{ij}$ by the $\mathfrak{sl}_2$-string through the highest weight. These lengths add on products. Thus $D^\lambda$ has upper string vector $u$ with $u_{L_i}=u_{R_i}=m_i$ and weight $-u$. The frozen monomial with exponent $pu$, where $(pu)_{p(j)}=u_j$, has order $u_j$ at $p(j)$. In order $21$ the theorem therefore gives
\[ r_{21}(D^\lambda,b_1(pu))=(1,D^\lambda), \]
since the inverse square takes the frozen exponent $pu$ to $u$. Applying $\tau$ to both factors of the preimage gives the formula. In particular, for $\mathrm{SL}_3$ we obtain
\[ v_{\rm cr}(1,D_1)=(D_2,L_1R_1),\qquad v_{\rm cr}(1,D_2)=(D_1,L_2R_2). \]
\begin{proposition}
\label{group:all-types-exteriors}
Let $\rho^\vee$ be the half-sum of positive coroots and set
$\zeta_i=(-1)^{\langle\omega_i,2\rho^\vee\rangle}$.
In the pinned generalized-minor convention the exterior generators are
\begin{equation}\label{group:relative-minors}
 f_{L_i}(g,h)=\zeta_i D_i(hg^{-1}),\qquad
 f_{R_i}(g,h)=\zeta_i D_i(g^{-1}h).
\end{equation}
\end{proposition}
\begin{proof}
It suffices to compute $f_{L_i}$, since simultaneous Chevalley transposition interchanges $L_i$ and $R_i$ and fixes $D_i$. The partner of each color in the amalgamation is itself, since $p^2=1$. In the respective sink and source charts both boundary derivations of color $R_j$ therefore kill $f_{L_i}$ for every $j$. The right root subgroups generate $G$, so $f_{L_i}$ is invariant under simultaneous right translation. In particular $f_{L_i}(g,h)=\ell(hg^{-1})$ with $\ell(m)=f_{L_i}(1,m)$.

Choose a highest vector $v_i^+$ and its normalized highest-weight
coordinate functional $\xi_i^+$ in $V_{\omega_i}$, and set
$v_i^-=\dot w_0v_i^+$ for the pinned Weyl representative.
Thus $L_i(h)=\xi_i^+(hv_i^-)$. Under the shear the exterior variable $f_{L_i}$ corresponds to $R_{i^*}(g)L_i(h)$. The algebraic factorization $P_{12}^{-1}$ then replaces $h$ by $n_-(g)h n_+(g)$, where $n_-(g)$ and $n_+(g)$ belong to the lower and upper unipotent subgroups, respectively~\cite[Theorem~3.3 and Lemma~3.7]{Tensor}. Fix generic $g$ and set $h=mg$. Since $\xi_i^+n_-=\xi_i^+$, we get
\[ \ell(m)=\xi_i^+(mv),\qquad v=R_{i^*}(g)\,g n_+(g)v_i^-. \]
The simultaneous left torus weight of $f_{L_i}$ is $w_0\omega_{i^*}+\omega_i=0$, so $\ell$ is invariant under conjugation by $H$. By irreducibility, the map $v\mapsto[m\mapsto\xi_i^+(mv)]$ is injective. Consequently $v$ lies in the one-dimensional $\omega_i$-weight space and $\ell$ is a scalar multiple of $D_i$.

Write $\ell=c_iD_i$. To determine $c_i$, compare the coefficient
of $L_i(h)$ on the two sides of $f_{L_i}(g,h)=c_iD_i(hg^{-1})$,
using a weight basis of $V_{\omega_i}$ containing $v_i^\pm$.
The lowest component of $n_+(g)v_i^-$ is $v_i^-$, while that of
$g^{-1}v_i^+$ is $R_i(g^{-1})v_i^-$. Thus
$R_{i^*}(g)=c_iR_i(g^{-1})$ for generic $g$, and hence for
every $g$ by regularity. Choose $t_0=(2\rho^\vee)(\sqrt{-1})\in H$, so $\alpha_j(t_0)=-1$ for every simple root. By~\cite[(2.2) and (2.25)]{GroupFZ} the anti-involution $g^\iota=t_0g^{-1}t_0^{-1}$ satisfies $R_{i^*}(g)=R_i(g^\iota)$. Therefore $c_i=(w_0\omega_i-\omega_i)(t_0)=\zeta_i$, using $w_0^{-1}\rho^\vee=-\rho^\vee$. Transposition gives the formula for $f_{R_i}$.
\end{proof}

\begin{theorem}
\label{group:all-types-points}
After the color correction of Corollary~\ref{group:color-correction}, the point maps of $R_{21}^{-1}$ and $R_{12}$ are, respectively,
\[ F(g,h)=(gh^{-1}g,g),\qquad F^{-1}(g,h)=(h,hg^{-1}h). \]
Both satisfy the braid relation on $G^3$. For nontrivial $G$ the uncorrected point map $(\tau\times\tau)F$ has infinite order and fails the braid relation.
\end{theorem}
\begin{proof}
Write $F(g,h)=(g',h')$. For each $a\in\mathcal O(G)$,
Lemma~\ref{group:left-transfer} gives $a(h')=a(g)$, so $h'=g$.
Define $\psi(x)$ by $F(1,x)=(\psi(x),1)$. Simultaneous right
equivariance gives $g'=\psi(hg^{-1})g$. Simultaneous left
equivariance then gives $\psi(kxk^{-1})=k\psi(x)k^{-1}$.
It suffices to determine $\psi$ on $H$. For $x\in H$, conjugation equivariance gives $\psi(x)\in Z_G(H)=H$. The corrected map fixes each exterior variable by Corollary~\ref{group:color-correction}. Evaluating~\eqref{group:relative-minors} at $(1,x)$ and its image $(\psi(x),1)$ gives
\[ \omega_i(\psi(x)^{-1})=\omega_i(x) \qquad(i\in I_G). \]
The fundamental weights form a basis of $X^*(H)$ because $G$
is simply connected. Hence $\psi(x)=x^{-1}$ on $H$. Equivariance
and density of regular semisimple elements extend this equality to
$G$, giving $F(g,h)=(gh^{-1}g,g)$. Solving for $g,h$ gives
$F^{-1}(g',h')=(h',h'(g')^{-1}h')$.
Simultaneous $\tau$ commutes with $F$, because reversing the
product $gh^{-1}g$ interchanges its two equal outer factors.
After identifying the two copies of $G$ by position, the point map
of $R_{12}$ is the inverse of that of $R_{21}^{-1}$. Since $\tau\times\tau$
is an involution commuting with $F$, the point map of
$(\tau\times\tau)R_{12}$ is $F^{-1}$.

On $G^3$, let $F_{12}$ and $F_{23}$ act by $F$ on the first and last two factors, respectively. Both $F_{12}F_{23}F_{12}$ and $F_{23}F_{12}F_{23}$ send $(g,h,k)$ to
$(gh^{-1}kh^{-1}g,\ gh^{-1}g,\ g)$.
This proves the braid relation for $F$ and, by inversion, for $F^{-1}$.
In the relative coordinates $(g,x)=(g,g^{-1}h)$ the map is
$(g,x)\mapsto(gx^{-1},x)$. Thus
$F^n(g,h)=(gx^{-n},gx^{1-n})$ for every $n\in\mathbb Z$.
The square of the uncorrected map is $F^2$, of infinite order already on a positive-dimensional torus. To test the braid relation for the uncorrected map, evaluate the two composites at $(x,1,1)$. Their first coordinates are $x^2\tau(x)^{-2}x^2$ and $\tau(x)^2$. For $x=x_i(u)$ in a pinned simple root subgroup, the derivatives at $u=0$ are $4E_i-2F_{i^*}$ and $2F_{i^*}$, where $E_i,F_i$ denote the positive and negative Chevalley generators. They differ in their positive root components.
\end{proof}

\paragraph{Characterization by the relative coproduct.}
Write $A=\mathcal O(G)$, $(\Delta_A f)(g,h)=f(gh)$ and
$(S_A f)(g)=f(g^{-1})$. For the iterated coproduct write
$(\Delta_A\otimes\Id)\Delta_A f=\sum f_{(1)}\otimes f_{(2)}\otimes f_{(3)}$.
In the function convention $V=(F^{-1})^*$,
Theorem~\ref{group:all-types-points} gives
\[
 \begin{aligned}
 V(a\otimes b)&=\sum S_A(b_{(2)})\otimes a\,b_{(1)}b_{(3)},\\
 V^{-1}(a\otimes b)&=\sum b\,a_{(1)}a_{(3)}\otimes S_A(a_{(2)}).
 \end{aligned}
\]
Indeed, evaluation at $(g,h)$ gives $a(h)b(hg^{-1}h)$ and
$a(gh^{-1}g)b(g)$, respectively. There is also a characterization
using just one coproduct. Set $j=(S_A\otimes\Id)\Delta_A$, so
$j(f)(g,h)=f(g^{-1}h)$. Then $V$ is the unique algebra
automorphism of $A\otimes A$ satisfying
\[ V(a\otimes1)=1\otimes a,\qquad Vj(f)=j(f). \]
The second identity follows from $h^{-1}(hg^{-1}h)=g^{-1}h$.
For uniqueness, the algebra map $a\otimes f\mapsto(a\otimes1)j(f)$ is the pullback of $(g,h)\mapsto(g,g^{-1}h)$, with inverse on points $(g,x)\mapsto(g,gx)$. Thus the two identities determine $V$ on the entire coordinate ring. We may equally use the functions of $hg^{-1}$, since $(hg^{-1}h)h^{-1}=hg^{-1}$ and $h=(hg^{-1})g$. The principal minors of these two relative elements give the exterior functions up to the signs in~\eqref{group:relative-minors}. Theorem~\ref{group:fixed-algebra} shows that the regular functions of the two relative elements together generate the fixed algebra.

\begin{corollary}
\label{group:all-types-braid}
For every simply connected complex semisimple group $G$, the two adjacent lifts of $(\tau\times\tau)R_{21}^{-1}$ satisfy the braid relation on the threefold amalgamated seed, including its exterior variables. The same holds for $(\tau\times\tau)R_{12}$.
\end{corollary}
\begin{proof}
By Lemma~\ref{thetaR:adjacent-locality}, in the algebraic tensor coordinates the two adjacent lifts act on points by $F\times\Id$ and $\Id\times F$. The braid relation on $G^3$ from Theorem~\ref{group:all-types-points} thus gives equality on every seed variable. Taking inverses proves the second assertion.
\end{proof}

\subsection{The flip and the fixed algebra}
\label{ss:algebraic-R-rings}\label{group:birational-comparison}

We first compare the seed map with the ordinary flip in a general gluing. Write $A_a,A_{ab}$ for the upper cluster algebras of $\Sigma_a,\Sigma_{ab}$, respectively, and suppose we have algebraic tensor factorizations $P_{ab}:A_a\otimes A_b\to A_{ab}$ in both orders. In the setting of Section~\ref{thetaR:coupled-section} each $P_{ab}$ restricts to the corresponding isomorphism of regular middle algebras.

The flip defines an isomorphism
$\mathbf E_{12}:\operatorname{Spec} A_{12}\to\operatorname{Spec} A_{21}$ with
\[ \mathbf E_{12}^*=P_{12}\operatorname{flip}P_{21}^{-1},\qquad \mathbf E_{12}^{-1}=\mathbf E_{21}. \]
It preserves the total grading and interchanges the two summands of each diagonal raising derivation. Hence $\mathbf E_{12}^*$ respects both structures whenever the factorizations do. If the actions are integrable and the factorizations preserve the simple coroot weights, the decomposition into finite $\mathfrak{sl}_2$-strings shows that $\mathbf E_{12}^*$ also intertwines the lowering operators.

When the selected Cartan matrix has finite type, Theorem~3.3 of~\cite{Tensor} supplies both factorizations. For the affine gluing of two $\Gr(2,4)$ seeds in~\cite[Example~3.2]{Tensor}, even a field embedding intertwining the raising derivations is impossible. Indeed, a Lie polynomial in the raising derivations vanishes on the product field but acts nontrivially on the glued field. The latter field would be algebraic over the image, since the fields have equal transcendence degree. In characteristic zero a derivation vanishing on the image must then vanish everywhere.

Return to the group case and write $x=g^{-1}h$. Compare the flip $E(g,h)=(h,g)$ with the corrected point map $F$ of Theorem~\ref{group:all-types-points}.
In coordinates $(g,x)$, their actions are
\[ E(g,x)=(gx,x^{-1}),\qquad F(g,x)=(gx^{-1},x),\qquad F^{-1}(g,x)=(gx,x). \]
Thus $EFE=F^{-1}$, and each pair of maps agrees exactly when
$x^2=1$. Such $x$ are semisimple. Their conjugacy classes are indexed by $H[2]/W$, where $H[2]=\{t\in H:t^2=1\}$~\cite{MilneAG}.

On functions, $E^*j(f)=j(S_A f)$, while $V=(F^{-1})^*$ fixes $j(f)$. Together the functions of $x$ and $gxg^{-1}$ generate the fixed algebra.

\begin{theorem}\label{group:fixed-algebra}
Let $G$ be a complex simply connected semisimple group. Write
$A=\mathcal O(G)$ and let $A^G$ be its algebra of regular class
functions. For every nonzero integer $m$ there is an algebra isomorphism
\[ A\otimes_{A^G}A \ \longrightarrow\ (A\otimes A)^{V^m},\qquad a\otimes b\ \longmapsto\ a(g^{-1}h)\,b(hg^{-1}). \]
Its Krull dimension is $2\dim G-\operatorname{rank}G$. For nontrivial $G$, the functions of either relative element alone form a proper subalgebra. The coupled theta functions fixed individually by $V$ form a basis of the fixed algebra.
\end{theorem}
\begin{proof}
Write $x=g^{-1}h$ and $y=hg^{-1}=gxg^{-1}$. Let $\chi:G\to G/\!/G$ be the conjugation quotient. Consider
\[ Z=G\times_{G/\!/G}G,\qquad \pi:G^2\longrightarrow Z,\qquad (g,h)\longmapsto(x,y). \]
The map $F$ fixes both $x$ and $y$, so every pullback from $Z$ is invariant. For the converse we first determine the rational invariants. To descend regular functions we will also need the regular nonsemisimple conjugacy classes.

\emph{Normality of the fiber product.}

Let $r=\operatorname{rank}G$ and $d=\dim G$. The fundamental
characters give coordinates on $G/\!/G=\mathbb A^r$. Each fiber of
$\chi$ is irreducible of dimension $d-r$ and contains one regular
conjugacy class whose complement has codimension at least two.
The differential of $\chi$ has rank $r$ at every regular element
\cite[Theorems~6.1, 6.11 and~8.1]{SteinbergRegular}.
Thus the open set $Z^\circ$ of pairs of regular elements in $Z$
is the image of $(g,x)\mapsto(x,gxg^{-1})$ with $x$ regular. It is irreducible and smooth of dimension $2d-r$. The fiber dimensions above give $\dim(Z\setminus Z^\circ)\le 2d-r-2$. The $r$ equations $\chi_i(x)=\chi_i(y)$ in $G^2$ force every component of $Z$ to have dimension at least $2d-r$. Hence $Z^\circ$ is dense, $\pi$ is dominant and $Z$ is irreducible. The defining equations have the expected codimension, so $Z$ is a local complete intersection. It is regular in codimension one by the same dimension bound. Serre's criterion gives normality.

\emph{Rational invariants.}
Over an algebraic closure of $\mathbb C(Z)$, the generic fiber of
$\pi$ is a coset of the torus $Z_G(x)$. Indeed $x$ is regular semisimple there, and the possible $g$ are exactly the conjugators from $x$ to $y$.
On this coset $V^m$ on functions is pullback by $g\mapsto gx^m$.
Conjugate $x$ into $H$. Its image in $H/W$ is generic, so it lies on no proper closed subset of $H$ defined over $\mathbb C$, since $H\to H/W$ is finite. In particular no nonzero character of $H$ takes the value one at $x^m$. The powers of $x^m$ are therefore Zariski dense in the torus. An invariant rational function is constant on the geometric generic fiber. As this fiber is geometrically integral, $\mathbb C(Z)$ is algebraically closed in $\mathbb C(G^2)$, so $\mathbb C(G^2)^{V^m}=\pi^*\mathbb C(Z)$.

\emph{Descent of regular functions.}
Over $Z^\circ$ the map $\pi$ is smooth and surjective. Indeed, varying $x$ realizes every first tangent coordinate. Varying $g$ then supplies the tangent space to the conjugacy class of $y$, which equals $\ker d\chi_y$ by the rank formula. Thus a rational function whose pullback is regular is regular on $Z^\circ$ by faithfully flat descent. It extends to $Z$ by normality and the codimension bound. This proves the assertion since $\mathcal O(Z)=A\otimes_{A^G}A$.

For the basis assertion, identify the two copies of $G$ by their pinnings. By Proposition~\ref{thetaR:coupled} and Corollary~\ref{group:color-correction}, the exchange followed by $\tau\times\tau$ permutes the coupled theta basis. Thus the support of any $V$-invariant function is a finite union of finite orbits. Each basis element in such an orbit is fixed by some positive power of $V$. Since all nonzero powers have the same fixed algebra, $V$ fixes that basis element.
\end{proof}

The two relative subalgebras intersect in the class functions.
Indeed, if $a(x)=b(gxg^{-1})$ for every $g,x$, setting
$g=1$ gives $a=b$, and varying $g$ gives conjugation invariance.

The fixed points of $F^m$ are precisely the pairs with $x^m=1$.

\subsection{The rank-one chart}
\label{group:sl2}\label{thetaR:braid}\label{ss:alg-R-fork}

For $G=\mathrm{SL}_2$, write $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
The seed $b\to a\leftarrow c$ has exchange relation $ad=1+bc$ and partner permutation $p(b)=c$, $p(c)=b$. Its two chart rings with polynomial frozen variables intersect in $\mathcal O(\mathrm{SL}_2)$. Indeed, Laurentness in $d$ requires the coefficient of each negative power $a^{-k}$ to be divisible by $(1+bc)^k$. Transposition $t$ realizes $p$.
In the chart with mutable variable $a$, the degree $(u,m,n)$, with $u\in\mathbb Z$ and $m,n\ge0$, represents $a^{[u]_+}d^{[-u]_+}b^mc^n$.

Index $b,c$ by $1,2$, so $p=(12)$. Write $L,R$ for the inner
vertices of the two factors and $\ell,r$ for their variables.
We use $s_i,f_i$ for both the vertices and their variables.
The initial arrows are $R\to s_i\to L$ and $s_i\to f_{p(i)}\to R$ for $i=1,2$, by~\cite[(2.1)]{Tensor}.

\begin{proposition}
\label{thetaR:group-matrix}\label{thetaR:group-orbit}
\label{group:sl2-braid}\label{thetaR:fork-braid}\label{prop:regular-fork-R}
For $U=\mathsf R_{21}^{-1}$, the point map $F_U$ with $F_U^*=U^{-1}$ is
$F_U(g,h)=\big((gh^{-1}g)^{\mathsf T},g^{\mathsf T}\big)$.
The corrected map $V=(t\times t)U$ satisfies the braid relation on the threefold amalgamation. Its cluster realization mutates $R,s_1,s_2,R$ in this order, then interchanges $s_1,s_2$ and fixes the exterior vertices. The pullback of the reversed chart $(r',\ell',s'_1,s'_2,f'_1,f'_2)$ is $(w,\ell,v_2,v_1,f_1,f_2)$, where
\[ y=\frac{s_1s_2+f_1f_2}{r},\qquad v_i=\frac{\ell y+f_i}{s_i},\qquad w=\frac{1+v_1v_2}{y}. \]
The induced isomorphism of upper cluster algebras with polynomial frozen variables is positive in both directions.
\end{proposition}

\begin{proof}
The point formula and the braid relation follow from Theorem~\ref{group:all-types-points} and Corollary~\ref{group:all-types-braid}. To compute $R_{21}$, first mutate $L$ in the reversed order to reach the symmetric chart. There $L,R,s_1,s_2$ is a sink reddening sequence. Mutating $R$ returns to the original chart of $\Sigma_{12}$. The two initial mutations at $L$ cancel. We invert the remaining sequence and commute the mutations at $s_1,s_2$ to obtain $R,s_1,s_2,R$. The exterior transposition in Theorem~\ref{thetaR:full} cancels that of $t\times t$, leaving the transposition of $s_1,s_2$.

The three exchanges give $ry=s_1s_2+f_1f_2$, $s_iv_i=\ell y+f_i$ and $yw=1+v_1v_2$. The inverse is subtraction-free as well.
\end{proof}

In product coordinates the two exterior functions are
$c\otimes b-d\otimes a$ and $b\otimes c-d\otimes a$.
They follow from \eqref{group:relative-minors} and have leading
terms $c\otimes b$ and $b\otimes c$ in the right-weight filtration.
For factor degrees $((m,t_1,t_2),(n,z_1,z_2))$, $\Phi_{12}^{-1}$ gives
$(m,n,t_1-z_2,t_2-z_1,z_1,z_2)$.

In the order $L,R,s_1,s_2,f_1,f_2$, suppose the four mutations give
$(u',v',\sigma_1,\sigma_2,z'_1,z'_2)$.
We interchange $s_1,s_2$, list the inner vertices in the order $R,L$,
and apply $\Phi_{21}$ to obtain
\[ \big((v',\sigma_2+z'_2,\sigma_1+z'_1),\ (u',z'_1,z'_2)\big). \]
For instance, the initial degree of $(1,c)$ is $(0,0,-1,0,0,1)$. Only the second and fourth mutations change the degree, giving first $(-1,-1,1,0,0,1)$ and then $(-1,1,0,-1,0,1)$. Thus $v_{\rm cr}(1,c)=(a,cd)$, whereas the crystal commutor of~\cite{HeK} sends $(1,c)$ to $(c,1)$.

\subsection{The switch on presentation weights}\label{sec:exact-binary}
Projective and injective presentations give two factorizations of the same amalgamated crystal. Passing from one to the other reverses the factors after duality. We first describe the resulting switch without assuming reddening. We then identify its positive rational lift with the action of the inverse seed word on independent coefficients, up to the relative square of the first factor.

\subsubsection{Reversing the factors}\label{trop:presentation-switch}

We work with right modules over an algebraically closed field of characteristic zero, following~\cite[Section~1]{QPAmalgamation}. We write weights and dimension vectors as row vectors. For a projective presentation $P_1\to P_0$, the \emph{projective weight} is the multiplicity vector of $P_0$ minus that of $P_1$ in the basis of indecomposable projectives. For an injective presentation $I^0\to I^1$, the \emph{injective weight} is the multiplicity vector of $I^0$ minus that of $I^1$. A projective weight is \emph{$\mu$-supported} if the cokernel of a general presentation of that weight vanishes at all frozen vertices. The dual condition uses the kernel of a general injective presentation.

Take the full $\tau$-amalgamation along the common frozen set $I$, with the potential of~\cite[Sections~1.1--1.3]{QPAmalgamation}. Assume that the factors and $\Sigma_{12}$ are Jacobi-finite, including the frozen vertices. In each factor the boundary representations $E_i^{(a)}$ and dual boundary representations $E_i^{*,(a)}$ form reachable \emph{$\tau$-exact pairs},
\[ \tau_a^{-1}E_i^{(a)}\simeq E_{p_a(i)}^{*,(a)}, \]
where $\tau_a$ denotes Auslander--Reiten translation. We assume the admissibility hypotheses of~\cite[Theorem~4.4 and Proposition~A.1]{QPAmalgamation}. Thus the mutations taking these representations to frozen simples and the auxiliary mutations to negative simples are admissible in both the factors and the amalgamation. The partner permutation is $p_{12}=p_2p_1$~\cite[Proposition~4.2]{QPAmalgamation}.

Let $D_{12},E_{12}$ have rows indexed by factor $2$ and columns by factor $1$. Their only possibly nonzero columns are those at $s_i$, given respectively by $(\dim E_{p_2(i)}^{*,(2)})^{\mathsf T}$ and $(\dim E_i^{(2)})^{\mathsf T}$, including frozen coordinates. The \emph{projective} and \emph{injective shears} are
\[ \phi_{12}(x,y)=(x+yD_{12},y),\qquad \check\phi_{12}(x,y)=(x+yE_{12},y). \]
We use the same conventions in reverse order when the hypotheses hold there. The projective shear identifies the $\mu$-supported presentation crystal with the ordered tensor product~\cite[Theorems~1.8 and~4.4]{QPAmalgamation}. We use the canonical gradings on the factors and transport their sum by this shear. Write $\rho_{a,i},\lambda_{a,i}$ for the upper and lower string lengths of factor $a$.

For $Z=1,2,12$, write $\mathcal B_Z$ and $\check{\mathcal B}_Z$ for the $\mu$-supported projective and injective weights of $\Sigma_Z$ with its potential. We use the same notation for $Z=21$ when we impose the hypotheses in reverse order. Let $\mathbf d_Z(\delta)$ be the dimension vector of the cokernel of a general presentation of weight $\delta$. With $B_Z$ the full signed arrow matrix, including the frozen columns, the \emph{index conversion} from projective to injective weights is $\vee_Z(\delta)=\delta+\mathbf d_Z(\delta)B_Z$.
Duality identifies the injective weights with the projective weights of
the opposite quiver with potential. Under this identification,
$\vee_Z$ interchanges raising in color $i$ with lowering in color
$p_Z(i)$~\cite[Section~6.1]{FeiI}.
The injective shear $\check\phi_{12}$ identifies $\check{\mathcal B}_{12}$
with $\check{\mathcal B}_1\times\check{\mathcal B}_2$. The opposite
crystal operator at exterior vertex $p_2(k)$ acts by the tensor rule with color $k$ on the left and $p_2(k)$ on the right~\cite[Proposition~A.1]{QPAmalgamation}. For a permutation $q$ of $I$, let ${}^q\mathcal B$ denote the crystal in which color $i$ acts as the original color $q(i)$.

For factor $a$, let $\tau_{\mu,a}$ denote decorated Auslander--Reiten translation over the mutable Jacobian algebra and let $V_{a,i}$ be the decorated representation extracted at $i$ as in~\cite[Section~1]{QPAmalgamation}. The partner permutation preserves the Cartan matrix since $\tau_{\mu,a}^{-2}$ preserves the symmetrized extension pairing. By~\cite[Lemma~6.9]{FeiI}, a $\mu$-supported weight is determined by its mutable weight $u$ and frozen decoration $\mathbf c\ge0$. Its coordinate at $i$ is $-\mathsf e(V_{a,i},u)-c_i$, where $\mathsf e$ is the generic dimension of the $\mathsf E$-space. In these coordinates the correction we need is
\[ C_a(u,\mathbf c)=(\tau_{\mu,a}^{-2}u,p_a\mathbf c),\qquad (p_a\mathbf c)_{p_a(i)}=c_i. \]
\begin{theorem}\label{thm:exact-twisted-R}
Let $\operatorname{flip}(x,y)=(y,x)$. There is a strict crystal
isomorphism
\begin{equation}\label{trop:two-shears}
\begin{aligned}
 \mathcal S_{12}&:\mathcal B_1\otimes\mathcal B_2 \longrightarrow {}^{p_1}\mathcal B_2\otimes\mathcal B_1, \\
 \mathcal S_{12}&=(\vee_2^{-1}\times\vee_1^{-1})\, \operatorname{flip}\, \check\phi_{12}\, \vee_{12}\, \phi_{12}^{-1} .
\end{aligned}
\end{equation}
The map $\widehat{\mathcal S}_{12}=(\Id\times C_1)\mathcal S_{12}$ then has color permutation $p_1$ on both factors. If $p_1=p_2^m$, the isomorphism $(C_2^{-m}\times\Id)\mathcal S_{12}$ preserves all colors.
\end{theorem}
\begin{proof}
Apply the raising operator of color $i$ to the projective weight of the amalgamation.
Conversion by $\vee_{12}$ turns it into the lowering operator of color
$p_2p_1(i)$ on the opposite quiver. Apply the tensor rule for $\check\phi_{12}$ with $k=p_1(i)$.
The two opposite factor colors, still in order $12$, are then
$p_1(i)$ and $p_2p_1(i)$. Inverse conversion on factor $a$
undoes $p_a$ and restores the direction of the arrow. In order
$21$ the colors are therefore $p_1(i)$ and $i$.

It remains to check which factor changes. Write $\mathcal S_{12}(x\otimes y)=y'\otimes x'$. Before the flip, lowering on the opposite quiver acts on the left exactly when $\lambda_{1,i}(x')\ge\rho_{2,p_1(i)}(y')$. After the flip this is precisely the condition for raising on the right, including equality. The maps are bijective, and the injective shear respects string lengths and null values.

We next check the action of $C_a$ on colors. Suppress the factor index and write $V_i=V_{a,i}$. Exactness gives $\tau_\mu^{-2}V_i\simeq V_{p(i)}$~\cite[Lemma~4.29]{FeiI}. Translating the family and the mutable weight together preserves the upper string length~\cite[(6.9)--(6.10)]{FeiI}. If it is positive, the mutable part of the raised weight commutes with translation by~\cite[Theorem~3.5 and Lemma~6.14]{FeiI}.

For the frozen decoration, each term in the formula in the proof of~\cite[Lemma~6.18]{FeiI} is invariant under simultaneous translation by~\cite[Lemma~6.16]{FeiI}. Apply this twice with inverse translation. Reachability of $V_i$ gives the extended reachability required for both applications. Only the initial and final families need come from ice quivers. Relabeling the translated family by $p$ gives $C_a$. This bijection preserves raising and its null values, hence also the inverse arrows.
After we apply $C_1$ to the right factor, both colors are $p_1(i)$.
When $p_1=p_2^m$, applying $C_2^{-m}$ on the new left makes
both colors $i$.
\end{proof}

Thus factor automorphisms can restore the colors precisely when factor $2$ admits an automorphism inducing $p_1$. Indeed, its inverse then undoes the color change on the new left factor. For noncommuting matchings this fails, although a color-preserving commutor exists (Proposition~\ref{prop:matching-R}).

\subsubsection{Normalization at the unit}
\begin{corollary}\label{cor:exact-unit-R}
Let $w_a$ be a column defining a grading $\delta_a\mapsto\delta_a w_a$ on factor $a$. Assume this grading is constant along crystal arrows and that every mutable exchange row annihilates $w_a$. Several such columns define a multigrading. Then $\mathcal S_{12}$ carries degrees $(d_1,d_2)$ to $(d_2,d_1)$ on all $\mu$-supported weights if and only if each column satisfies
\begin{equation}\label{eq:degree-dual-R}
                              (D_{12}-E_{12})w_1=0 .
\end{equation}
When this holds, suppose also that the degrees are nonnegative and
the only weight of degree zero in each factor is the zero presentation.
Then the restrictions to tensors with one unit factor define maps $c_2,c_1$ by
\[ \mathcal S_{12}(0,y)=(c_2(y),0),\qquad \mathcal S_{12}(x,0)=(0,c_1(x)). \]
These are degree-preserving bijections. The formula
$R_{12}^{\mathrm{unit}}=(c_2^{-1}\times c_1^{-1})\mathcal S_{12}$
gives a strict color-preserving crystal isomorphism with
$R_{12}^{\mathrm{unit}}(0,y)=(y,0)$ and $R_{12}^{\mathrm{unit}}(x,0)=(0,x)$.
\end{corollary}
\begin{proof}
Pulling back the two gradings along $\phi_{12}$ gives the columns $(w_1,D_{12}w_1)$ and $(0,w_2)$ on the amalgamation. In either factor, raising the frozen decoration $-e_i$ changes its weight by the injective weight of the boundary representation modulo mutable exchange rows~\cite[Theorem~3.7 and proof of Theorem~5.15]{FeiI}. Since $w_a$ vanishes on these rows and the grading is constant on crystal arrows, the injective weight also pairs to zero with $w_a$. The exchange rows in~\cite[Lemma~3.1]{QPAmalgamation} now show that both columns are compatible with $B_{12}$.
Write $(\eta_1,\eta_2)=\vee_{12}\phi_{12}^{-1}(x,y)$ and
$(y',x')=\mathcal S_{12}(x,y)$. Each full index conversion adds a
linear combination of mutable exchange rows, hence preserves compatible
columns. Evaluating the two shears consequently gives
\[ y'w_2=yw_2,\qquad x'w_1-xw_1=\eta_2(E_{12}-D_{12})w_1 . \]
By the surjectivity of the injective shear, $\eta_2$ ranges over all
of $\check{\mathcal B}_2$. This set contains every negative
coordinate vector, the weight of a negative decoration in the opposite
quiver with potential. The degree discrepancy vanishes identically precisely under
\eqref{eq:degree-dual-R}.
Now assume the additional hypotheses. Degree zero singles out the unit in each factor, so bijectivity identifies the tensors with one unit factor in both directions. The zero presentation has all string lengths zero. Thus restricting Theorem~\ref{thm:exact-twisted-R} gives $c_2$ with color permutation $p_1$ and a color-preserving map $c_1$. Composing with their inverses gives strictness and both unit identities.
\end{proof}

\subsubsection{The switch and the inverse seed word}

We now impose the seed hypotheses of Theorem~\ref{thetaR:full} and use nondegenerate Jacobi-finite realizations of the factors and their full gluing in order $12$ over $\mathbb C$ as in~\cite[Theorem~3.4]{QPAmalgamation}. In particular, negation identifies the supported projective weights with all regular degrees, and $\phi_{12}$ with $\Phi_{12}$~\cite[Lemma~3.2 and the discussion following it]{QPAmalgamation}. We make the comparison first on the tori of \emph{independent coefficients}. The coordinates here are $x_j=Y_j^{-1}$, including the exterior positions. Their maximum tropicalizations are projective weights $\delta=-g$. In the $x$-coordinates the coefficient mutation rule uses the negative exchange matrix.

For a linear isomorphism $L$ of row lattices let $M_L$ be the monomial map with exponent matrix $L$, so $(M_Lx)_j=\prod_i x_i^{L_{ij}}$. In a chart $t$ write $[B\mid C_t]$ for the mutable exchange rows, $z$ for the mutable coordinates of $x$, and $I_i$ for the injectives of the mutable Jacobian algebra. For a module $M$ we write $F_M^{\rm sub}$ and $F_M^{\rm quot}$ for the polynomials whose coefficient of $z^a$ is the Euler characteristic of the quiver Grassmannian of submodules and quotients of dimension vector $a$, respectively.

Define the matrices $A_t,H_t$ by
\[ A_t(i,j)=\epsilon_i(Z_j),\qquad H_t(i,j)=\varphi_i(Z_j) \]
on the mutable variables $Z_j$ of $t$. Thus $H_t$ is the mutable part of the shear covectors. For mutable and frozen row vectors $u,h$ define
\[
\begin{aligned}
 N_t(u,h)&=(-u,h+uA_t^{\mathsf T}),\\
 \mathcal V_t(x)_j&=x_j\prod_i F_{I_i}^{\rm sub}(z)^{[B\mid C_t]_{ij}},
 &\mathcal L_t&=M_{N_t}\mathcal V_t .
\end{aligned}
\]
For a factor with extracted family $\mathbf V=(V_i)$, $A_t$ has rows $\dim V_i$ and $H_t$ has rows $\dim\tau_\mu^{-1}V_i$, taking ordinary parts. Indeed the latter assertion follows from~\cite[Lemma~4.29]{FeiI} and~\cite[Lemma~3.2]{QPAmalgamation}. The former follows by the same argument for the opposite quiver, transporting from an $i$-sink chart. For this first identity, extend $A_t(i,*)$ and $\dim V_i$ by $e_i$ on the frozen indices. Both become $e_i$ in an $i$-sink chart and satisfy the same tropical exchange relations~\cite[Lemma~7.9]{FeiI}.

Write $t^-,t^+$ for the normalized predecessor and successor of $t$, and let $\Pi_p$ move frozen position $i$ to $p(i)$ for the partner permutation $p$. We claim that
\begin{equation}\label{pres:predecessor}
 \mathcal L_t\text{ is the coefficient change from }t\text{ to }t^-,
 \qquad C_{t^-}=-C_t-BA_t^{\mathsf T}.
\end{equation}
Indeed, on the opposite mutable matrix the word to $t^-$ is a normalized reddening sequence, since the variables of $t^-$ have codegrees $-e_j$ on the mutable indices of $t$~\cite[\S2.3]{Tensor}. By skew-symmetry, the polynomials in coefficient separation~\cite[Proposition~3.13]{FZIV} are the ordinary principal polynomials for $-B$. By~\eqref{energy:seam-character-ratio} on the opposite quiver they are $F^{\rm sub}_{I_i}$, since duality turns quotients of the opposite projective into submodules of $I_i$.

The monomial part of separation has exponent matrix $N_t$. To see this, evaluate at $-e_j$ for each mutable $j$. All the polynomials have constant term one, so their maximum tropicalizations vanish. The result is minus the degree of $Z_j$ at $t^-$, namely $(e_j,-A_t(*,j)^{\mathsf T})$ by the column calculation in the proof of Theorem~\ref{thetaR:frozen-cone}. Each frozen coordinate vector stays fixed. This proves the assertion about the monomial part.

For completeness, the same matrix gives the terminal frozen columns. Extend the exchange matrix skew-symmetrically to all indices and start with its negative. At each mutation $k$ of the current matrix $D$, let $E$ be the identity with row $k$ replaced by $-e_k+\sum_{j\ne k}[\varepsilon D_{kj}]_+e_j$, where $\varepsilon$ is the sign of the current tropical coefficient column at $k$. Sign coherence gives this monomial change in the principal tropical semifield, where addition is minimum. Direct multiplication gives $D'=E^{\mathsf T}DE$ for either sign. The product of the $E$'s, including the terminal relabeling, is the matrix of $N_t$. Thus the new mutable rows are
\[ [-B\mid -C_{t^-}]=[-B\mid C_t+BA_t^{\mathsf T}]. \]
These are exactly the exponents of the polynomials in $M_{N_t}\mathcal V_t$, proving~\eqref{pres:predecessor}.

The column formula used above also gives
\[ A_{t^+}(p(i),*)=H_t(i,*),\qquad H_{t^+}=A_t . \]
For the second identity apply the first again and use the relative square, which identifies $t$ with $t^{++}$ after relabeling the frozen positions by $p$. In particular $A_{t^-}=H_t$. For $\mathbf V'=\tau_\mu^{-1}\mathbf V$ the columns $-\delta(V'_i)^{\mathsf T}$ form $-C_t-BA_t^{\mathsf T}$ by~\cite[Lemma~6.15]{FeiI}. The injective polynomials are unchanged at $t^-$, since $B$ is unchanged and~\eqref{energy:seam-character-ratio} determines them on the opposite matrix. Hence the positive rational lift of $C_a$ in~\cite[Appendix~A]{QPAmalgamation} for a factor $a$ in chart $t$ is
\[ \mathcal C_a=\Pi_{p_a}\mathcal L_{t^-}\mathcal L_t . \]
This is precisely the relative square on inverse coefficients. In particular $C_a$ corresponds to $\Psi_a^{\rm trop}$ under negation.

In the source factor charts and their paired chart use subscripts $1,2,12$ for the maps just defined. The positive lift of~\eqref{trop:two-shears} is
\[ \mathscr S_{12}=(\mathcal V_2^{-1}\times\mathcal V_1^{-1})\operatorname{flip}\,M_{\check\phi_{12}}\,\mathcal V_{12}\,M_{\phi_{12}}^{-1} . \]
The tropicalizations of these maps on supported weights are given by~\cite[Proposition~A.3 and Corollary~A.4]{QPAmalgamation}.

\begin{theorem}\label{pres:connected-comparison}
In factor coordinates on the inverse coefficient tori, $(\Id\times\mathcal C_1)\mathscr S_{12}$ is the coefficient transformation of $R_{21}^{-1}$. Consequently on every regular pair, identifying projective weights with degrees by negation, we have
\[ (\Id\times C_1)\mathcal S_{12}=r_{21}^{-1},\qquad \mathcal S_{12}=\Sm_{\Sigma_1,\Sigma_2} \]
where in the second equality we reindex the new first factor by $p_1$.
\end{theorem}
\begin{proof}
First, the paired shear commutes with inner mutations on independent coefficient tori. For a single mutation at $k$, the shear fixes $x_k$. Thus the ratio of the two expressions for each coordinate is $x^\alpha(1+x_k)^d$ with scalar one. Its maximum tropicalization vanishes on the entire lattice by negation and~\cite[Lemma~2.1]{Tensor}. Testing vectors with negative $k$-coordinate gives $\alpha=0$, and a positive $k$-coordinate then gives $d=0$.
Write the source charts as $(a,b^+)$ and the target charts as $(b,a^+)$ as in Theorem~\ref{thetaR:full}. Here $b$ is the predecessor of the second source chart. We use the shear $\Phi_{21}$ in the target. To express the corrected switch in these charts, apply $\mathcal L_{b^+}\times\mathcal L_{a^+}^{-1}$. The frozen relabeling identifies the change $a^-\to a^{--}$ with $a^+\to a$, so $\mathcal L_{a^+}\Pi_{p_1}=\Pi_{p_1}\mathcal L_{a^-}$. The two cancellations, with subscripts $1,2$ referring to $a,b^+$, are
\[ \mathcal L_{b^+}\mathcal V_{b^+}^{-1}=M_{N_2},\qquad
\mathcal L_{a^+}^{-1}\Pi_{p_1}\mathcal L_{a^-}\mathcal L_a\mathcal V_a^{-1}
=\Pi_{p_1}M_{N_1}. \]
Passing from the glued source torus to the glued target torus gives
\[ M_{\Phi_{21}}^{-1}(M_{N_2}\times\Pi_{p_1}M_{N_1})
     \operatorname{flip}\,M_{\check\phi_{12}}\,\mathcal V_{12} . \]

We compute the monomial maps following $\mathcal V_{12}$ in additive coordinates $(u,t,v,h)$ at the first inner vertices, the $s_i$, the second inner vertices and the exterior vertices. Write $A_1=A_a$, $A_2=A_{b^+}$ and let $p_1$ move entries as in $C_1$. Before the inverse target shear the two factors are
\[ (-v,h+vA_2^{\mathsf T}),\qquad
   (-u,p_1(t+h+vA_2^{\mathsf T}+uA_1^{\mathsf T})). \]
Since $H_{a^+}=A_1$, the shear subtracts $t+h+vA_2^{\mathsf T}$ from the first frozen vector, leaving $-t$. The matrix of upper lengths for the glued chart is $[A_1\mid\Id\mid A_2]$. Indeed a variable $Z_j$ of the second factor represents the pair with left frozen exponents $H_{b^+}(*,j)$ and right entry $Z_j$, so its upper lengths are those of $Z_j$ by the tensor rule. The other columns follow immediately from the first factor. Thus the monomial maps give $N_{12}$ followed by the exchange of the inner sets and the exterior permutation $p_1$. By~\eqref{pres:predecessor} the whole transformation is the normalized predecessor with precisely the relabeling of $R_{21}^{-1}$. Tropicalization gives both identities.
\end{proof}

The unit normalization of Corollary~\ref{cor:exact-unit-R} also permits comparison with other color-preserving maps. On a connected fiber with a vertex uniquely determined by its string lengths, every strict isomorphism onto the same reversed fiber agrees with $R_{12}^{\rm unit}$. Indeed their quotient fixes that vertex and hence the entire fiber. Theorem~\ref{pres:connected-comparison} requires neither condition.

\section{Local coenergy and the \texorpdfstring{$F$}{F}-polynomial of the affine vertex}
\label{combined:affine-energy}

Local coenergy records the transfer of degree between the two factors. We first determine its increments, leaving one constant on each connected component. In independent coefficient variables the relevant polynomial is the principal $F$-polynomial of the Langlands dual seed. On the cluster torus we evaluate the ordinary $F$-polynomial at the exchange monomials. We compare their Newton polytopes using the symmetrizer. In Sections~\ref{energy:unit-section}--\ref{energy:normalization} we determine the exchange on tensors containing the unit and use it to fix the constants on all components.

\subsection{The local coenergy rule}
Let $\check R:B\otimes C\to C\otimes B$ be an isomorphism of
affine crystals with finite strings in each color. We allow $\check R$ to permute the colors by $\pi$.
We mark $0$ on $B\otimes C$ and $\pi(0)$ on $C\otimes B$. For a raising edge $u=b\otimes c\to e_i u$, write
$\ell=L$ if $e_i$ acts on the left factor, that is,
if $\epsilon_i(b)>\varphi_i(c)$, and $\ell=R$ otherwise.
Define $\ell'$ in the same way for $e_{\pi(i)}$ at
$\check R u$. A \emph{local coenergy} is an integer-valued
function $H$ satisfying
\begin{equation}\label{combined:energy-cochain}
 H(e_i u)-H(u)=\omega(u\to e_i u),\qquad
 \omega(u\to e_i u)=
 \delta_{i0}\bigl(\mathbf1_{\ell=L}
                       -\mathbf1_{\ell'=R}\bigr).
\end{equation}
On a marked edge the increment is $1$ if both operators act on
the left, $-1$ if both act on the right, and zero if they act on
different sides. It vanishes on classical edges. We extend $\omega$
to reversed edges by changing its sign.

In the \emph{affinization}, write $z^p b$ for the copy of $b$ in
degree $p\in\mathbb Z$. Raising increases $p$ by one in the marked
color and leaves it unchanged otherwise.
Given an integer-valued function $H=H_{BC}$ and
$\check R(b\otimes c)=c'\otimes b'$, set
\begin{equation}\label{combined:spectral-lift}
 \widehat R(z^p b\otimes z^q c)
      =z^{q+H(b\otimes c)}c'\otimes z^{p-H(b\otimes c)}b'.
\end{equation}
\begin{lemma}\label{combined:spectral-test}\label{combined:periods}
The map \eqref{combined:spectral-lift} intertwines all crystal
operators with permutation $\pi$ if and only if $H$ satisfies
\eqref{combined:energy-cochain}.
Such an $H$ exists on a component exactly when $\omega$ sums to
zero around every closed walk. Its value at one vertex then determines
it on the component. The lift of $\check R^{-1}:C\otimes B\to B\otimes C$ with coenergy $H_{CB}$ is inverse to
\eqref{combined:spectral-lift} exactly when $H_{CB}\circ\check R=H_{BC}$.
\end{lemma}
\begin{proof}
Write $\Delta H=H(e_i u)-H(u)$. The exponent $q+H(u)$ in~\eqref{combined:spectral-lift}
increases by $\delta_{i0}\mathbf1_{\ell=R}+\Delta H$ if we raise in color $i$ before applying $\widehat R$, and by $\delta_{i0}\mathbf1_{\ell'=L}$ if we raise in color $\pi(i)$ afterwards. Equality gives \eqref{combined:energy-cochain}
since
$\mathbf1_{\ell'=L}-\mathbf1_{\ell=R}
=\mathbf1_{\ell=L}-\mathbf1_{\ell'=R}$.
The exponent sum determines the second exponent. Integrating
$\omega$ from a base vertex gives a well-defined function exactly
when all closed walks have sum zero. Composing the two lifts gives
the inverse criterion.
\end{proof}

\paragraph{Classical components.}
Suppose an affine component admits $H$ and has $m<\infty$
classical components. Contract each of them to a vertex. The
remaining graph is connected and every edge changes $H$ by at
most one. Hence its values are consecutive and
$\max H-\min H\le m-1$. Equality holds exactly when $H$
distinguishes the classical components. In that case, only
consecutive values can be adjacent and every such adjacency occurs.
Equivalently, the underlying simple graph is a path along which $H$
increases by one at each step in a suitable orientation. For normal
classical components it suffices to compare their highest vertices.
Example~\ref{grass:mixed-exchange} gives a path with values $0,1,2$.

\subsection{Marking the affine vertex in a full amalgamation}
\label{energy:spectral-full}

Assume full gluing as in Theorem~\ref{thetaR:full}, with connected affine diagram $I=F_1=F_2$. The color permutation $\pi=p_2^{-1}$ of $R_{12}$ dictates which coefficient to follow. We mark $0$ in $\Sigma_{12}$ and $k=\pi(0)$ in $\Sigma_{21}$. We first normalize on each connected component. Section~\ref{energy:normalization} will give a common normalization for the color-preserving exchange.

Let $B$ be the principal matrix of $\Sigma_{12}$ in the
symmetric paired chart, using our convention of mutable rows.
In the column convention of~\cite{FZIV} the ordinary exchange matrix
is $-B^{\mathsf T}$ and its Langlands dual is $B$.
For each $l\in I$, write $F_l$ and $F_l^\vee$ for the principal
$F$-polynomials at the terminal position $s_l$ of the normalized
word for these two column matrices, respectively. We use $F_l$
to express a cluster variable and $F_l^\vee$ to express the change
of a coefficient. Both polynomials have nonnegative coefficients
\cite[Theorem~4.6]{NakanishiSync}, and they agree for skew-symmetric $B$.

Write $Y_j$ for the independent coefficient variables and
$Y_{\rm mut}$ for their tuple on the mutable vertices.

\begin{lemma}\label{energy:marked-coefficient}
Adjoin a vertex $z$ at which we never mutate. Suppose a word takes its row on the mutable columns from $e_a$ to $-e_b$, with $d_z=d_b$. Write $F_{b,t}^\vee$ for the dual principal polynomial at position $b$ of the terminal seed $t$, after relabeling. Then
\begin{equation}\label{energy:spectral-Y}
 Y_z^t/Y_z=F_{b,t}^\vee(Y_{\rm mut}).
\end{equation}
The $z$-degree increases by the maximum tropicalization of $F_{b,t}^\vee$. Both conclusions still hold if the initial row agrees with $e_a$ only at the positions mutated by the word.
\end{lemma}
\begin{proof}
Use coefficient mutation on the mutable indices and $z$,
\[ Y'_j=Y_jY_u^{[b_{uj}]_+}(1+Y_u)^{-b_{uj}}\quad(j\ne u), \qquad Y'_u=Y_u^{-1}. \]
Here $b_{uj}$ denotes an entry of the current extended matrix. The mutable coefficients are independent of $Y_z$. At every
mutated index $u$, the entry $b_{zu}$ agrees with the corresponding
entry of a principal coefficient row for $B$. Indeed,
a difference confined to unmutated positions stays there under row
mutation. Let $c_u$ be column $u$ of the current $C$-matrix.
In the principal tropical semifield, $\oplus$ takes the componentwise minimum of exponents. If $c_u$
is nonnegative then $b_{uz}\le0$ and $1\oplus Y_u=1$. If it
is nonpositive then $b_{uz}\ge0$ and $1\oplus Y_u=Y_u$.
Sign coherence~\cite[Theorem~4.1]{NakanishiSync} thus keeps the tropical coefficient at $z$ equal
to $Y_z$ throughout.

Coefficient separation~\cite[Proposition~3.13]{FZIV} gives
$Y_z^t=Y_z\prod_j(F_{j,t}^\vee)^{b^t_{jz}}$. The terminal column on the
mutable indices is $+e_b$ by skew-symmetrizability, proving
\eqref{energy:spectral-Y}. Taking maximum tropicalizations gives
the degree increment.
\end{proof}

Write $\wt_{\rm cl}(x)$ for the tuple of simple coroot pairings of the weight of $x$. Let $Q$ be the affine root lattice and $\delta=\sum_{l\in I}a_l\alpha_l$ the primitive null root. The coroot pairings identify $Q_{\rm cl}=Q/\mathbb Z\delta$ with the lattice generated by the Cartan columns, since the kernel on $Q$ is $\mathbb Z\delta$. Write $\bar\alpha_j$ for the class of $\alpha_j$. As $\pi$ preserves $\delta$, we have $a_k=a_0$. Thus $\lambda(\bar\alpha_j)=\delta_{j0}-\delta_{jk}$ defines an integral linear form on $Q_{\rm cl}$.
For a regular degree $g$, write $v=g_{\rm mut}$ and let $x(g)$
be the first component of $\Phi_{12}(g)$. Choose a base degree $g_*$ on
each connected component and set $v_*=(g_*)_{\rm mut}$.
For $l\in I$ write
$D_l(v)=\max_{a\in\supp F_l^\vee}\langle a,v\rangle$.

\Needspace{11\baselineskip}
\begin{theorem}\label{energy:spectral-seam}
The local coenergy of $R_{12}$ normalized to vanish at $g_*$ is
\begin{equation}\label{energy:spectral-formula}
 H(g)=D_k(v_*)-D_k(v)
    +\lambda\!\left(\operatorname{wt}_{\rm cl}x(g)
                   -\operatorname{wt}_{\rm cl}x(g_*)\right).
\end{equation}
If the weight term is $\langle w,g-g_*\rangle$ for an integral
covector $w$, the minimum tropicalization of
$Y^w F_k^\vee(Y_{\rm mut}^{-1})$, minus its value at $g_*$,
gives $H$. When $k=0$ take $w=0$.
\end{theorem}
\begin{proof}
Adjoin $z$ with the same symmetrizing integer as $s_l$ and
initial row $e_{s_l}$. Normalized reddening takes this row to
$-e_{s_l}$ by \eqref{thetaR:dt-data}, and the
position permutation fixes $s_l$. The extended degree map is
therefore $(g,h)\mapsto(R_{12}^{\rm trop}g,h+D_l(v))$ by
Lemma~\ref{energy:marked-coefficient}.

For a raising edge of color $j$ let $A=\mathbf1_{\ell=L}$ and $B'=\mathbf1_{\ell'=R}$. The key calculation is the increment of $D_l$ along this edge,
\begin{equation}\label{energy:edge-change}
  \Delta D_l=\delta_{\pi(j),l}B'-\delta_{jl}A.
\end{equation}
Indeed, inner mutations to paired $j$-sink charts fix the added
row. Set $a=g_{s_j}$ there, so $A=\mathbf1_{a>0}$. Mutating
$s_j$ adds $C_b(a)=[b]_+a-b[a]_+$ to $h$, where
$b=b_{s_j,z}$. In the resulting sink chart the raise adds
$e_{s_j}-e_{f_j}$~\cite[Theorem~2.3]{Tensor}. On returning, the coordinate at $s_j$ is $a-1$, so the net change in $h$ is
$C_b(a)-C_b(a-1)$. For $b=-1,1,0$ this is respectively
$\mathbf1_{a>0},\mathbf1_{a\le0},0$. In order $12$ we have $b=-\delta_{jl}$.
In order $21$ the corresponding entry is $\delta_{\pi(j),l}$.
By naturality of the boundary operators~\cite{FeiTheta}, raising in color $j$ before applying the extended map gives the same result as raising in color $\pi(j)$ afterwards. Comparing the final $z$-coordinates gives $\delta_{jl}A+\Delta D_l=\delta_{\pi(j),l}B'$, proving~\eqref{energy:edge-change}. If necessary, first increase $h$ to ensure regularity. Translation in this coordinate commutes with mutation.

The left weight changes by $A\bar\alpha_j$, so its difference from the base weight lies in $Q_{\rm cl}$. At $l=k$, the change of the right-hand side of~\eqref{energy:spectral-formula} is
\[ -\Delta D_k+A\lambda(\bar\alpha_j)=\delta_{j0}(A-B'). \]
This is the prescribed increment~\eqref{combined:energy-cochain}, and the value at $g_*$ is zero. The Laurent formula follows by minimizing $-\langle a,v\rangle$ over $\supp F_k^\vee$.
\end{proof}

\paragraph{The common zero set.}
We first give a degree formula for an arbitrary word, then apply it to $R_{12}$. Only the last assertion uses a connected affine diagram. For the application write $(x,y)=\Phi_{12}(g)$, $h=R_{12}^{\rm trop}(g)$ and $(z,d)=\Phi_{21}(h)$. Let $\widehat\vartheta_h$ be the principal lift in the terminal chart with independent coefficients $T_j$.

\begin{corollary}\label{energy:common-zeros}
Suppose a word carries an auxiliary row from $e_a$ to $-e_b$ on the mutable columns, with $d_a=d_b$. Let $g,h$ be the initial and final degrees of a regular point. The maximum tropicalization of the terminal dual principal polynomial at $b$, evaluated at $g_{\rm mut}$, is $\deg_{T_b}\widehat\vartheta_h$.

In particular, for $R_{12}$ we have $D_i(v)=\deg_{T_{s_i}}\widehat\vartheta_h$ for every $i\in I$. Moreover,
\[ D_i(v)=0\quad(i\in I)\qquad\Longleftrightarrow\qquad \nu_{p_2(i)}(y)\ge\epsilon_i(x)\quad(i\in I). \]
In connected affine type with $p_2(0)=0$, local coenergy is bounded above by $D_0(v_*)$ on each component, with equality exactly when $D_0(v)=0$. In particular, each pair in the common zero set maximizes coenergy on its component.
\end{corollary}

\begin{proof}
Adjoin a frozen vertex $q$ with initial row $e_a$ and $d_q=d_a$. Extend $g$ by zero at $q$. By Lemma~\ref{energy:marked-coefficient}, the terminal degree at $q$ is the indicated maximum, say $M$.

Initially $q$ is a source and the frozen order is zero. In the terminal chart the column at $q$ is $+e_b$ on the mutable rows. A term of principal exponent $\alpha$ therefore has $q$-exponent $M-\alpha_b$. The polynomial in principal coefficients depends only on the mutable matrix and mutable degree~\cite[Section~1]{FeiTheta}, so adjoining $q$ leaves it unchanged. Specialization at $q=1$ recovers the original theta function. Positivity prevents cancellation, hence the orders at the old frozen vertices are unchanged and the extended point is regular. Invariance of the order at $q$ gives $0=M-\max_\alpha\alpha_b$.

For $R_{12}$ normalized reddening takes $e_{s_i}$ to $-e_{s_i}$ and the terminal relabeling fixes $s_i$. This gives the formula for $D_i(v)$.
Thus all $D_i(v)$ vanish precisely when $\widehat\vartheta_h$ is independent of every $T_{s_i}$. By the image characterization in Theorem~\ref{thetaR:frozen-cone}, this is equivalent to $\nu_i(z)\ge\varphi_i(d)$ for all $i$. Bijectivity of $r_{12}$ gives the stated inequalities on $(x,y)$.

If $p_2(0)=0$, then~\eqref{energy:spectral-formula} gives $H(g)=D_0(v_*)-D_0(v)\le D_0(v_*)$ since $F_0^\vee$ has constant term one. Equality holds exactly when $D_0(v)=0$.
\end{proof}

\paragraph{Changing the paired charts.}
We may start and end in arbitrary paired charts. Precede the word by inner mutations to reach the symmetric chart and follow it by inner mutations to reach the desired terminal chart. At either end the auxiliary row vanishes on all inner positions. These mutations leave the row on mutable columns and the auxiliary coefficient unchanged. Lemma~\ref{energy:marked-coefficient} therefore gives the same increment, expressed by the dual principal polynomial of the entire word based at the chosen initial chart. We use this convention for $D_l$ below.

\paragraph{The monomial shift.}
Let $\beta_j=\deg_{Y_j}F_k^\vee$ on mutable vertices and extend
$\beta$ by zero at the exterior vertices. Every monomial of
$F_k^\vee$ divides $Y^\beta$, which occurs with coefficient
one~\cite[Proposition~2.13 and Corollary~2.15]{FujiwaraGyoda}.
Thus $P_k(Y)=Y^\beta F_k^\vee(Y^{-1})$ is a polynomial with
$P_k(0)=1$. The minimum formula of Theorem~\ref{energy:spectral-seam}
uses the shifted polynomial
\begin{equation}\label{energy:spectral-shift}
                    Y^{w-\beta}P_k(Y_{\rm mut}).
\end{equation}

More generally, we can use any integral exchange grading $w$ of the first factor for which a raise of color $j$ has degree $\delta_{j0}-\delta_{jk}$. Here an \emph{exchange grading} assigns degrees to the variables of a chart so that the two terms of each exchange have the same degree. It defines a linear form in every chart. We also write $w$ for the pullback by the first projection of the paired shear. The grading and the weight correction have the same increments along every edge, so they give the same answer after subtraction at $g_*$. Theorem~\ref{global:top-linear} below constructs such a grading in all cases and fixes the constants simultaneously. When $k=0$, the zero grading also works for the normalization at $g_*$.

To compare this formula with geometric crystal actions, we lift the
change of degrees to the coefficient torus, with maximum
tropical coordinates $g$. In a $j$-sink chart of the
amalgamation, let $m_j$ be the exponent vector of the boundary
monomial and let $\mathcal J_j^\tau$ multiply coordinate $Y_l$ by
$\tau^{(m_j-e_{f_j})_l}$. We transport the action to other charts
by coefficient mutation.

\begin{proposition}\label{energy:spectral-covariance}
Use any integral grading $w$ as above and write $Y$ in the symmetric chart defining $F_k^\vee$. Transport $Y$ by inner coefficient mutations to paired $j$-sink charts and let $x$ be the resulting coordinate at $s_j$. In these charts $\mathcal J_j^\tau$ induces left and right factor actions with parameters
\[ L=\frac{\tau(1+x)}{\tau+x},\qquad T=\frac{\tau+x}{1+x},\qquad LT=\tau . \]
To define $L',T'$, apply the coefficient map of $R_{12}$ to $Y$, then pass to paired $\pi(j)$-sink charts in $\Sigma_{21}$ and use the same formulas with the coordinate at $s_{\pi(j)}$.
The positive rational function
$\mathcal E_{\max}(Y)=Y^w/F_k^\vee(Y_{\rm mut})$ satisfies
\[ \frac{\mathcal E_{\max}(\mathcal J_j^\tau Y)}{\mathcal E_{\max}(Y)} =\left(\frac{L'}{T}\right)^{\delta_{j0}} . \]
Its representative $\mathcal E_{\max}(Y^{-1})^{-1}$ in minimum
coordinates is \eqref{energy:spectral-shift}.
\end{proposition}
\begin{proof}
We first check path independence. Consider a mutation loop returning to the same indexed seed after a relabeling of the mutable vertices. Let $C$ be the initial mutable matrix in our row convention. Complete it to a square skew-symmetrizable matrix $\widetilde C$ with the prescribed frozen rows, including the row at $z$ when we adjoin it. Extend the relabeling by the identity on all frozen indices.

Specializing the frozen variables to one gives a period of the ordinary pattern with column matrix $-C^{\mathsf T}$. By Langlands duality for periods~\cite[Theorem~5.22]{NakanishiSync}, the same word and relabeling give a period of the pattern with column matrix $C$ and geometric coefficients given by the frozen rows of $\widetilde C$.

These geometric exchange relations are precisely those of the coefficient-free pattern with matrix $\widetilde C$ when we never mutate at the frozen indices. All cluster variables of this enlarged pattern therefore return, since the extra variables stay fixed. Applying~\cite[Example~5.10]{NakanishiSync} to this same matrix $\widetilde C$ gives periodicity of all the universal $Y$-variables, including $Y_z$.

Two sink charts contain the mutable factors of the same boundary monomial~\cite{FeiTheta}. They are connected by mutations avoiding these factors~\cite[Theorem~6.2]{CaoLiFaces}. Every mutated coordinate has scaling exponent zero, so these mutations commute with scaling. The direct identification carries the sink row at $f_j$ to that at $f'_{\pi(j)}$, and thus intertwines the two actions also on the extended torus.

Let $m_j^1,m_j^2$ denote the exponents of the two factor boundary
monomials. By~\cite[Lemma~2.2]{Tensor}, mutating at $s_j$ makes $f_j$ a sink with boundary monomial the new variable at $s_j$. Scale $Y'_{s_j},Y'_{f_j}$ by $\tau,\tau^{-1}$ and mutate back. This sends $x$ to $x/\tau$. For an entry $b$ in the exchange row at $s_j$, the ratio of $x^{[b]_+}(1+x)^{-b}$ at $x$ and $x/\tau$ is $L^{[-b]_+}T^{[b]_+}$. At $f_j$ the additional factor $\tau^{-1}$ changes $L$ to $L/\tau=T^{-1}$. Thus the left inner coordinates scale by $L^{m_j^1}$ and the right factor by $T^{m_j^2-e_j}$. Since
$H_i^2(m_j^2-e_j)=\delta_{ij}$~\cite[proof of Theorem~2.3]{Tensor},
the shear gives the left frozen multiplier
$(T/\tau)^{\delta_{ij}}=L^{-\delta_{ij}}$.
The monomial shear commutes with inner chart changes also on this
torus. For one such mutation at $u$, both compositions give
monomials times powers of $1+Y_u$. Their tropicalizations agree on
both half-spaces, determining all the exponents.

The pulled-back grading annihilates the inner exchange rows, so inner mutations transport $Y^w$ as a monomial. In the left sink chart the raising shift is $m_j^1-e_j$. Its degree is $\delta_{j0}-\delta_{jk}$, so the multiplier of $Y^w$ is $L^{\delta_{j0}-\delta_{jk}}$.

The initial and terminal rows at $z$ on the mutable columns are $e_{s_k}$ and $-e_{s_k}$. Inner mutations leave these rows and the corresponding $Y_z$-coordinates unchanged. Since $d_z=d_{s_k}$, the reciprocal entries at $s_k$ are $-1$ and $1$, respectively. The calculation above gives multipliers $L^{\delta_{jk}}$ for $Y_z$ and $(T')^{\delta_{\pi(j),k}}$ for $Y_z^t$. By~\eqref{energy:spectral-Y}, $\mathcal E_{\max}=Y^wY_z/Y_z^t$. Its multiplier is therefore
\[ L^{\delta_{j0}-\delta_{jk}}\,\frac{L^{\delta_{jk}}}{(T')^{\delta_{\pi(j),k}}}=\left(\frac{L}{T'}\right)^{\delta_{j0}}=\left(\frac{L'}{T}\right)^{\delta_{j0}}, \]
since $k=\pi(0)$ and $LT=L'T'=\tau$.
\end{proof}

To identify this action with a given geometric crystal action we must check rational equivariance. For a prescribed KR $R$-matrix we must also match the widths, components and marked colors. Correcting the colors separately on the two factors in order $21$ preserves the side on which each operator acts. By~\eqref{combined:energy-cochain}, it therefore preserves coenergy with the same normalization.

If the choice of base degrees for all widths defines an integral
linear map $A:g\mapsto g_*(\deg g)$, divide the function by its
pullback under the monomial map tropicalizing to $A$. This subtracts
the base value at each width.

\begin{corollary}\label{energy:spectral-symmetrizer}
Let $S=\operatorname{diag}(d_j)$ with $BS$ skew-symmetric,
and set $d=d_{s_k}$. Then
\[ d\,\operatorname{Newt}(F_k^\vee)=S\,\operatorname{Newt}(F_k), \qquad D_k(v)=d^{-1}\max_{a\in\operatorname{supp}F_k}\langle a,Sv\rangle . \]
Let $\mathbf m=(\deg_{Y_j}F_k)_j$ and set
$F_k^*(Y)=Y^{\mathbf m}F_k(Y^{-1})$. Extend $S\mathbf m$ by
zero at the exterior vertices. If $w$ is integral, the minimum
tropicalization of
\begin{equation}\label{energy:spectral-projective}
  Y^{dw-S\mathbf m}F_k^*\bigl((Y_j^{d_j})_{j\ {\rm mutable}}\bigr)
\end{equation}
minus its value at the reference vertex gives $dH$. For
skew-symmetric $B$ we may take $S=\Id$, giving shift $w-\mathbf m$.
\end{corollary}
\begin{proof}
In column convention the original matrix is
$-B^{\mathsf T}=S^{-1}BS$. Extend $S$ by $d$ at $z$.
Diagonal conjugation commutes with matrix mutation and leaves both
signed unit rows at the marked vertex unchanged. Replacing $b_{uj}$
by $b_{uj}d_j/d_u$ intertwines degree mutations by $v\mapsto Sv$.
Comparing the $z$-increments in \eqref{energy:spectral-Y} gives
the equality of support functions, hence of Newton polytopes.
Reflection in \eqref{energy:spectral-formula} now gives
\eqref{energy:spectral-projective}.
\end{proof}

\subsection{Partial gluing and omitted classical colors}\label{energy:partial-gluing}
Now let $I$ be a proper subset of the common boundary diagram with
$p_2(I)=I$ and $0,k=\pi(0)\in I$. After restriction to the selected
frozen vertices, the marked row still gives \eqref{energy:spectral-Y}
in any paired chart. Indeed, inner changes of chart at the ends of the word
preserve the signed rows at $z$ and fix the terminal variable at the marked vertex.

If this sequence with the prescribed identification of mutable vertices matches all frozen rows, Proposition~\ref{thetaR:all-residual-rows} forces $I$ to be a union of components of the second factor's boundary Cartan diagram. This rules out proper
nonempty $I$ for a connected affine diagram. For a disconnected
diagram with matching rows, suppose $I$ contains the marked affine
component, $\pi$ preserves it and all omitted colors are classical.
Extend $\lambda$ by zero on the other components. For an omitted
color $j$, the Cartan entries between $j$ and $I$ vanish.
In paired $j$-sink charts the raising operators at the two unglued
vertices therefore act on the two factors separately with the original
boundary monomials~\cite[Proposition~2.10]{Tensor}. Their images in
$\Sigma_{21}$ are also unglued. In both orders these raising operators
preserve the $z$-degree, since the inner mutations to these charts fix its row.
Naturality gives $\Delta D_k=0$ on either branch, and
$\lambda(\bar\alpha_j)=0$. Thus the local coenergy is unchanged
on these edges. Identifying the induced crystal map with a prescribed $R$-matrix also requires checking its action on the omitted colors.

If only the selected rows match, we can still test invariance under an
omitted classical color $j$ without specifying how it acts on $\Sigma_{21}$.
In paired $j$-sink charts let $\beta^{(j)}$ be the vector of coordinate degrees of $F_k^\vee$. Write $m_j^a$ for the exponent vector of the sink monomial in factor $a$, extended by zero outside its inner vertices. On the full tensor product we have
\[ D_k \text{ is invariant under } e_j \quad\Longleftrightarrow\quad \langle\beta^{(j)},m_j^1\rangle=0 . \]
The same test applies to \eqref{energy:spectral-formula} whenever
its weight correction is defined, since $\lambda(\bar\alpha_j)=0$.

Indeed, a left or right raise adds $m_j^1$ or $m_j^2$ to the
mutable degree, respectively. Neither changes a coordinate at a joining vertex,
since $H_i^2(m_j^2-e_j)=0$ for $i\in I$ on the right
branch~\cite[proof of Proposition~2.10]{Tensor}. If $\langle\beta^{(j)},m_j^1\rangle=0$, the polynomial $F_k^\vee$ is independent of every variable in the support of $m_j^1$, so a raise on the left preserves $D_k$. Conversely, the arrow
$x_{1,j}\otimes1\to M_j^1\otimes1$ has mutable degrees $0,m_j^1$.
The greatest monomial gives $D_k(m_j^1)=\langle\beta^{(j)},m_j^1\rangle$,
so the condition is necessary on the full family.

The right branch always preserves $D_k$. To see this, keep all
frozen vertices of $\Sigma_{12}$ and consider the terminal cluster
variable of mutable degree $-e_{s_k}$. In a right $j$-source
chart $f_j$ is a source of the amalgamation since $j\notin p_2(I)$.
The $f_j$-coordinate equals the frozen order, zero. It stays zero
under inner mutations because the mutable degree vanishes there.
In a right $j$-sink chart the column $b=B_{12}(*,f_j)$ is
nonnegative with the support of $m_j^2$. Separation of the cluster
variable gives $0=\max_{a\in\supp F_k}\langle a,b\rangle$.
Thus $F_k$ is independent of the variables in this support. The diagonal rescaling in Corollary~\ref{energy:spectral-symmetrizer} uses only the mutable word and the marked row. It follows that $F_k^\vee$ is independent of the same variables. The sufficient condition therefore applies in each bidegree.

\subsection{Geometric \texorpdfstring{$R$}{R}-matrices and monomial scales}
\label{energy:general-algebraic}

Let $R:X_1\times X_2\to X_2\times X_1$ be a positive geometric
crystal isomorphism with color permutation $\pi$ whose tropicalization on the chosen subsets is
$\check R:B\otimes C\to C\otimes B$. We use minimum tropicalization.
The geometric string functions $\varepsilon_i,\varphi_i$ tropicalize
to the negatives of the upper and lower string lengths, respectively.
A parameter of valuation one gives a raise wherever defined.
For $x=(x_1,x_2)$, set $a=\varepsilon_i(x_1)$ and
$b=\varphi_i(x_2)$. The action $e_i^t$ has left and right
parameters~\cite[Definition/Proposition~3.5]{FriedenR}
\begin{equation}\label{energy:split-parameters}
       L_i(t,x)=\frac{ta+b}{a+b},\qquad T_i(t,x)=t/L_i(t,x).
\end{equation}
Write $L'_{\pi(i)}$ for the left parameter at $Rx$.

Adjoin a \emph{scale} $z_j\in\mathbb G_m$ to each $X_j$. The
marked action of parameter $t$ multiplies the scale by $t$.
Other colors fix it. On the product we use \eqref{energy:split-parameters},
marking $0$ on $X_1\times X_2$ and $\pi(0)$ on $X_2\times X_1$.
Write $z'_2,z'_1$ for the scales on $X_2\times X_1$. On a cone we choose a
positive trivialization of the scale. The parameters specifying the
crystal components remain fixed.

\begin{theorem}
\label{energy:scale-separation}
Suppose a positive lift $W$ of $R$ intertwines the extended actions in every color $i$ with those in color $\pi(i)$,
interchanges the two scaling actions, and preserves the product of
the scales. Then a unique positive rational function $\mathcal E(x)$
satisfies
\begin{equation}\label{energy:scale-ratio}
       W^*z'_2=z_2\mathcal E,\qquad W^*z'_1=z_1/\mathcal E .
\end{equation}
The local coenergy normalized at $u_*$ on each component is
\begin{equation}\label{energy:tropical-normalized}
 H(u)=\operatorname{Trop}_{\min}\mathcal E(u)
                -\operatorname{Trop}_{\min}\mathcal E(u_*).
\end{equation}
Suppose a cluster transformation of geometric type realizes $W$,
with $z_2=x^\beta$ in initial cluster coordinates $x$ and
$z'_2=(x')^\alpha$ in terminal coordinates $x'$. For some integral
exponent vector $m$ we then have
\begin{equation}\label{energy:scale-F}
 \mathcal E=x^m\prod_{j\ {\rm mutable}}
                 F_{j,W}(\widehat y)^{\alpha_j}.
\end{equation}
Here $F_{j,W}$ is the principal $F$-polynomial at terminal
position $j$, and $\widehat y$ denotes the tuple of exchange
monomials. In particular, if $z'_2$ is a single mutable variable of the
terminal chart times a frozen monomial, only one $F$-polynomial occurs.
\end{theorem}
\begin{proof}
Interchange of the scaling actions makes $W^*z'_2/z_2$ invariant
under both. Setting $z_1=z_2=1$ therefore gives a unique positive
function on the underlying pair. Product preservation gives the
second equality in \eqref{energy:scale-ratio}. Since $L_iT_i=t$,
equivariance is equivalent to
\[ \frac{\mathcal E(e_i^t x)}{\mathcal E(x)} =\left(\frac{L'_{\pi(i)}(t,Rx)}{T_i(t,x)}\right)^{\delta_{i0}}. \]
This is the same transformation law as in
Proposition~\ref{energy:spectral-covariance}. For
$u=u_1\otimes u_2$, let $p$ be the upper $i$-string length of
$u_1$ and $q$ the lower $i$-string length of $u_2$. For a
parameter of valuation one, the valuation of $L_i$ is
$\min(1-p,-q)-\min(-p,-q)=\mathbf1_{p>q}$.
Thus the tropicalization of \eqref{energy:scale-ratio} has the form
\eqref{combined:spectral-lift}. Lemma~\ref{combined:spectral-test}
gives \eqref{energy:tropical-normalized}.

For \eqref{energy:scale-F} use the extended matrix $\widetilde B$
in column convention. Set
$\widehat y_j=\prod_a x_a^{\widetilde b_{aj}}$ and restrict this
product to frozen $a$ to obtain $y_j$. Write $x^{\rho_{j,W}}$ for
the coefficient-semifield evaluation of $F_{j,W}(y)$, a frozen
monomial. Separation of additions \cite[Corollary~6.3]{FZIV} gives
$W^*x'_j=x^{g_{j,W}-\rho_{j,W}}F_{j,W}(\widehat y)$, extending
$g_{j,W}$ by zero on frozen vertices. Hence
\[ m=\alpha_{\rm fr}^{W}-\beta+ \sum_{j\ {\rm mutable}}\alpha_j(g_{j,W}-\rho_{j,W}), \]
where $\alpha_{\rm fr}^{W}$ is the frozen part of $\alpha$
indexed by the vertices of the initial chart. Negative $\alpha_j$ give denominator factors.
\end{proof}

For the mixed Grassmannian pair the multiplier comes from
Frieden's scale minor (Proposition~\ref{grass:mixed-spectral-lift}).

\subsection{The multiplier on the cluster torus}
\label{energy:single}

On the cluster $\mathcal A$-torus, the two scales are $s_i$ and $f_i/s_i$. Both are unchanged by inner mutations. We use bars for the reversed amalgamation.

Let $Z_i$ be the raising derivation at the exterior vertex $f_i$~\cite[Proposition~3.1]{Tensor}. In an $f_i$-sink chart, the \emph{normalized action} $J_i^t$ multiplies $f_i$ by $t$ and fixes the other chart variables. This action is intrinsic. It is the flow of $Z_i$ for time $(t-1)f_i/Z_i(f_i)$ evaluated at the starting point, since $Z_i(f_i)$ is the boundary monomial and $Z_i^2(f_i)=0$. In particular, a direct cluster isomorphism carrying $f_i$ to $\bar f_{\pi(i)}$ intertwines $J_i^t$ with $\bar J_{\pi(i)}^t$.

\begin{proposition}
\label{energy:join-multiplier}
Let $r$ be a direct cluster isomorphism of full amalgamations with $r^*\bar f_{\pi(i)}=f_i$ for every $i$. The multiplier
\begin{equation}\label{energy:join-ratio}
             E_i=\frac{s_i\,r^*\bar s_{\pi(i)}}{f_i}
\end{equation}
is invariant under $J_j^t$ for $j\ne i$. Write
$L_i(t,z)=s_i(J_i^tz)/s_i(z)$ and define $\bar L$ likewise.
Then
\[ \frac{E_i(J_i^t z)}{E_i(z)} =\frac{\bar L_{\pi(i)}(t,rz)}{t/L_i(t,z)} . \]
Suppose that in a valuation chart the normalized actions realize
the tensor raises and $L_i,\bar L_{\pi(i)}$ tropicalize to the
left-branch indicators. Then the minimum tropicalization of $E_0$,
normalized at the reference vertex, is local coenergy.
\end{proposition}
\begin{proof}
In paired $i$-sink charts the exchange relation at $s_i$ is $s_i s_i^\dagger=A_if_i+B_i$, where $A_i,B_i$ are monomials independent of $s_i,f_i$. Mutating at $s_i$ makes $f_i$ a sink, so $J_i^t$ scales $f_i$ by $t$ and fixes $s_i^\dagger$. Hence the two scales change by
\[ L_i=\frac{tA_if_i+B_i}{A_if_i+B_i},\qquad \frac{t}{L_i}, \]
respectively. For $j\ne i$ the corresponding mutation at $s_j$ leaves $s_i,f_i$ among the variables fixed by $J_j^t$. The same applies in the reversed seed. The multiplier law follows by dividing $r^*\bar s_{\pi(i)}$ by $f_i/s_i$ and using equivariance. Under the stated tropical identifications this law gives exactly the increment in~\eqref{combined:energy-cochain}.
\end{proof}

\begin{theorem}
\label{energy:full-geometric}
Assume full gluing as in Theorem~\ref{thetaR:full}.
Use the symmetric paired charts of the seed $R$-matrix $R_{12}$
and set $k=p_2^{-1}(i)$. Write $F_k$ for the principal polynomial
of its terminal variable $\bar s_k$. For the cluster coordinates $z$
and the exchange matrix $B_{12}$ in mutable rows, we use the
exchange monomials $\widehat Y_j=z^{-B_{12}(j,*)}$. Then
\begin{equation}\label{energy:full-seam-formula}
 R_{12}^*\bar s_k=\frac{f_i}{s_k}F_k(\widehat Y),
 \qquad E_i=\frac{s_i}{s_k}F_k(\widehat Y).
\end{equation}
In particular $E_0=F_0(\widehat Y)$ when $p_2(0)=0$.
The coenergy interpretation on a specified valuation chart requires
the action and branch identifications of
Proposition~\ref{energy:join-multiplier}.

Suppose in addition that the mutable matrix is skew-symmetric and has a nondegenerate Jacobi-finite realization by a quiver with potential over $\mathbb C$. Let $J$ be the mutable Jacobian algebra and $P_j=e_jJ$ the indecomposable right projective at $j$. For every mutable $j$, write $F_j^{\rm term}$ for the ordinary principal polynomial at $j$ after normalized reddening, before exchanging the inner sets. Thus $F^{\rm term}_{s_k}=F_k$. In independent variables we have
\begin{equation}\label{energy:seam-character-ratio}
 F^{\rm term}_j(Y)=F^{\rm quot}_{P_j}(Y),\qquad
 Y^{\dim P_j}F^{\rm term}_j(Y^{-1})=F^{\rm sub}_{P_j}(Y).
\end{equation}
\end{theorem}
\begin{proof}
By~\eqref{energy:primitive-seam}, the pullback of $\bar s_k$ has degree $-e_{s_k}+e_{f_i}$.
The separation formula \cite[Corollary~6.3]{FZIV} now gives the first
identity in~\eqref{energy:full-seam-formula}. Multiplying by $s_i/f_i$ gives the second.

We prove~\eqref{energy:seam-character-ratio} for any normalized reddening sequence on a skew-symmetric mutable quiver with such a realization. Adjoin principal frozen sources, so the mutable rows are $[B\mid-\Id]$ for the mutable matrix $B$. The Jacobian algebra remains finite dimensional. Mutations along the word are admissible. Indeed the mutable restriction is nondegenerate and the corner at each new source stays one-dimensional under mutation elsewhere~\cite[Corollary~6.6]{DWZPotentials}. In a reduced loopless quiver with potential a two-cycle through this vertex would survive in its corner modulo paths of length three, since quadratic terms of the relations have distinct endpoints.

The terminal variable at $j$ has degree $(-e_j,0)$ by normalization and separation~\cite[Corollary~6.3]{FZIV}. Mutate its negative simple back to the initial chart. The result is a general presentation of weight $(e_j,0)$, since negation intertwines the two mutation rules and mutation preserves generality~\cite[(2.1) and Theorem~2.2]{FeiI}. Its minimal representative is the map from zero to the projective at $j$. Its cokernel is $P_j$ extended by zero, since no path from a mutable vertex reaches a frozen source. By the quotient character formula and mutation equivariance~\cite[(7.2) and Lemma~7.6]{FeiI}, setting the initial mutable variables equal to one gives the first identity in~\eqref{energy:seam-character-ratio}. A quotient of dimension $a$ contributes precisely $Y^a$. Taking kernels gives the second identity.
\end{proof}

The order of \eqref{energy:full-seam-formula} at $f_j=0$ gives
\[ \max_{a\in\operatorname{Newt}(F_k)} \langle a,B_{12}(*,f_j)\rangle=\delta_{j,p_2(k)} . \]
This valuation uses the exchange monomials on the cluster torus.
Theorem~\ref{energy:spectral-seam} evaluates $F_k^\vee$ in
independent variables.

Apply~\eqref{energy:seam-character-ratio} at $j=s_k$ in the symmetric chart of Theorem~\ref{energy:full-geometric}. The full quotient gives the greatest exponent $\mathbf m=\dim P_{s_k}$. Thus $F_k^*=F^{\rm sub}_{P_{s_k}}$ in~\eqref{energy:spectral-projective}, with shift $w-\mathbf m$ for $S=\Id$. In the full quiver-with-potential realization of~\cite[Theorem~3.4]{QPAmalgamation}, $J$ is the quotient by the exterior idempotents and $P_{s_k}$ is the cokernel of the summand of the negative complement indexed by $f_{p_2(k)}$~\cite[Proposition~2.3]{QPAmalgamation}.

In independent degree coordinates a shift can be tested on the
exterior coordinate vectors. If $Y^dP(Y_{\rm mut})$ gives $H$
up to an additive constant on each component, two such vectors
$e_f,e_h$ in the same component have the same mutable coordinates,
so
\[ d_f-d_h=H(e_f)-H(e_h)=\int_{e_h}^{e_f}\omega . \]
We apply this observation in Section~\ref{grass:marked-polynomial}.

\subsection{Exchange with the crystal unit}\label{energy:unit-section}

We return to full gluing along a connected affine diagram. Write $X,Y$ for the seeds and their crystals of regular tropical points. We call a cluster monomial of $X*Y$ \emph{pure left} or \emph{pure right} if it represents $x\otimes1$ or $1\otimes y$, respectively. We identify a cluster monomial with its degree when specifying a tensor. In particular the joining variable $s_i$ represents $x_{X,i}\otimes1$, where $x_{A,i}$ denotes the frozen variable of color $i$ in $A$.

Theorem~\ref{thetaR:frozen-cone} gives $r_{XY}(1,y)=(\psi_Y y,1)$, where $\psi_Y=\Psi_Y^{-1}$ on seeds and we use the same symbol on tropical points. To find $r_{XY}(x,1)$ we study the composite in the original order.

\begin{lemma}\label{energy:pure-extremals}
The composite $T=R_{YX}R_{XY}$ takes every joining variable of $X*Y$ to a pure left cluster variable.
\end{lemma}
\begin{proof}
We work over $\mathbb C$, since the assertion concerns tropical degrees. We may omit the connected components of either factor disjoint from its frozen vertices. The frozen rows vanish there in every chart, so the boundary monomials involve none of their variables. Thus these components stay disjoint by~\cite[(2.1)]{Tensor}. By~\eqref{thetaR:round-trip}, $T$ acts separately on them, since normalized reddening and its principal coefficient pattern decompose over disjoint components.

\emph{Extremal monomials.}
For a seed $A$ let $C_A(f)$ be the complex span of the iterated raising derivatives of $x_{A,f}$, including $x_{A,f}$ itself. We measure finite weights on the diagram obtained by deleting $0$. A color-preserving direct isomorphism identifies these spaces with their weights. Indeed, it identifies the sink charts and intertwines $E_i=M_i^A\,\partial/\partial x_{A,i}$. For a cluster monomial $u$ of upper length $n$ in color $i$, the divided power $E_i^n u/n!$ gives its maximal raise~\cite[Theorems~7.2 and~11.3]{FeiTheta}.

Write $\mathcal U(A)$ for the upper cluster algebra. By~\cite[Propositions~6.6--6.7]{Tensor}, a reduced expression of $w_A(1)=\mathsf T_{\mu_A}\pi_A$ gives, by successive maximal raises from $x_{A,f}$, a cluster monomial $\xi_{A,f}$ of largest finite weight in $C_A(f)$. Every vector of this weight in $C_A(f)$ belongs to $\xi_{A,f}\mathcal U(A)$. Here $\mu_A$ is the dominant coweight of $A$, the translation $\mathsf T_{\mu_A}$ adds $\alpha(\mu_A)\delta$ to a real root of finite part $\alpha$, and $\pi_A$ acts on the simple roots by $p_A^{-1}$.

Set $Z=X*Y$. For $Z$ use the word of~\cite[Lemma~6.9]{Tensor}. It is reduced for $w_Z(1)$ since $\mu_Z=\mu_X+\mu_Y$ and $\pi_Z=\pi_X\pi_Y$ by the proof of~\cite[Theorem~6.2]{Tensor}. Its splitting gives
\[ \xi_{Z,f}=\xi_{X,p_Y^{-1}(f)}\,Q_f,\qquad Q_f\ \text{represents}\ 1\otimes y_f . \]
Here we embed the left monomial in a paired chart. The monomial $y_f$ is obtained by maximal raises from $x_{Y,f}$ and attains the largest finite weight in $C_Y(f)$. The splitting is simultaneous for all $f$~\cite[Lemma~6.9, Proposition~6.11 and proof of Theorem~6.2]{Tensor}. Multiplying in this common cluster gives
\[ \Xi=LQ,\qquad \Xi=\prod_f\xi_{Z,f},\qquad L=\prod_i\xi_{X,i},\qquad Q=\prod_f Q_f . \]
The same word raises the right letters in $Y$ to monomials in one cluster. Thus $Q$ represents $1\otimes\prod_f y_f$.

\emph{Comparison of the two orders.}
In $Y*X$ let color $i$ denote the old color $p_Y^{-1}(i)$. Write $\bar Z=\bar Y*\bar X$ for this indexing and $\bar\Xi=\bar L\bar Q$ for the corresponding splitting. Both $R=R_{XY}:Z\to\bar Z$ and $\psi_Y:Y\to\bar Y$ now preserve colors. In particular the finite weights on the two sides are computed by deleting corresponding nodes, even when $p_Y$ moves $0$.

For each $f$, the vector $R^{-1}(\xi_{\bar Z,f})$ has the largest finite weight in $C_Z(f)$, so $\xi_{Z,f}$ divides it in $\mathcal U(Z)$. Likewise $\psi_Y(y_f)$ has the largest finite weight in $C_{\bar Y}(f)$, so $\xi_{\bar Y,f}$ divides it in $\mathcal U(\bar Y)$. By Theorem~\ref{thetaR:frozen-cone}, $R(Q)$ is the left monomial $\prod_f\psi_Y(y_f)$. The left embedding takes the second set of quotients into $\mathcal U(\bar Z)$ by~\cite[Theorem~2.15]{Tensor}. Multiplying the two families of divisibilities gives
\[ \bar\Xi=R(\Xi)c,\qquad R(Q)=\bar L b,\qquad b,c\in\mathcal U(\bar Z). \]
Here $\prod_f\xi_{\bar Y,f}=\bar L$ because $p_{\bar X}^{-1}$ permutes the indices. For one fixed $f$ the two left indices can differ. Substitution gives $\bar L\bar Q=R(L)\bar Lbc$. Cancelling $\bar L$ in the domain $\mathcal U(\bar Z)$ yields
\[ \bar Q=R(L)bc . \]

\emph{Return to the joining variables.}
Restore the original colors and apply $R_{YX}$. Theorem~\ref{thetaR:frozen-cone} takes $\bar Q$ to the left embedding of a cluster monomial of $X$. Choose a paired chart containing this monomial. For every $i$, both $T(\xi_{X,i})$ and $R_{YX}(\bar Q)/T(\xi_{X,i})$ belong to $\mathcal U(Z)$ by the preceding factorization. After inverting the frozen variables their product is a unit of the chart Laurent ring. Thus both are Laurent monomials up to scalars.

Both monomials have nonnegative frozen exponents by regularity. Every mutable row is nonzero. Indeed every inner component meets the boundary of its factor, and each $s_i$ has a nonzero row by~\cite[Proposition~2.9]{Tensor}, since its pairing with the right $i$th coroot grading is two. A negative mutable exponent would therefore give a nonunit binomial denominator in the adjacent Laurent ring. Thus both monomials have nonnegative exponents, and their supports lie in the left variables. The scalar of $T(\xi_{X,i})$ and its reciprocal are integers by Laurent integrality, expanding first in the chosen chart and then in a cluster of $T(\xi_{X,i})$. Positivity gives scalar one.

Each $\xi_{X,i}$ is obtained from $s_i$ by raises in $X\otimes1$. The composite $T$ intertwines crystal operators up to a permutation of colors. Reversing these raises from the pure left monomial $T(\xi_{X,i})$ stays in $X\otimes1$ and gives $T(s_i)$.
\end{proof}

\begin{theorem}\label{energy:unit-criterion}
There is a unique direct cluster isomorphism $\check R_{XY}:X*Y\to Y*X$ whose action on regular points satisfies
\begin{equation}\label{energy:units}
 \check R_{XY}(1,y)=(y,1),\qquad \check R_{XY}(x,1)=(1,x).
\end{equation}
It preserves colors. More precisely, there is a direct automorphism $J_{XY}$ of $X$ inducing $p_Y^{-1}$ on colors such that
\[ r_{XY}(x,1)=(1,J_{XY}x),\qquad \check R_{XY}=(\psi_Y^{-1}\times J_{XY}^{-1})r_{XY}. \]
\end{theorem}
\begin{proof}
\emph{Preservation of the joining variables.}
Let $S=\{s_i:i\in I\}$ and $T=R_{YX}R_{XY}$. Omit the disjoint components as in Lemma~\ref{energy:pure-extremals}. By that lemma each variable of $T(S)$ is pure left. In any paired chart its theta function is the left theta function by~\cite[Proposition~2.16]{Tensor}. Regularity in $X$ excludes negative powers of the $s_i$. Thus each variable of $T(S)$ is compatible with all of $S$ by the denominator criterion~\cite[Theorem~6.3]{CaoLiFaces}. Each set is compatible internally, so some cluster $t$ contains their union~\cite[Corollary~7.5]{CaoLiFaces}. Both $t$ and $T^{-1}t$ contain $S$, hence are paired by connectivity of the clusters containing $S$~\cite[Theorem~6.2]{CaoLiFaces}. In $t$ the variables of $T(S)$ lie among $S$ and the left inner variables, by the shear.

In a chart $u$ join two vertices when their exchange entry is nonzero, ignoring entries between frozen vertices. Let $n_u(D)$ count the mutable vertices still connected to an exterior vertex after deleting a set $D$ of mutable vertices. Write $U_Y$ for the set of right inner vertices. Then $n_u(S)=|U_Y|$ in every paired chart $u$. Indeed deleting $S$ separates the left vertices from the exterior. Each right inner vertex still has a path to the exterior in the right factor. Mutation preserves this property, since any edge lost in a mutation can be replaced by a path through the mutated vertex.

Moreover every $s_i$ meets $U_Y$. The restriction of its row to $U_Y$ is $-g_{\rm mut}(N_i^Y)$ by~\cite[(2.1)]{Tensor}. The monomial $N_i^Y$ is nonconstant, since otherwise exactness in an $i$-sink chart would give $g(M_i^Y)=e_i+e_{p_Y(i)}$, equating a vector supported on mutable vertices to a nonzero vector supported on frozen ones. Thus its mutable degree is nonzero in the partner source chart and remains nonzero under invertible mutable degree mutation.

Deleting $T(S)$ from $t$ leaves all the right paths intact. Each surviving vertex of $S$ also has such a path. Since $T$ identifies the two graphs, we get
\[ |U_Y|=n_{T^{-1}t}(S)=n_t(T(S))\ \ge\ |U_Y|+|S\setminus T(S)| . \]
Since $S$ and $T(S)$ have the same size, $T(S)=S$. In fact $s_i$ has upper length one in color $i$ and zero in all other colors. The color permutation of $T$ therefore gives
\[ T(s_i)=s_{p_X^{-1}p_Y^{-1}(i)} . \]

\emph{The correction.}
The same paths distinguish the right inner vertices from the left ones after deletion of $S$. Thus, on freezing $S$, the restriction of $T$ to the left vertices defines a direct automorphism $T_X$ of $X$. The omitted components can now be restored, with the separate actions of $T$ on them. On $X\otimes1$ the shear leaves the left coordinates unchanged, so $T(x,1)=(T_Xx,1)$. Since $r_{YX}(1,x)=(\psi_X x,1)$, we obtain
\[ r_{XY}(x,1)=(1,J_{XY}x),\qquad J_{XY}=\psi_X^{-1}T_X. \]
The permutation just computed for $T_X$ and the color permutation $p_X$ of $\psi_X^{-1}$ give $p_Y^{-1}$ for $J_{XY}$. Both inverse corrections therefore act on colors by $p_Y$, and~\cite[Theorem~5.3]{Tensor} gives the required direct isomorphism.

\emph{Uniqueness.}
Follow one such map by the inverse of another. The composite fixes $X\otimes1$ and $1\otimes Y$ pointwise. In particular it fixes $S$, so it identifies two paired charts. In tensor coordinates this map is linear, since it is a coordinate permutation composed with the inverse initial shear and the terminal shear. In the initial coordinates $(x,y)$ is the sum of $(x,1)$ and $(1,y)$, and the same holds in the terminal coordinates. The composite therefore fixes every regular point and hence every cluster generator.
\end{proof}

\begin{corollary}\label{energy:symmetric}
The maps $\check R$ are natural under color-preserving direct isomorphisms, satisfy $\check R_{YX}\check R_{XY}=\Id$ and obey the braid relation. Exchanging a factor with a product in either order agrees with the successive exchanges. If $\nu_i(x)\ge\varphi_i(y)$ for every $i$, then
\begin{equation}\label{energy:inverse-cone}
 \check R_{XY}(x,y)=(J_{YX}y,x-\wt(y)).
\end{equation}
\end{corollary}
\begin{proof}
Conjugation by the given isomorphisms preserves~\eqref{energy:units}, as does taking the inverse with the factors reversed. For the two product identities, the successive exchanges are direct maps by Lemma~\ref{thetaR:adjacent-locality}. They satisfy the unit identities for the grouped factors. For instance, moving $X$ across $Y,Z$ takes $(x,1,1)$ to $(1,1,x)$ and $(1,y,z)$ to $(y,z,1)$. Uniqueness gives both identities. Naturality of $\check R_{X*Y,Z}$ under $\check R_{XY}:X*Y\to Y*X$ now gives the braid relation on expanding the two grouped exchanges.

For~\eqref{energy:inverse-cone}, both $\psi_X$ and $J_{YX}$ permute colors by $p_X^{-1}$. Hence $(\psi_X x,J_{YX}y)$ lies in the image region of Theorem~\ref{thetaR:frozen-cone} for $r_{YX}$. Its preimage is $(J_{YX}y,x-\wt(y))$. Indeed $\psi_X$ permutes frozen translations by the same permutation, so $\psi_X(x-\wt(y))+\wt(J_{YX}y)=\psi_X x$. Now use $\check R_{XY}=\check R_{YX}^{-1}=r_{YX}^{-1}(\psi_X\times J_{YX})$.
\end{proof}

\paragraph{The presentation switch in affine type.}
In the setting of Theorem~\ref{pres:connected-comparison}, the two unit restrictions of the presentation switch are now explicit on all regular points. In the original indexing of $Y$ we have
\[ \mathcal S_{XY}(x,1)=(1,x),\qquad \mathcal S_{XY}(1,y)=(J_{YX}^{-1}y,1). \]
Indeed $\mathcal S_{XY}$ is $\Sm_{X,Y}$ with the indicated reindexing, so these formulas follow by inverting the two unit restrictions of $r_{YX}$. The map $J_{YX}$ identifies $\tw{p_X}Y$ with $Y$ preserving colors. Thus $(J_{YX}\times\Id_X)\mathcal S_{XY}=\check R_{XY}$ by uniqueness. This comparison requires no grading assumption.

\subsection{Transport of gradings}\label{energy:balance-section}

For a real exchange grading $u$ of $A$ write $\partial_i u=u(M_i^A)-u(x_{A,i})$ for the degree of a raise in color $i$. We call $u$ \emph{invariant} if $\partial_i u=0$ for every $i$. We abbreviate $D_i(g_{\rm mut})$ to $D_i(x,y)$ when $\Phi_{XY}(g)=(x,y)$.

\begin{theorem}\label{energy:balance}
Let $r_{XY}(x,y)=(z,d)$ in the original colors of the reversed seeds. For every exchange grading $u$ of $X$ we have
\begin{equation}\label{energy:balance-eq}
 u(d)-u(x)=\sum_{i\in I}(\partial_i u)D_i(x,y).
\end{equation}
For any invariant grading $b$ of $Y$ we have $b(z)=b(\psi_Y y)$.
\end{theorem}
\begin{proof}
In the terminal paired chart pull $u$ back by the projection to the last factor. Its pairing with each inner exchange row is zero. Its pairing with the row at $s_i$ is $\partial_i u$ by~\cite[Proposition~2.9]{Tensor}. Coefficient separation~\cite[Proposition~3.13]{FZIV}, with maximum tropicalization, therefore gives $u(d)$ as a linear form in $g$ plus the sum on the right of~\eqref{energy:balance-eq}. Indeed, the exponent of the terminal dual principal polynomial at a mutable vertex is the pairing with its row, including the exterior columns.

On the region $\nu_{p_Y(i)}(y)\ge\epsilon_i(x)$ for all $i$, we have $d=x$ and every $D_i$ vanishes by Theorem~\ref{thetaR:frozen-cone} and Corollary~\ref{energy:common-zeros}. This determines the linear form. The region contains $(1,y)$ for every $y$, and we can pair each chart generator of $X$ with a sufficiently large frozen monomial of $Y$. These pairs span in the linear coordinates of the shear.

The terminal projection of $b$ annihilates every mutable row. Its pullback is therefore linear. We determine it on the two unit factors by Theorems~\ref{thetaR:frozen-cone} and~\ref{energy:unit-criterion}. These give $b(\psi_Y y)$ on $1\otimes Y$ and zero on $X\otimes1$.
\end{proof}

Taking the coroot gradings gives $\wt_{\rm cl}(d)-\wt_{\rm cl}(x)=\sum_i D_i(x,y)\bar\alpha_i$, with no choice of base points.

\paragraph{Changing the marked vertex.}
Return to the notation of Theorem~\ref{energy:spectral-seam}.
Set $d_l(g)=D_l(v)-D_l(v_*)$. Let $y'(g)$ be the second component of
$\Phi_{21}(R_{12}^{\rm trop}g)$, with the colors of $\Sigma_{21}$
before any correction. In $Q_{\rm cl}$ set
\[ \zeta_{\rm L}(g)=\wt_{\rm cl}x(g)-\wt_{\rm cl}x(g_*),\qquad \zeta_{\rm R}(g)=\wt_{\rm cl}y'(g)-\wt_{\rm cl}y'(g_*). \]
For $l\in I$ define $\mu_l(\bar\alpha_j)=a_0\delta_{jl}-a_l\delta_{jk}$.
This is well defined since $a_k=a_0$.

\begin{corollary}\label{energy:all-marks}
On each connected component,
\begin{equation}\label{energy:all-marks-identity}
 a_0d_l(g)-a_ld_k(g)=\mu_l\bigl(\zeta_{\rm R}(g)-\zeta_{\rm L}(g)\bigr)\qquad(l\in I).
\end{equation}
Thus the polynomial at any $s_l$, together with the two weight
differences, determines the normalized coenergy by
\[ a_l H(g)=-a_0d_l(g)+\mu_l\bigl(\zeta_{\rm R}(g)-\zeta_{\rm L}(g)\bigr)+a_l\lambda(\zeta_{\rm L}(g)). \]
\end{corollary}
\begin{proof}
Subtract the preceding weight identity at $g_*$ from the one at $g$ and apply $\mu_l$. This gives~\eqref{energy:all-marks-identity}. Substitute $d_k=\lambda(\zeta_{\rm L})-H$ from~\eqref{energy:spectral-formula}.
\end{proof}

The corrected exchange preserves every invariant grading of each factor on the corresponding letter. Indeed, evaluate~\eqref{energy:balance-eq} on $(x,1)$ to see that $J_{XY}$ preserves every invariant grading of $X$. Theorem~\ref{energy:balance} then gives the assertion for both letters.

\subsection{Normalization of local coenergy}\label{energy:normalization}

The correction in Theorem~\ref{energy:unit-criterion} uses only inner mutations and a relabeling. It preserves the side on which each crystal operator acts. It also leaves the auxiliary increment $D_l$ unchanged and takes the terminal mark $l$ to $p_Y(l)$.

\begin{theorem}\label{global:top-linear}
For every color $l$, the function $L_l^{XY}(x)=D_l(x,1)$ is an integral exchange grading of $X$, with
\begin{equation}\label{energy:unit-derivative}
 \partial_i L_l^{XY}=\delta_{i,p_Y(l)}-\delta_{il}.
\end{equation}
For $k=p_Y^{-1}(0)$ the local coenergy
\begin{equation}\label{energy:unit-energy}
 H_{XY}(x,y)=L_k^{XY}(x)-D_k(x,y)
\end{equation}
vanishes whenever either letter is the unit. It is the unique local coenergy vanishing on $X\otimes1$ for which $H_{XY}+D_k$ depends only on $x$.
\end{theorem}
\begin{proof}
Choose any chart of $X$ and use it in paired charts at both ends of a word for $\check R_{XY}$. We may do so by adjoining inner mutations, which fix the auxiliary coordinate at either end. Write $g,h$ for the initial and final degrees. On mutable columns the auxiliary row goes from $e_{s_l}$ to $-e_{s_{p_Y(l)}}$.

Read this word backwards, including the auxiliary vertex. Its degree increment is $-D_l(x,y)$. In the last chart of the inverse word the auxiliary \emph{column} is $-e_{s_l}$. Thus coefficient separation~\cite[Proposition~3.13]{FZIV} gives
\begin{equation}\label{energy:inverse-aux}
 -D_l(x,y)=\ell(h)-P_l(h),
\end{equation}
where $P_l$ is the maximum tropicalization of the inverse word's dual principal polynomial at the final $s_l$. The integral linear form $\ell$ comes from the monomial in coefficient separation. The initial auxiliary coefficient occurs to the first power and cancels in the ratio.

We claim that $P_l(h)$ vanishes when $y=1$. To see this, follow a second row through the same inverse word. The degree of $x_{X,l}\otimes1$ in the first chart of the forward word is $e_{s_l}$. By~\eqref{energy:units} its image represents $1\otimes x_{X,l}$, of mutable degree $-e_{s_{p_X^{-1}(l)}}$ by the shear. Negating a mutable degree converts degree mutation into frozen row mutation. Thus the inverse word carries
\[ e_{s_{p_X^{-1}(l)}}\ \longmapsto\ -e_{s_l}. \]
The two positions have equal symmetrizing integers. Both rows follow the same inverse word, and neither auxiliary vertex is mutated. Thus the principal polynomial at $s_l$ is the same in the two calculations. Corollary~\ref{energy:common-zeros} applied to this second row therefore gives $P_l(h)=\deg_{T_{s_l}}\widehat\vartheta_g$. For $y=1$ the lower lengths of the right letter vanish, so the inequalities of~\cite[Proposition~2.16]{Tensor} hold and this degree is zero.

On $(x,1)$ we have $h=\Phi_{YX}^{-1}(1,x)$, linear in the chosen coordinates of $x$. Equation~\eqref{energy:inverse-aux} therefore proves integral linearity of $L_l^{XY}$ in every chart. To compare the forms in adjacent charts, take the chart generators and the generator obtained by mutating at $j$. The unchanged generators together with the old generator span on the closed positive side of $g_j=0$. Replacing it by the new generator gives a spanning set on the closed negative side, since its $j$th coordinate is $-1$. Thus both linear parts of degree mutation pull the new form back to the old one. The two mutations differ by $g_jB_{j,*}$ up to sign, so the new form annihilates the new row $-B_{j,*}$. This proves that $L_l^{XY}$ is an exchange grading.

On $x\otimes1$ a raise acts on the left before the exchange and on the right afterwards. Thus $A=B'=1$ in~\eqref{energy:edge-change}. Applying this to the raise of $x_{X,i}$ gives~\eqref{energy:unit-derivative}. On a general raising edge of color $i$, let $A$ indicate action on the left before the exchange and $B'$ action on the right afterwards. The change of $H_{XY}$ is
\[ (\delta_{i0}-\delta_{ik})A-(\delta_{i0}B'-\delta_{ik}A)=\delta_{i0}(A-B'). \]
This is the local rule. The value on $1\otimes Y$ follows from Corollary~\ref{energy:common-zeros}. Setting $y=1$ determines the function of $x$ in the uniqueness assertion.
\end{proof}

\begin{corollary}\label{energy:bounds}
For $k=p_Y^{-1}(0)$ and every $x\in X$ we have
\[ 0\le H_{XY}(x,y)\le L_k^{XY}(x),\qquad \max_{y\in Y}H_{XY}(x,y)=L_k^{XY}(x). \]
The nonnegative integral grading $\sum_l L_l^{XY}$ is invariant. Its zero set consists precisely of the isolated vertices of the crystal of $X$.
\end{corollary}
\begin{proof}
The shear is linear and $D_l$ is a support function. Thus $0\le D_l(x,y)\le D_l(x,1)+D_l(1,y)=L_l^{XY}(x)$. A sufficiently large frozen monomial $y$ makes every $D_l(x,y)$ zero by Corollary~\ref{energy:common-zeros}. The raise degrees in~\eqref{energy:unit-derivative} sum to zero. By the same common zero criterion the sum of the gradings vanishes exactly when every upper string length of $x$ vanishes. At level zero the comark-weighted sums of upper and lower lengths agree~\cite[Theorems~6.8 and~6.10]{FeiTheta}, so then all lower lengths vanish as well.
\end{proof}

\begin{corollary}\label{energy:normalized-transport}
Write $\check R_{XY}(x,y)=(y',x')$ and $A_l^{XY}(x,y)=L_l^{XY}(x)-D_l(x,y)$. For any exchange grading $u$ of $X$,
\[ u(x')-u(x)=-\sum_l(\partial_{p_Y(l)}u) A_l^{XY}(x,y). \]
\end{corollary}
\begin{proof}
Apply~\eqref{energy:balance-eq} to $u\circ J_{XY}^{-1}$. Subtract its value on $(x,1)$. The color permutation of $J_{XY}^{-1}$ is $p_Y$.
\end{proof}

\paragraph{Comparison with maximal weights.}
In any chart the regular degrees form the integral points of a full-dimensional rational polyhedral cone. Indeed, the order at a frozen variable is its coordinate after passage to a source chart. By coefficient separation this coordinate is linear plus a sum of maximum tropicalizations with nonpositive coefficients, the entries of the terminal frozen column. Each order is therefore concave. The source inequalities suffice by finiteness of the principal lifts, and the cone contains the nonnegative orthant. This applies also to iterated full gluings by~\cite[Theorems~2.3 and~6.2]{Tensor}.

\begin{corollary}\label{energy:top-agreement}
Grade both factors by invariant gradings, possibly with several coordinates, and suppose a common linear functional of the classical weight has a unique maximizer in each fiber, with the unit at grade zero. For any two such maxima $a,b$,
\[ D_l(a,b)=L_l^{XY}(a),\qquad H_{XY}(a,b)=0. \]
If the grades in $X$ are the nonnegative widths $L$ and the maximum is proportional to $L$, then $D_l(a,b)=\kappa_l L$, where $\kappa_l$ is its value at widths $(1,0)$.
\end{corollary}
\begin{proof}
The two factor gradings and total weight are gradings of the gluing by~\cite[Proposition~2.9]{Tensor}. In every chart the sum of the degrees of $(a,1)$ and $(1,b)$ is regular and has the maximizing weight functional at the prescribed grades. Hence it is the degree of $(a,b)$. At any mutation with nonzero full row the two summands have the same weak sign at the mutated coordinate. Otherwise the term $-[g_j]_+B_{j,*}$ would contradict additivity in the next chart. A zero row belongs to an isolated vertex, which stays isolated and has zero entry in the auxiliary row. Indeed, in the initial paired chart the row at $s_l$ pairs to two with the $l$th coroot grading on the last factor. Thus every auxiliary increment is additive on these two degrees, and $D_l(1,b)=0$. In the last assertion the degree of $a$ in a factor chart is $L$ times that of the width-one maximum, by the same uniqueness argument.
\end{proof}

\section{Reconstruction of the shift and Newton polytope}
\label{energy:shift-problem}

Fix the additive constants of local coenergy on all components. We ask when one shifted polynomial gives its values on all regular pairs.

For Theorem~\ref{energy:full-reconstruction} and its corollary we assume full gluing with exact partners and drop the reddening assumptions of Section~\ref{thetaR:section}. Fix one chart in each factor. For each $i$ expand the right chart variables in a $p_2(i)$-source chart. Define the linear form $H_i^2$ by taking $H_i^2(e_j)$ to be the greatest exponent of the frozen variable at $p_2(i)$ in the expansion of $x_j$. This defines the shear $\Phi_{12}$ without using crystal operators.

Write $\Theta_a$ for the regular points of factor $a$. We use the domain and its mutable projection
\[ \mathcal D=\Phi_{12}^{-1}(\Theta_1\times\Theta_2),\qquad \Omega=\{v\in\mathbb Z^m:(v,z)\in\mathcal D\text{ for some }z\in\mathbb Z^I\}. \]
Here $m$ is the number of mutable vertices of the gluing, including the $s_i$. We need no identification of $\mathcal D$ with the regular points of the glued seed.

\subsection{The domain of regular pairs}

Let $\Omega_a$ consist of the mutable degrees of factor $a$ with finite principal lift at frozen degree zero. The degrees with finite principal lift form an additive monoid in the chosen chart by~\cite[Proposition~7.1 and Theorem~7.5]{GHKK}. We take the slice with zero auxiliary degrees. Only mutable directions contribute bends, so one independent principal coefficient per mutable vertex records all bending exponents. Translation by a frozen degree multiplies the series by the corresponding monomial and preserves finiteness.

With the $s_i$ between the left and right inner vertices, we obtain
\begin{equation}\label{energy:projection}
 \Omega=\Omega_1\times\mathbb Z^I\times\Omega_2\supseteq\mathbb N^m .
\end{equation}
Indeed, the shear changes only frozen degrees of the factors. For $v$ in the product write $(x^0,y^0)=\Phi_{12}(v,0)$. Since $H_i^2(0,z)=z_{p_2(i)}$, the frozen orders give
\[ (v,z)\in\mathcal D\quad\Longleftrightarrow\quad z_{p_2(i)}\ge\max\{-\nu_i^1(x^0),-\nu_{p_2(i)}^2(y^0)\}\quad(i\in I) \]
by~\cite[Lemma~1.1]{FeiTheta}. Thus every fiber over $\Omega$ is a translate of $\mathbb N^I$, since $p_2$ permutes $I$. Moreover $H_i^2(e_j)\ge0$ by regularity of cluster variables at the frozen divisors. Hence every $e_j$ belongs to $\mathcal D$, as its image is a pair of cluster monomial degrees.

\subsection{Existence and the smallest Newton polytope}

\begin{theorem}
\label{energy:full-reconstruction}
Let $H:\mathcal D\to\mathbb Z$. Any identity
\begin{equation}\label{energy:full-newton-identity}
 H(g)=\langle c,g\rangle+\operatorname{Trop}_{\min}P(v)
 \qquad(g=(v,z)\in\mathcal D)
\end{equation}
with $P\in\mathbb Z_{\ge0}[Y_1,\ldots,Y_m]$ and $P(0)=1$ forces $c_j=H(e_j)$ at every vertex. With this choice of $c$, a solution exists exactly when the following conditions hold.
\begin{enumerate}
\item $H(v,z)-\langle c,(v,z)\rangle$ depends only on $v$. Denote its value by $h(v)$.
\item $h\le0$ on $\Omega$, and for $v,w\in\Omega$ and $d\in\mathbb Z_{>0}$ we have
\[ h(dv)=dh(v),\qquad h(v+w)\ge h(v)+h(w). \]
\item For each mutable vertex $j$ we have
\[ U_j:=\sup_{v\in\Omega}\big(h(v+e_j)-h(v)\big)<\infty. \]
\end{enumerate}
When these conditions hold, consider all $w\in\Omega$ for which $w\pm e_j\in\Omega$ and the forward and backward differences agree in every coordinate. Let $E_H$ consist of the vectors $a$ defined at these points by
\begin{equation}\label{energy:forced-differences}
 a_j=h(w+e_j)-h(w)=h(w)-h(w-e_j)\qquad(1\le j\le m).
\end{equation}
Then $E_H$ is the intersection of the supports of all solutions, and $\sum_{a\in E_H}Y^a$ is itself a solution. The possible Newton polytopes are exactly the lattice polytopes $Q$ satisfying
\begin{equation}\label{energy:intrinsic-polytope}
 K_{\min}:=\operatorname{conv} E_H\ \subseteq\ Q\ \subseteq\
 K_H:=\{b\in\mathbb R^m:\langle b,v\rangle\ge h(v)\text{ for all }v\in\Omega\}.
\end{equation}
The vertex set of $K_{\min}$ is $E_H$, and $\max_{a\in E_H}a_j=U_j$.
\end{theorem}
\begin{proof}
Since $P(0)=1$, the minimum tropicalization vanishes on $\mathbb N^m$. Evaluating at $e_j$ forces the shift. The minimum of the linear forms from $\supp P$ has the first two properties. An exponent $a$ minimizing at $v$ gives $h(v+e_j)-h(v)\le a_j$, so finiteness of the support gives the third.

Conversely, $h(e_j)=0$ by the choice of $c$. Since $\Omega$ is an additive monoid containing $\mathbb N^m$, Lemma~\ref{energy:integral-majorants} gives a finite set of linear forms with nonnegative integral coefficients whose minimum is $h$. We may include the zero form since $h\le0$. Summing the corresponding monomials gives a solution. Proposition~\ref{energy:forced-support} proves the remaining assertions.
\end{proof}

Condition~(1) can be tested on unit steps in the exterior directions, since two lifts in one fiber can both reach their coordinatewise maximum. For a fixed $H$ admitting a solution, the polytope is unique exactly when all lattice points of $K_H$ belong to $K_{\min}$. Indeed any lattice point of $K_H$ may be adjoined to $E_H$.

\begin{corollary}\label{energy:uniform-reconstruction}
The Newton polytope in~\eqref{energy:full-newton-identity} is unique for every $H$ admitting such a formula if and only if both factors have finite principal lifts in every mutable degree. In this case condition~(3) is automatic and $U_j=-h(-e_j)$.
\end{corollary}
\begin{proof}
By~\eqref{energy:projection} the finiteness condition means $\Omega=\mathbb Z^m$. Then $K_H=K_{\min}$ by Proposition~\ref{energy:forced-support}, since the dual cone of the lattice is zero. Superadditivity applied to $v+e_j$ and $-e_j$ bounds the difference by $-h(-e_j)$, with equality at $v=-e_j$.

If $\Omega$ is proper, it contains no strictly negative vector, since adding nonnegative vectors to its multiples would fill the lattice. Thus every $v\in\Omega$ has some $v_j\ge0$. For $a=2(1,\ldots,1)$ the polynomials
\[ P=1+\sum_{j=1}^m Y^{a-e_j},\qquad Q=P+Y^a \]
have the same minimum on $\Omega$ since $\langle a-e_j,v\rangle\le\langle a,v\rangle$ for such a $j$. Their minima differ at $(-1,\ldots,-1)$.
\end{proof}

For the necessity of condition~(3) and a nonconstant coenergy with distinct Newton polytopes, see Appendix~\ref{app:reconstruction}. We now return to full gluing as in Theorem~\ref{thetaR:full} with a connected affine boundary.

\subsection{Tests for a proposed shift}

\begin{lemma}\label{energy:shift-width}
Suppose~\eqref{energy:full-newton-identity} holds up to an additive constant on each component. Let $g_-,g_0,g_+$ lie in one component, in arithmetic progression, with mutable parts $-v,0,v$. Then
\[ \max_{a\in\operatorname{Newt}(P)}\langle a,v\rangle -\min_{a\in\operatorname{Newt}(P)}\langle a,v\rangle =2H(g_0)-H(g_-)-H(g_+). \]

\end{lemma}
\begin{proof}
The second difference cancels the linear term and the component constant. The minimum of $\langle a,-v\rangle$ is the negative of the maximum of $\langle a,v\rangle$.
\end{proof}

When width zero is allowed and $H(x\otimes1)=H(1\otimes y)=0$, the shift vanishes at every vertex of the left factor, including the $s_i$. For a generator $Z_j$ of the right seed, applying the shear to $e_j$ gives
\[ c_j=H\!\left(\prod_{i\in I}x_i^{\varphi_i(Z_j)}\otimes Z_j\right), \]
where $x_i$ is the frozen variable of color $i$ on the left. For a family restricted to positive widths, we may still recover $c_j$ as $H(b+e_j)-H(b)$ whenever both degrees occur and $b$ has nonnegative mutable coordinates.

On a finite set of crystal elements, for instance a single bidegree, we can test a proposed Newton polytope $K$ directly. Let $g_x$ denote the degree of $x$ in the chosen chart. Write $m_K(g)=\min_{a\in K}\langle a,g\rangle$, taking the exponents after any prescribed monomial substitution and extending them by zero on unused coordinates. The function $\langle c,g_x\rangle+m_K(g_x)$ has the required increments if
and only if each raising edge $x\to y$ satisfies
\[ \langle c,g_y-g_x\rangle=\omega(x\to y)-m_K(g_y)+m_K(g_x). \]
For absolute values impose also
$\langle c,g_x\rangle=H(x)-m_K(g_x)$ at one vertex per component.
Indeed the edge equations determine the values up to a constant on
each component. An integral shift exists precisely when the right
side of the system belongs to the lattice generated by its columns.
The integral kernel gives all differences between solutions.

\section{Affine braid relations and interaction coenergy}\label{sec:global-coenergy}

We use the exchanges of Theorem~\ref{energy:unit-criterion} and the local coenergy~\eqref{energy:unit-energy}. In a sequence of exchanges each factor carries its own affine degree. We express its change as a difference of two functions of the position and chart, up to a linear form. The values on tensors with a single nonunit letter determine this form. For a subset of factors the sum of the changes has a simpler description. A single cut records the entire gain, and two maximization problems determine the linear terms.

\subsection{The change of each affine degree}\label{global:prefix}
Let $B_1,\ldots,B_m$ be factors as in Section~\ref{energy:unit-section}, with $m\ge2$. Glue along all colors and distinguish the factors by their original indices even when some are equal. In a paired chart write $s_{d,i}$ for the joining vertex of color $i$ between positions $d$ and $d+1$. Set $e_{s_{0,i}}=0$ and $s_{m,i}=f_i$, the exterior vertex. If a factor $Y$ with partner permutation $p_Y$ occupies position $d$, the tensor with its frozen letter $x_{Y,i}$ there and units elsewhere has degree
\begin{equation}\label{global:pure-boundary}
 g_d(i)=e_{s_{d,i}}-e_{s_{d-1,p_Y^{-1}(i)}}.
\end{equation}
Indeed the shear subtracts the lower lengths of this letter at the preceding joining vertices. Appending units does not change the degree.

Fix a starting chart $c$. Pass to a paired chart and then perform adjacent exchanges using Lemma~\ref{thetaR:adjacent-locality}. At each stage $v$ use the entire word from $c$. Write $g^v$ for the transported degree and $P_j^v$ for the maximum tropicalization of the dual principal polynomial $F^\vee_{j,v}$ based at $c$, as a function of the initial mutable degree. Write $P^v$ for the column of these functions. In a paired chart abbreviate
\[ P_{d,i}^v=P_{s_{d,i}}^v,\qquad P_d^v=P_{d,0}^v,\qquad J_d^v=P_{d-1}^v-P_d^v, \]
with $P_{0,i}^v=P_{m,i}^v=0$. Here and in Section~\ref{sec:total}, $\equiv$ denotes equality modulo integral linear forms in the full initial degree, including its exterior coordinates.

Write $B_v$ for the matrix of mutable rows in chart $v$, including the exterior columns. For any integral covector $\xi$ at $v$, coefficient separation~\cite[Proposition~3.13]{FZIV} gives
\begin{equation}\label{global:sep-mod}
 \langle \xi,g^v\rangle\equiv(B_v\xi)^{\mathsf T}P^v .
\end{equation}
In particular, let $b^v,b^w$ be the columns of an auxiliary vertex on the mutable rows at stages $v,w$. Applying~\eqref{global:sep-mod} twice, with the same starting chart $c$, gives its degree increment as
\[ \Delta g_{\rm aux}\equiv (b^w)^{\mathsf T}P^w-(b^v)^{\mathsf T}P^v . \]
We can prescribe the auxiliary row at $v$ by mutating it back to $c$. The auxiliary degree at $c$ cancels in the difference, and adjoining the vertex leaves the principal polynomials at all old positions unchanged.
\begin{lemma}\label{global:crossing}
Suppose an exchange at positions $d,d+1$ takes the paired chart $v$ to $w$. Its local coenergy satisfies
\begin{equation}\label{global:crossing-law}
 H\equiv P_{d-1}^v+P_{d+1}^v-P_d^v-P_d^w .
\end{equation}
Consequently, if a factor moves from position $a$ to position $b$ along any word of adjacent exchanges from $v$ to $w$, its affine degree changes by $J_b^w-J_a^v$ modulo an integral linear form.
\end{lemma}
\begin{proof}
Let $x\in X$, $y\in Y$ be the two letters and set $k=p_Y^{-1}(0)$. We compute the two terms of $H=L_k^{XY}(x)-D_k(x,y)$ in the same initial coordinates.

At a joining vertex of color $i$, the exchange row pairs with a grading of the right factor by the degree of an $i$-raise. For a grading of the left factor the sign is reversed~\cite[Proposition~2.9 and Theorem~5.3]{Tensor}. For $L_k^{XY}$ on position $d$, the pairings at $d-1$ and $d$ are therefore $\delta_{i0}-\delta_{ik}$ and its negative by~\eqref{energy:unit-derivative}. All other pairings vanish. Equation~\eqref{global:sep-mod} gives
\[ L_k^{XY}(x)\equiv P_{d-1}^v-P_{d-1,k}^v-P_d^v+P_{d,k}^v . \]

For $D_k$ follow the negative mutable degree of the tensor with $x_{Y,0}$ at position $d+1$ and units elsewhere. The exchange moves this letter to position $d$ by~\eqref{energy:units}. By~\eqref{global:pure-boundary} the corresponding frozen row changes as follows.
\[ (e_{s_{d,k}}-e_{s_{d+1,0}})|_{\rm mut}\ \longmapsto\ (-e_{s_{d,0}}+e_{s_{d-1,k}})|_{\rm mut}. \]
Indeed negating degree mutation gives frozen row mutation. Choose the auxiliary symmetrizing integer $d_0$. Since $d_k=d_0$, its columns at the two stages are the negatives of these rows. The word mutates only inside the pair. There the initial row is $e_{s_{d,k}}$, and the mutable coordinates agree with those of the pair by the shear. The extra entry at $d+1$ cannot affect any mutation inside the pair. The increment is therefore $D_k(x,y)$, giving
\[ D_k(x,y)\equiv P_d^w-P_{d-1,k}^w+P_{d,k}^v-P_{d+1}^v . \]

The exchange fixes the exterior colors of the pair. Thus the lift neither mutates nor relabels any joining vertex outside position $d$. In particular $P_{d-1,k}^v=P_{d-1,k}^w$. Subtracting cancels these terms and the two copies of $P_{d,k}^v$, giving~\eqref{global:crossing-law}. At either end the same computation uses $P_{0,i}=P_{m,i}=0$.

The factors moving left and right gain $H$ and $-H$, respectively. In terms of $J$ these gains satisfy
\[ H\equiv J_d^w-J_{d+1}^v,\qquad -H\equiv J_{d+1}^w-J_d^v . \]
For a stationary factor the difference is zero. Along the path of any one factor, each intermediate value of $J$ occurs twice with opposite signs.
\end{proof}

\begin{theorem}\label{global:affine-braid}
The exchanges on affinizations given by~\eqref{combined:spectral-lift} satisfy the symmetric group relations. In particular
\[ H_{YX}(\check R_{XY}(x,y))=H_{XY}(x,y). \]
For two consecutive groups of factors $P,Q$, exchange $P$ and $Q$ by crossing each factor of $P$ once with each factor of $Q$, preserving the order within each group. The sum of the local coenergies at these crossings equals $H_{P,Q}$ for the two fully glued groups.
\end{theorem}
\begin{proof}
\emph{The linear term.}
Start in a paired chart $c$, so $J_a^c=0$ for every $a$. Let $u_{ij}$ be the degree of the tensor whose only nonunit letter is the $j$th chart generator of factor $i$, including frozen generators. These degrees form a lattice basis, since they are the inverse images of the coordinate vectors under the unimodular shear $\Phi_c$. Write $\gamma=\Phi_c g$, so $g=\sum_{i,j}\gamma_{ij}u_{ij}$ with possibly negative coefficients. If factor $a$ moves to position $b$ and the word ends in a paired chart $w$, its affine degree increases by
\begin{equation}\label{global:exact-gain}
 J_b^w(g)-\sum_{i,j}\gamma_{ij}J_b^w(u_{ij}).
\end{equation}
Indeed, by Lemma~\ref{global:crossing} the gain is $J_b^w+\lambda$ for an integral linear form $\lambda$. On each $u_{ij}$ every crossing has at least one unit letter by~\eqref{energy:units}. Hence $\lambda(u_{ij})=-J_b^w(u_{ij})$, which determines $\lambda$ on the full lattice.

\emph{Two words for the same permutation.}
The words give the same direct seed isomorphism by Corollary~\ref{energy:symmetric}. Align their terminal paired charts by mutations within the individual factors. Such mutations leave the joining variables and their principal polynomials unchanged. Now follow one word by the inverse of the other. Setting the exterior variables to one gives a period of the ordinary indexed cluster pattern. By~\cite[Theorem~5.22]{NakanishiSync} the same word with the same relabeling is a period of the dual pattern with principal coefficients. The two terminal dual clusters therefore agree with their indices. Specializing their initial cluster variables to one identifies the terminal $F$-polynomials.

The position $b$ of each factor is the same for the two words. Thus~\eqref{global:exact-gain} gives equality of its two gains. This proves the symmetric group relations on affinizations. In particular a factor that moves left and then back gains $H_{XY}(x,y)$ and loses $H_{YX}(\check R_{XY}(x,y))$, proving reciprocity.

\emph{Exchanging two groups.}
It suffices by locality to take $m=r+t$, where $P$ has $r$ factors and $Q$ has $t$. By Corollary~\ref{energy:symmetric} the successive crossings realize $\check R_{P,Q}$. Each crossing contributes its coenergy to the gain of exactly one factor of $Q$. If $v,w$ are the initial and final paired charts, this total gain is congruent to
\[ \sum_{b=1}^t J_b^w-\sum_{a=r+1}^m J_a^v=-P_t^w-P_r^v . \]
For the grouped exchange Lemma~\ref{global:crossing} with two factors gives the same two terms. The cut between the groups is at $r$ before the exchange and at $t$ afterwards. The charts $v,w$ are paired for the respective cuts by associativity of gluing~\cite[Theorem~5.3]{Tensor}. We can therefore align the two terminal charts by mutations within the groups, keeping the cut fixed. The period argument identifies the polynomial there. Finally both gains vanish on every $u_{ij}$, so the linear difference is zero.
\end{proof}
\paragraph{Rational multipliers.} The rational multipliers on independent coefficients also satisfy the relations of Theorem~\ref{global:affine-braid}. Use $\mathcal E_{\max}$ of Proposition~\ref{energy:spectral-covariance} with grading $L_k^{XY}$, multiplying the parameter of the factor moving left and dividing that of the other factor by this function. To pull a local multiplier back to the full coefficient torus, group the pair as one factor and use the monomial shear. The mutable coordinates of the pair stay fixed, while the grading character uses the full projection to the left letter of the pair. This shear commutes with inner mutations by the proof of Proposition~\ref{energy:spectral-covariance}. Before tropicalization, coefficient separation gives the calculation of Lemma~\ref{global:crossing} multiplicatively, modulo Laurent monomials with coefficient one. In place of $J_d^v$ one uses the quotient of the dual principal polynomials at $s_{d-1,0}$ and $s_{d,0}$, with boundary values one for the polynomials. Thus the ratio of the two multipliers being compared in the theorem is a monomial with coefficient one. By the tropical identity its exponent pairs to zero with every $u_{ij}$, so the ratio is one.

\subsection{Affine degrees of subsets of factors}

Fix a tensor of degree $g$ and let $E=\{1,\ldots,m\}$ index its factors in their original order. For $S\subseteq E$ move the factors in $S$ to the first $|S|$ positions. Write $C_g(S)$ for the sum of their affine degree changes, with a gain counted positively.

\begin{corollary}[Submodularity]\label{global:subsets}
The function $C_g$ is well defined, nonnegative and submodular, with $C_g(\varnothing)=C_g(E)=0$. More precisely, suppose the first $|S|$ positions contain $S$ and the next two contain $i,j$ in that order. Write $Si=S\cup\{i\}$ and similarly for $Sj,Sij$. The local coenergy of crossing $i,j$ is
\begin{equation}\label{global:submodular}
 H=C_g(Si)+C_g(Sj)-C_g(S)-C_g(Sij).
\end{equation}
For a paired starting chart, let $w$ be a terminal paired chart with $S$ first and set $r=|S|$. In the notation of~\eqref{global:exact-gain},
\[ C_g(S)=\sum_{i,j}\gamma_{ij}P_r^w(u_{ij})-P_r^w(g). \]
In particular, $C_g(S)$ is concave in $g$ in this chart.
\end{corollary}
\begin{proof}
Theorem~\ref{global:affine-braid} gives independence of the word for a fixed final order. Exchanges within $S$ or its complement preserve the sum. We can move $S$ to the front preserving both internal orders, so each crossing contributes a nonnegative gain by Corollary~\ref{energy:bounds}. Conservation gives the two boundary values.

Before the indicated crossing, the gain of $j$ from its original position is $C_g(Sij)-C_g(Si)$. Afterwards it is $C_g(Sj)-C_g(S)$. The increase is $H$, proving~\eqref{global:submodular}. Its nonnegativity says that adjoining $j$ contributes weakly less as the set grows, which is submodularity. Finally sum~\eqref{global:exact-gain} over the first $r$ final positions. The sum of the $J_b^w$ is $-P_r^w$, the negative of a maximum of linear forms.
\end{proof}

If we first permute the tensor, obtaining degree $\tilde g$ and gains $\Delta_i$, then, keeping the original indices, we have
\begin{equation}\label{global:subset-transport}
 C_{\tilde g}(S)=C_g(S)-\sum_{i\in S}\Delta_i .
\end{equation}
Indeed we may follow this permutation by any word moving $S$ to the front.
\subsection{Moving one factor to either end}\label{global:degree-transport}
Let $b=b_1\otimes\cdots\otimes b_m$ with $b_q\in B_q$. Write $\check R_{pq}$ and $H_{pq}$ for the normalized exchange and local coenergy of $B_p,B_q$. Starting afresh at $b$ for each $q$, move factor $q$ successively past factors $q-1,\ldots,1$. Let $T_{pq}(b)$ be the adjacent pair just before the crossing with $p$. Its left entry is $b_p$ since all previous crossings took place to its right. We define the \emph{interaction coenergy} by
\begin{equation}\label{global:transport-definition}
                       D(b)=\sum_{q=2}^m\sum_{p<q}H_{pq}(T_{pq}(b)).
\end{equation}
For example, if
$\check R_{23}(b_2\otimes b_3)=\widetilde b_3\otimes\widetilde b_2$,
then
\[ D(b_1\otimes b_2\otimes b_3) =H_{12}(b_1\otimes b_2)+H_{23}(b_2\otimes b_3) +H_{13}(b_1\otimes\widetilde b_3). \]
Write $W_q$ for this move to the front and $t_q$ for its terminal paired chart. For the other direction, start afresh for each $a$ and move $b_a$ past $b_{a+1},\ldots,b_m$. Write $V_a$ for the word, $t_a^\rightarrow$ for the terminal paired chart and $K_a$ for the sum of the local coenergies in this move. Thus $W_1,V_m$ are empty and $K_m=0$. All moves start in the same paired chart $t$, possibly after a common change of charts from $c$. Section~\ref{sec:total} adds the intrinsic terms.

Moving $a$ to the right end gives the other factors a total gain of $K_a$. Thus the two interaction sums are
\[ D=\sum_{a\in E}C_g(\{a\}),\qquad \sum_{a\in E}K_a=\sum_{a\in E} C_g(E\setminus\{a\}). \]
Each index occurs once in the first family and $m-1$ times in the second.

\begin{theorem}\label{global:prefix-cancel}
Let $\mathcal F$ be a finite family of subsets of $E$, with repetitions allowed, in which every index occurs equally often. Then $\sum_{S\in\mathcal F}C_g(S)$ is invariant under the exchanges, carrying the subsets with their indices. In any starting chart $c$, choose a common path to a paired chart $t$ and, for each $S$, a word from $t$ to a paired chart $w_S$ with $S$ first. Then
\[ \sum_{S\in\mathcal F}C_g(S)\equiv-\sum_{S\in\mathcal F}P_{|S|}^{w_S}. \]
In particular,
\begin{equation}\label{global:two-sums}
 D\equiv-\sum_{q=1}^m P_1^{t_q},\qquad
 \sum_{a=1}^m K_a\equiv-\sum_{a=1}^m P_{m-1}^{t_a^\rightarrow}.
\end{equation}
Each such sum has a shifted polynomial formula. Multiply the dual principal polynomials whose maxima occur on the right, using $1$ at cuts $0,m$. For the resulting product $G$, take $Z^\beta G(Z^{-1})$ with $\beta_j=\deg_{Z_j}G$. The shift at $j$ is the value of the sum at $e_j$.
\end{theorem}
\begin{proof}
Invariance follows by summing~\eqref{global:subset-transport}, since $\sum_i\Delta_i=0$. For each $S$, Lemma~\ref{global:crossing} gives
\[ C_g(S)\equiv-P_{|S|}^{w_S}-\sum_{a\in S}J_a^t . \]
Every $J_a^t$ occurs with the same multiplicity and $\sum_a J_a^t=0$. This proves the congruence and explains why the stationary moves enter~\eqref{global:two-sums} when $c\ne t$. Each principal polynomial has a greatest monomial for divisibility, with coefficient one~\cite[Corollary~2.15]{FujiwaraGyoda}. Reflection therefore gives a polynomial with constant term one. Its minimum tropicalization vanishes on the coordinate vectors, determining the shift.
\end{proof}

\subsection{The two maxima of a subset gain}\label{global:maximum}

The two linear terms, before and after reflection of the polynomial, have a common interpretation. Each is the largest gain we can obtain by varying the letters on one side of the partition $S,S^c$.

For factors $X,Y$ write
\[ L^{XY}=L^{XY}_{p_Y^{-1}(0)},\qquad \bar L^{XY}=L^{YX}\circ J_{YX}, \]
where $J_{YX}$ is the automorphism of $Y$ in Theorem~\ref{energy:unit-criterion}. For $q\in S$ let $X_q$ be the product of the factors $B_p$ with $p<q$ and $p\notin S$. For $p\notin S$ let $Y_p$ be the product of the factors $B_q$ with $q>p$ and $q\in S$. Keep the original order in both products. Define two integral linear forms in the paired chart by
\[ A_S(g)=\sum_{p\notin S}L^{B_p Y_p}(b_p),\qquad
   B_S(g)=\sum_{q\in S}\bar L^{X_q B_q}(b_q), \]
omitting any term with an empty product. Linearity follows from Theorem~\ref{global:top-linear} and the shear.

\begin{theorem}\label{global:sharp-shift}
Start in a paired chart and move $S$ to the front. Let $F$ be the dual principal polynomial at the cut of color zero immediately after $S$ in the final chart. Take $F=1$ if $S=\varnothing$ or $S=E$. Write $\beta_j=\deg_{Z_j} F$, $F^*(Z)=Z^\beta F(Z^{-1})$ and $v=g_{\rm mut}$. Then
\begin{equation}\label{global:reflected-gain}
\begin{aligned}
 C_g(S)&=A_S(g)-\operatorname{Trop}_{\max}F(v)\\
       &=B_S(g)+\operatorname{Trop}_{\min}F^*(v).
\end{aligned}
\end{equation}
If we fix the letters outside $S$, the maximum of $C_g(S)$ is $A_S(g)$. If we fix the letters in $S$, the maximum is $B_S(g)$. In each case the other letters range over all regular points of their factors, and frozen monomials suffice to attain the maximum. In particular,
\[ \langle\beta,v\rangle=A_S(g)-B_S(g). \]
\end{theorem}
\begin{proof}
\emph{One crossing.}
When $\nu_{p_Y(i)}(y)\ge\epsilon_i(x)$ for all $i$, Corollary~\ref{energy:common-zeros} gives $H_{XY}(x,y)=L^{XY}(x)$. By Theorems~\ref{thetaR:frozen-cone} and~\ref{energy:unit-criterion}, the new letter of $Y$ is $\psi_Y^{-1}(\psi_Y y+\wt(x))$. Thus its frozen translation is $\wt(x)$ with entries permuted by $p_Y$.

In the other direction suppose $\nu_i(x)\ge\varphi_i(y)$ for all $i$. By~\eqref{energy:inverse-cone} the exchange gives $(J_{YX}y,x-\wt(y))$. The reversed pair satisfies
\[ \nu_{p_X(j)}(x-\wt(y))\ge\epsilon_{p_X(j)}(y)=\epsilon_j(J_{YX}y). \]
The first case and reciprocity in Theorem~\ref{global:affine-braid} therefore give $H_{XY}(x,y)=\bar L^{XY}(y)$.

\emph{Moving the letters of $S$ to the front.}
Read from right to left. At $p\notin S$ move $b_p$ across the letters already collected in $Y_p$, treating them as one letter by Theorem~\ref{global:affine-braid}. At $q\in S$ simply prepend $b_q$ to the collected group. This moves $S$ to the front in its original order. If the first case applies at every crossing with a group, the gain is $A_S(g)$. Reading from left to right instead, collect the factors outside $S$ and move each $b_q$ with $q\in S$ across $X_q$. The second case gives $B_S(g)$ if it applies throughout.

In either procedure, adjoining a letter to a group takes the minimum of their frozen orders in the corresponding colors~\cite[(2.4)]{Tensor}. A crossing as above decreases any order of the group by at most $\max_i|\wt_i(b_j)|$, where $b_j$ is the letter crossing it. With the crossing letters fixed, give every letter to be collected the same frozen exponent $N$ in every color. Choose $N$ larger than the sum over the crossing letters of $\max_i(\epsilon_i(b_j)+\varphi_i(b_j)+|\wt_i(b_j)|)$. Then the required inequalities hold at every step. This realizes both asserted values.

\emph{Identification of the linear terms.}
By Corollary~\ref{global:subsets}, $C_g(S)+\operatorname{Trop}_{\max}F(v)$ is linear in $g$. It agrees with $C_g(S)$ for $v\le0$ since $F(0)=1$. We determine it on a spanning set.

Take any tensor whose inner coordinates are nonpositive. Add $jN$ to every frozen coordinate of $b_j$, for $1\le j\le m$. By~\eqref{global:pure-boundary} every joining coordinate decreases by $N$. The weights are unchanged, since both string lengths in every color increase by $jN$. For large $N$ the first case now applies throughout the right-to-left procedure. Indeed at position $p$ every letter collected to its right started with orders at least $(p+1)N$, and the total possible decrease is bounded independently of $N$. The required upper lengths are $\epsilon_i(b_p)+pN$. Hence the linear form agrees with $A_S$ on this translated tensor. Subtracting the same equality for the translated tensor of units gives agreement on the original degree. Such degrees span, since arbitrary inner coordinates can be made regular by sufficiently large frozen powers and the shear is invertible.

Similarly $C_g(S)-\operatorname{Trop}_{\min}F^*(v)$ is linear and agrees with $C_g(S)$ for $v\ge0$, since $F^*(0)=1$. Start with nonnegative inner coordinates and add $(m+1-j)N$ at every frozen position of $b_j$. Each joining coordinate increases by $N$. At $q$ the letters collected on the left started with orders at least $(m+2-q)N$, whereas the required lower lengths are $\varphi_i(b_q)+(m+1-q)N$. The same subtraction identifies the linear form with $B_S$. This proves~\eqref{global:reflected-gain}. Both polynomials have constant term one, so the values already attained are upper bounds. Comparing the two lines gives the formula for $\beta$.
\end{proof}

For two factors and $S=\{2\}$ the two maxima are
\[ \max_y H_{XY}(x,y)=L^{XY}(x),\qquad \max_x H_{XY}(x,y)=\bar L^{XY}(y). \]
The first recovers Corollary~\ref{energy:bounds}. We use the second in Proposition~\ref{kr:pseven-all}.

\paragraph{The interaction sums.}
Continue to take $c=t$ paired. For $S=\{q\}$ the first linear term in~\eqref{global:reflected-gain} is a sum over $p<q$. Write $p_q$ for the partner of $B_q$, $k_q=p_q^{-1}(0)$ and $g$ for the degree in $t$. Summing over $q$, define $u$ by
\[ \langle u,g\rangle=\sum_{p<q} L^{B_p B_q}_{k_q}(b_p). \]
In independent maximum coordinates $y$, let $\mathcal D_{\max}$ be the product of the normalized local multipliers for the moves $W_q$, each pulled back to the initial torus. For minimum coordinates $V=y^{-1}$ set $\mathcal D_{\min}(V)=\mathcal D_{\max}(V^{-1})^{-1}$.

\begin{theorem}\label{global:full-markers}
Let $F_q^\vee=F^\vee_{s_{1,0},t_q}$, $G(Z)=\prod_{q=2}^m F_q^\vee(Z)$ and $P_{\rm glob}(Z)=Z^\beta G(Z^{-1})$ with $\beta_j=\deg_{Z_j}G$, extended by zero on exterior indices. Then
\begin{equation}\label{global:full-marker-product}
 \mathcal D_{\min}(V)=V^{u-\beta}P_{\rm glob}(V_{\rm mut}),\qquad
 D(b)=\langle u,g\rangle-\sum_{q=2}^m P_1^{t_q}(g).
\end{equation}
For $a<m$ let $Y=B_{a+1}*\cdots*B_m$. Then $K_a=L^{B_aY}(b_a)-P_{m-1}^{t_a^\rightarrow}(g)$.
\end{theorem}
\begin{proof}
For $W_q$ follow the auxiliary row given by the negative degree of the frozen letter $x_{B_q,0}$, as in Lemma~\ref{global:crossing}. Its initial and terminal rows on mutable columns are
\begin{equation}\label{global:full-unit-column}
 (e_{s_{q-1,k_q}}-e_{s_{q,0}})|_{\rm mut},\qquad -e_{s_{1,0}}.
\end{equation}
The only possible negative initial entry is at a position never mutated by $W_q$. Lemma~\ref{energy:marked-coefficient} gives the coefficient ratio $F_q^\vee$. Up to the crossing with $B_p$ all mutations are to its right. Thus its grading character pulls back to the monomial given by the original projection to $B_p$. Indeed the intervening exchange rows pair to zero with this grading by~\cite[Proposition~2.9 and Theorem~5.3]{Tensor}, so no binomial factor enters the character under mutation. The product of these monomials is $y^u$. Dividing by $G$ and passing to minimum coordinates gives~\eqref{global:full-marker-product}.

For $K_a$ use~\eqref{global:reflected-gain} with $S=E\setminus\{a\}$. The only possible summand of $A_S$ is the term at $a$.
\end{proof}

The second line of~\eqref{global:reflected-gain} gives the corresponding shifts after reflection. For $D$ and $K_a$, respectively, they are
\[ \langle u-\beta,g\rangle=\sum_{q=2}^m \bar L^{B_1*\cdots*B_{q-1},B_q}(b_q),\qquad
   \sum_{q>a}\bar L^{B_a,B_q}(b_q). \]
If the $F_q^\vee$ are quotient polynomials of modules $M_q$ over one algebra, then $P_{\rm glob}$ is the submodule polynomial of $\bigoplus_{q=2}^m M_q$ by~\eqref{energy:seam-character-ratio} and multiplicativity~\cite[Proposition~3.2]{DWZRep}. In general each reflected polynomial is the corresponding principal polynomial for the opposite matrix~\cite[Proposition~5.3]{FZIV}. Taking a separate copy of this pattern for each word and identifying the coefficient variables gives the product even when the terminal variables lie in different clusters.

\subsection{Comparison with geometric scales}\label{global:full-comparison}
\label{global:scale-transport}
Suppose the adjacent $R$-matrices admit geometric lifts as in
Theorem~\ref{energy:scale-separation}. Here $T_{pq}$ gives the adjacent
pair just before factors $p$ and $q$ cross. Let $\sigma_q$ be the initial
scale of factor $q$ and $\sigma'_{q,1}$ its scale at the front
after $W_q$. The ratios \eqref{energy:scale-ratio} telescope to
\begin{equation}\label{global:scale-sweeps}
 \mathcal D_{\rm sc}(x)=\prod_{p<q}T_{pq}^*\mathcal E_{pq}
            =\prod_{q=2}^m\frac{W_q^*\sigma'_{q,1}}{\sigma_q}.
\end{equation}
Suppose each $W_q$ is realized by a cluster transformation in compatible charts and both scales are monomials in the corresponding cluster variables, allowing frozen powers. Then~\eqref{energy:scale-F} expresses the ratio as a monomial times powers of the terminal principal $F$-polynomials.

Suppose the lifts tropicalize to the corrected exchanges with our marked actions. On each component $A$ of the pair crystal, $\operatorname{Trop}_{\min}\mathcal E_{pq}-H_{pq}$ is a constant $c_{pq,A}$ by~\eqref{energy:tropical-normalized}. Write $A_{pq}(b)$ for the component containing $T_{pq}(b)$. By~\eqref{global:transport-definition},
\[ \operatorname{Trop}_{\min}\mathcal D_{\rm sc}(b)=D(b)+\sum_{p<q}c_{pq,A_{pq}(b)}. \]
Each $A_{pq}(b)$ is constant along crystal edges, since strictness followed by projection gives an edge or a point. Subtracting the value at a reference $b_*$ on the same component gives $D(b)-D(b_*)$, which equals $D(b)$ if $D(b_*)=0$. To include intrinsic terms with lifts $\mathcal I_q$, multiply~\eqref{global:scale-sweeps} by $\prod_q W_q^*\mathcal I_q$, evaluating each lift on the first factor after $W_q$.

\paragraph{The boundary scale on a full amalgamation.}
The following ratio is defined directly on the cluster torus. In fixed color names set $r_0=1$, $r_d=x_{s_{d,0}}$ for
$1\le d<m$ and $r_m=x_{f_0}$. Write $r'_{q,1}$ for the variable at
$s_{1,0}$ after $W_q$. Taking
$\sigma_q=r_q/r_{q-1}$ and $\sigma'_{q,1}=r'_{q,1}$ in
\eqref{global:scale-sweeps} gives the boundary ratio
\[ \mathcal D_{\rm bdry}(x) =\prod_{q=2}^m\frac{W_q^*r'_{q,1}}{r_q/r_{q-1}}. \]
For two factors we have $\sigma_2=f_0/s_0$, as in
\eqref{energy:join-ratio}. If all partners fix $0$, the shear
identifies $r_d$ with the product of the first $d$ marked
boundary generators, so $r_q/r_{q-1}$ is factor $q$'s own
boundary coordinate.

\begin{theorem}[Rational comparison on a skew-symmetric amalgamation]
\label{global:ensemble-comparison}
Under the hypotheses of Theorem~\ref{global:full-markers}, let
$C$ be a skew-symmetric completion of the initial ice matrix in
a paired chart. Define a monomial map $\rho$ by
$\rho^*V_j=x^{C_{j,*}}$, so
$\rho^*(V_j^{-1})=\widehat y_j$ for mutable $j$. Using column
vectors, set $\eta=(C^{\mathsf T}u)_{\rm fr}$. The two rational functions satisfy
\begin{equation}\label{global:frozen-ratio}
       \rho^*\mathcal D_{\min}=x_{\rm fr}^{\eta}\mathcal D_{\rm bdry}.
\end{equation}
They agree identically for this completion exactly when $\eta=0$. On the positive torus their locus of equality is $x_{\rm fr}^{\eta}=1$.
\end{theorem}
\begin{proof}
First work in arbitrary type. Write $F_q=F_{s_{1,0},t_q}$ for
the principal $F$-polynomial at the marked vertex. Boundary transfer and
\eqref{global:pure-boundary} give $W_q^*r'_{q,1}$ full pointed
degree $g_q(0)$, including the frozen denominator from separation.
Thus $W_q^*r'_{q,1}=x^{g_q(0)}F_q(\widehat y)$, giving
\begin{equation}\label{global:prefix-separation}
 \mathcal D_{\rm bdry}=x^v\prod_{q=2}^m F_q(\widehat y),
 \qquad v=\sum_{q=2}^m(e_{s_{q-1,0}}-e_{s_{q-1,k_q}}).
\end{equation}

In any completion $C$ we have $(Cu)_{\rm mut}=-v_{\rm mut}$.
Indeed the contribution of $q$ to $u$ sums the gradings $L_{k_q}^{B_pB_q}$ over the first $q-1$ factors. All inner rows pair to zero. At $s_{d,j}$ the pairing is the raise degree on position $d+1$ minus that on position $d$ by~\cite[Proposition~2.9 and Theorem~5.3]{Tensor}. These degrees agree except at $d=q-1$, where their difference is $-\delta_{j0}+\delta_{jk_q}$.

For skew-symmetric $C$ this gives
$(C^{\mathsf T}u)_{\rm mut}=v_{\rm mut}$, while $v_{\rm fr}=0$.
Since $F_q^\vee=F_q$, pulling \eqref{global:full-marker-product}
back by $\rho$ and comparing with \eqref{global:prefix-separation}
leaves the frozen monomial of \eqref{global:frozen-ratio}.
\end{proof}

Thus, for tropical coordinates $\xi$ on the cluster torus, the
extra term for a fixed completion is $\langle\eta,\xi_{\rm fr}\rangle$.
Subtracting the value at a base point removes this term exactly
when the linear form is constant on the component.

\begin{corollary}[Tropical comparison in the skew-symmetrizable case]
\label{global:valued-tropical}
Under the hypotheses of Theorem~\ref{global:full-markers}, take an
integral completion $C$ with $CS$ skew-symmetric for
$S=\operatorname{diag}(d_j)$. Let $d=d_0$ and define
$L_S(\xi)=dS^{-1}C\xi$ on real tropical coordinates.
For any positive rational function $A$, write
$[A](\xi)=\operatorname{Trop}_{\min}(A)(\xi)$. Then
\begin{equation}\label{global:valued-comparison}
 [\mathcal D_{\min}](L_S(\xi))-[\mathcal D_{\rm bdry}](\xi)
       =\big\langle(-dS^{-1}Cu)_{\rm fr},\xi_{\rm fr}\big\rangle .
\end{equation}
This comparison requires neither integrality of $L_S$ nor an identification of the two crystal loci. Even if all partners fix $0$, the unit normalization can contribute a nonzero grading to $u$.
\end{corollary}
\begin{proof}
Apply diagonal conjugation as in
Corollary~\ref{energy:spectral-symmetrizer} to the entire word
$W_q$ with its row \eqref{global:full-unit-column}. The nonzero
initial and terminal entries have weight $d$. Thus
$[F_q^\vee](dS_{\rm mut}^{-1}h)=[F_q](h)$ for every real
mutable vector $h$. Set $h=-(C\xi)_{\rm mut}$.
In \eqref{global:full-marker-product} and
\eqref{global:prefix-separation} the polynomial terms then cancel.
The difference of the linear exponents is
$-dS^{-1}Cu-v$. Its mutable part vanishes by
$(Cu)_{\rm mut}=-v_{\rm mut}$, since the joining vertices supporting $v$
have weight $d$. This proves \eqref{global:valued-comparison}.
\end{proof}

\section{Total coenergy}\label{sec:total}

To form a total coenergy, we move each factor to one end of the tensor and pair its final letter with a reference. We prove a product formula when the reference is on the side toward which the factor moves. We also study what can go wrong when these choices differ.

\subsection{Intrinsic terms and the two directions}\label{kr:total-section}

Let $w$ be an invariant grading of $X$ with values in a lattice. For each grade $d$ in its image choose a reference $v_d$ of grade $d$ and a rational constant $c_d$. With $\eta$ a rational invariant grading, consider the following two forms of \emph{intrinsic term}, where $d=w(x)$.
\begin{equation}\label{kr:reference}
\begin{aligned}
 I_X^{\rightarrow}(x)&=H_{XX}(x,v_d)+\eta(x)+c_d,\\
 I_X^{\leftarrow}(x)&=H_{XX}(v_d,x)+\eta(x)+c_d .
\end{aligned}
\end{equation}
The choices may be made independently in the two lines. We require integer values and $I_X^{\rightarrow}(1)=I_X^{\leftarrow}(1)=0$. We impose no relation between references at different grades. For example, we may take $\eta=0$ and subtract the value of the pairing at a chosen letter of each grade, using the unit at grade zero. For $k=p_X^{-1}(0)$ the first line can also be written $u(x)-D_k(x,v_d)+c_d$, where $u=L_k^{XX}+\eta$ ranges over the rational exchange gradings with $\partial_i u=\delta_{i0}-\delta_{ik}$.

If $\varphi_i(v_d)=0$ for $i\ne0$ in the first line, every defined classical raise of $x$ acts on the left in $(x,v_d)$. In the second line the condition $\epsilon_i(v_d)=0$ for $i\ne0$ ensures that it acts on the right in $(v_d,x)$. In each case the local rule makes the term constant on classical components and we call it an \emph{intrinsic coenergy}.

As in Section~\ref{global:degree-transport}, start afresh with $b$ for each move. Let $b'_a$ and $b''_a$ be the final letters of factor $a$ after $W_a$ and $V_a$, respectively. Write $I_X=I_X^{\rightarrow}$ when the reference is on the right. We study the two \emph{total coenergies}
\[ D_{\leftarrow}(b)=D(b)+\sum_a I_{B_a}^{\leftarrow}(b'_a),\qquad
   D_{\rightarrow}(b)=\sum_a\bigl(K_a(b)+I_{B_a}^{\rightarrow}(b''_a)\bigr). \]
We also consider $D_{\rm front}(b)=D(b)+\sum_a I_{B_a}^{\rightarrow}(b'_a)$. For example, if $\check R_{XY}(x,y)=(y',x')$, then
\[
\begin{aligned}
 D_{\leftarrow}(x,y)&=H_{XY}(x,y)+I_X^{\leftarrow}(x)+I_Y^{\leftarrow}(y'),\\
 D_{\rightarrow}(x,y)&=H_{XY}(x,y)+I_X^{\rightarrow}(x')+I_Y^{\rightarrow}(y),\\
 D_{\rm front}(x,y)&=H_{XY}(x,y)+I_X^{\rightarrow}(x)+I_Y^{\rightarrow}(y').
\end{aligned}
\]
If the intrinsic terms are constant on classical components, so are the totals. Indeed strictness followed by projection to a crossed pair or a final letter takes a classical edge to an edge or a point.

\begin{proposition}\label{kr:grouping}
All three totals are invariant under adjacent normalized exchanges, carrying the intrinsic functions with their factors. For two consecutive groups $P,Q$ forming the tensor, write $\check R_{P,Q}(x,y)=(y',x')$. Then
\[
\begin{aligned}
 D_{\leftarrow}(x,y)&=H_{P,Q}(x,y)+D_{\leftarrow}(x)+D_{\leftarrow}(y'),\\
 D_{\rightarrow}(x,y)&=H_{P,Q}(x,y)+D_{\rightarrow}(x')+D_{\rightarrow}(y).
\end{aligned}
\]
The first identity also holds with $D_{\rm front}$ in place of $D_{\leftarrow}$. On a single letter each total is the corresponding intrinsic term.
\end{proposition}
\begin{proof}
The interaction sums are invariant by Theorem~\ref{global:prefix-cancel}. The final letter of a given factor at the chosen end is independent of the order of the remaining factors, since they can be permuted without touching it. Thus the intrinsic contributions are invariant by Theorem~\ref{global:affine-braid}.

To prove the rightward identity, choose a factor of $P$. First move it to the end of $P$ and then exchange the two groups, moving this factor past $Q$ first. It now has its final letter and has lost precisely the degree counted by its original rightward move. The same permutation is obtained by exchanging the groups first and then moving this factor to the end of the resulting $P$. By Theorem~\ref{global:affine-braid} both paths give the same letter and degree change. Summing over the factors of $P$ counts the degree lost in the group exchange once, giving $H_{P,Q}$, and leaves the total on $x'$. The factors of $Q$ contribute their original total. For motion to the front use the factors of $Q$, moving each to its front and counting the degree gained instead.
\end{proof}
\subsection{A criterion for cancellation}\label{kr:cancellation}

In a fixed chart a function $U$ on regular degrees admits a \emph{shifted polynomial formula} if
\begin{equation}\label{kr:shifted}
 U(g)=\langle c_U,g\rangle+\operatorname{Trop}_{\min}P(g_{\rm mut}),
 \qquad c_U\ \text{integral},\quad P\in\mathbb Z_{\ge0}[Y_{\rm mut}],\quad P(0)=1 .
\end{equation}
One formula must work at all grades. This restricts the normalization in~\eqref{kr:reference}. For instance, if $w$ is a nonzero integer grading, replacing $c_d$ by $c_d+d^2$ preserves the increments within each grade. The two resulting intrinsic terms cannot both have such a formula, since their difference fails positive homogeneity. We first give a test for any of the three totals when the individual terms are linear in suitable charts. It will be particularly useful for $D_{\rm front}$, since in this case negative powers can occur.

Fix $m\ge2$ and write $U$ for the total in question. From any starting chart $c$ follow a common path to a paired chart $t$ and then make the prescribed move for each $a$. Write $w_a$ for its terminal paired chart. We allow inner mutations there so that the moving factor ends in a chart in which its intrinsic term is linear. Include the stationary factor, whose word still contains the common path. Write $\omega_a$ for the pullback of the intrinsic covector by projection to this factor under the terminal shear. It is integral by evaluation on the factor generators. Write $B_a^{\rm end}$ for the mutable rows at $w_a$, including exterior columns. Take $s=s_{1,0}$ for motion to the front and $s=s_{m-1,0}$ for motion to the right. Set
\begin{equation}\label{kr:exponents}
 h_a=e_s-B_a^{\rm end}\omega_a,\qquad
 G(Z)=\prod_{a=1}^m\prod_{j\ {\rm mutable}} F^\vee_{j,w_a}(Z)^{h_a(j)} .
\end{equation}
All principal polynomials are based at $c$. Separate positive and negative powers to write $G=G_+/G_-$. For each sign let $\beta_\pm$ be the vector of coordinate degrees of $G_\pm$ and set
\[ K_\pm=\beta_\pm-\operatorname{Newt}(G_\pm). \]
Thus $K_\pm$ are the Newton polytopes of the reflected polynomials $Z^{\beta_\pm}G_\pm(Z^{-1})$.

\begin{proposition}\label{kr:total-linear}
In the starting chart $c$, the total $U$ admits~\eqref{kr:shifted} if and only if $K_-$ is a \emph{Minkowski summand} of $K_+$, that is,
\[ K_+=K_-+Q \]
for a polytope $Q$. In this case $Q$ is the unique Newton polytope of the polynomial part and one may take each vertex of $Q$ once as an exponent. The shift is $c_U(j)=U(e_j)$. If every $h_a$ is nonnegative, one may take $Z^{\beta_+}G_+(Z^{-1})$.
\end{proposition}
\begin{proof}
By~\eqref{global:sep-mod} the intrinsic term contributes $(B_a^{\rm end}\omega_a)^{\mathsf T}P^{w_a}$ modulo linear forms. The interaction contributes $-P_s^{w_a}$ for each $a$ by~\eqref{global:two-sums}. Thus $U\equiv-\operatorname{Trop}_{\max}G$. Each reflected polynomial has constant term one by the greatest monomial property used in Theorem~\ref{global:prefix-cancel}. With $v=g_{\rm mut}$ and $m_K(v)=\min_{\alpha\in K}\langle\alpha,v\rangle$, reflection gives
\begin{equation}\label{kr:total-separation}
 U(g)-\langle c_U,g\rangle=m_{K_+}(v)-m_{K_-}(v).
\end{equation}
Indeed both minima vanish at every coordinate vector, determining the linear part.

Every integral $v$ occurs after a sufficiently large exterior translation, by the source inequalities and finiteness of the principal lifts. If~\eqref{kr:shifted} holds with $Q=\operatorname{Newt}(P)$, then $m_{K_+}=m_{K_-}+m_Q$ on the lattice, hence everywhere by homogeneity and continuity. Minima add under Minkowski addition and determine compact convex sets by separation. This proves necessity and uniqueness.

Conversely, suppose $K_+=K_-+Q$. Since $0\in K_-$, we have $Q\subseteq K_+$, so $Q$ is nonnegative. Since $0\in K_+$ and $K_-$ is also nonnegative, $0\in Q$. Expose each vertex of $Q$ by a linear form generic for both $K_\pm$. It is the difference of the two exposed lattice vertices, hence integral. Taking the vertex monomials with coefficient one now gives~\eqref{kr:shifted} by~\eqref{kr:total-separation}.
\end{proof}

\paragraph{A finite test.} Let $Q_0$ be the convex hull of all differences $a_+-a_-$ for which a common linear form has unique minima at $a_+$ on $K_+$ and at $a_-$ on $K_-$. Then it suffices to test
\[ K_-+Q_0\subseteq K_+ . \]
Indeed every vertex of $K_+$ occurs in such a pair, so the opposite inclusion always holds. If a summand $Q$ exists, the exposed vertices in the proof give $Q=Q_0$. This test concerns tropicalization and requires no polynomial divisibility.

\paragraph{The shift for motion to the front.}
For a paired start $c=t$ let $\chi_{\rm front}$ evaluate $\sum_{p<q}L^{B_p B_q}_{k_q}(b_p)$ under the shear. For $U=D_{\rm front}$ or $D_{\leftarrow}$, write $y^{a_q}$ for the value of $(y^{w_q})^{\omega_q}$ in the principal tropical semifield. Then
\[ U(g)=\Big\langle\chi_{\rm front}+\sum_q a_q,g\Big\rangle-\operatorname{Trop}_{\max}G(g_{\rm mut}). \]
Indeed Theorem~\ref{global:full-markers} gives the interaction term. For $q=1$ the word may still change the chart of the first factor by inner mutations. The polynomial at the cut remains one, but we use the full word in computing the intrinsic term. Completing the exchange matrix on exterior indices and applying coefficient separation~\cite[Proposition~3.13]{FZIV} gives the intrinsic characters
\[ (y^{w_q})^{\omega_q}=y^{a_q}\prod_{j\ {\rm mutable}}F^\vee_{j,w_q}(y_{\rm mut})^{(B_q^{\rm end}\omega_q)_j}. \]
Here the principal tropical semifield uses minimum, while the degree of the character is obtained by maximum tropicalization.
\subsection{Concavity at a fixed grade}\label{kr:right-section}

From now on take $U=D_{\rightarrow}$ or $D_{\leftarrow}$ and use the corresponding line of~\eqref{kr:reference}. We keep the notation $c,t,w_a,s$ for $m\ge2$, but drop the linearity hypothesis on the intrinsic terms. Write $x_a$ for the final letter of factor $a$, and $I_a$ for its intrinsic function. Set $Q_a(g)=I_a(x_a)-P_s^{w_a}(g)$. By~\eqref{global:two-sums},
\begin{equation}\label{kr:sum-Q}
 U\equiv\sum_a Q_a .
\end{equation}

\begin{lemma}\label{kr:extend}
Each $Q_a$ satisfies the midpoint inequality for concavity on every slice of fixed grade of $x_a$, in every starting chart. For a single factor the same assertion holds for its intrinsic term.
\end{lemma}
\begin{proof}
Write $X=B_a$, $x=x_a$ and $v=v_{w(x)}$. The grade $w(x)$ is an invariant grading of the gluing by~\cite[Proposition~2.9]{Tensor} and Theorem~\ref{energy:balance}. We can therefore fix the reference $v$ throughout the slice before performing any mutations.

For $D_{\rightarrow}$ append $v$ to the original tensor. For $D_{\leftarrow}$ prepend it. In both cases the enlarged degree is affine in $g$. Indeed, regard the old gluing in chart $c$ as a single factor. When appending $v$, the inverse shear subtracts a fixed vector from the old exterior coordinates. When prepending $v$, it subtracts the linear forms $H_i^{\rm old}(g)$ of the shear from the frozen coordinates of $v$.

Lift the word from $c$ to $w_a$ to the enlarged seed. None of the new joining vertices is mutated. Their principal polynomials remain one and the old principal polynomials are unchanged. Now exchange $x$ and $v$ at the chosen end, and let $P^+$ be the maximum tropicalization at the new cut in color zero after this last exchange, based at the enlarged starting chart.

The last crossing contributes $H_{XX}(x,v)$ on the right and $H_{XX}(v,x)$ on the left. In each case Lemma~\ref{global:crossing} expresses this contribution as $P_s^{w_a}-P^+$ plus an affine function on the slice. Indeed the new cut contributes zero before the crossing. One neighboring cut is exterior and the other is the old end cut, now the second cut when $v$ was prepended. Since $\eta(x)$ pulls back to a linear form by invariance, subtracting $P_s^{w_a}$ from the intrinsic term leaves $-P^+$ plus an affine function. This proves the midpoint inequality, as $P^+$ is a maximum of affine functions. For a single factor both neighbors are exterior, giving the assertion for the intrinsic term.
\end{proof}

\begin{lemma}\label{kr:wall}
Let $w$ be any invariant grading of a fully glued seed or an individual factor. At a mutable position $j$ with nonzero full row there is an integral vector $z$ with $w(z)=0$ and $z_j\ne0$.
\end{lemma}
\begin{proof}
If a mutable row has nonzero entry at $j$, take that row. Otherwise some frozen row $i$ has nonzero entry there. Take $z=e_i-g(M_i)$, where $M_i$ is the boundary monomial of this seed. The grading is invariant, and $-g(M_i)$ agrees with the frozen row on mutable columns. Indeed they agree in a sink chart and obey the same mutation rule~\cite[Lemma~2.1]{Tensor}.
\end{proof}

\begin{lemma}\label{kr:concavity}
If $I_a$ is a minimum of finitely many rational linear forms on the regular degrees in the terminal chart of its factor, then $Q_a$ is superadditive in $c$.
\end{lemma}
\begin{proof}
On the real regular cone, $Q_a$ is a continuous homogeneous piecewise linear function. Use the given minimum to extend $I_a$ from integral points. The degree changes take regular cones into regular cones, first on rational points by homogeneity and then by continuity.

On any region where all the successive degree mutations from $c$ to $w_a$ are linear, $Q_a$ is concave. Indeed the projection to the moving factor is linear there and $P_s^{w_a}$ is convex everywhere. Subdivide the regular cone into finitely many rational polyhedral cones of linearity for these mutations and for $Q_a$. It remains to compare the two slopes at a general point of each interior facet.

If no degree mutation bends there, the comparison follows from the preceding concavity. Otherwise take the first step that bends, say at $j$. Up to this step the change of coordinates near the point is one linear isomorphism. The facet lies in the hyperplane $g_j=0$ in these intermediate coordinates and the full row at $j$ is nonzero. The moving grade is invariant on the gluing, since every raise acts on one factor. Lemma~\ref{kr:wall} gives a direction of grade zero transverse to the facet. Pull it back by the linear isomorphism.

Take a rational point in the relative interior of the facet and a short rational segment through it in this direction, with that point as midpoint. After clearing denominators by a common dilation the three degrees still have the same grade, so Lemma~\ref{kr:extend} and homogeneity prove the concave slope inequality along the segment. The two linear forms agree on the facet, so one transverse comparison gives the inequality in every direction. Restricting to segments meeting the facets transversely and avoiding faces of codimension at least two now proves concavity. All other segments follow by continuity. Homogeneity gives superadditivity.
\end{proof}

\subsection{Reduction to individual factors}

The following criterion is the form of Theorem~\ref{energy:full-reconstruction} that we need.
\begin{lemma}\label{kr:criterion}
An integer-valued function on regular degrees admits~\eqref{kr:shifted} precisely when it is positively homogeneous and superadditive, is linear on the nonnegative orthant and satisfies $U(g+e_f)=U(g)+U(e_f)$ for every frozen vertex $f$.
\end{lemma}
\begin{proof}
Necessity follows by taking the minimum. Conversely let $c_U(j)=U(e_j)$. Adding a sufficiently large nonnegative vector to $g$ takes it into the orthant, so superadditivity gives $U(g)\le\langle c_U,g\rangle$. Frozen additivity makes the residual function depend only on the mutable degree. Every mutable degree occurs, since sufficiently large frozen powers satisfy all the source inequalities. The residual function $h$ is therefore defined on the entire mutable lattice. Its first differences in direction $e_j$ are bounded above by $-h(-e_j)$ by superadditivity. Apply Lemma~\ref{energy:integral-majorants} as in Theorem~\ref{energy:full-reconstruction}.
\end{proof}

\paragraph{Transport of finite minima.}
If we require only $P\ne0$ in place of $P(0)=1$ in~\eqref{kr:shifted}, we obtain precisely the minima of finitely many integral linear forms with a common restriction to the frozen coordinates. Indeed subtracting the coordinatewise minimum of their mutable exponents makes all exponents nonnegative.

For $U$ or for any $I_a$, such a minimum in one chart gives one in every chart. To see this, use the midpoint inequality in Lemma~\ref{kr:extend}. For $U$ take the tuple of the invariant grades and sum the inequalities using~\eqref{kr:sum-Q}. The proof of Lemma~\ref{kr:concavity} applies to the function itself. It is concave wherever the change to the given chart is linear, and the transverse comparison gives concavity across every remaining facet. Thus it is the minimum of its finitely many linear pieces, since concavity makes the extension of each full-dimensional piece an upper bound. The pieces are integral and have the same frozen part because changes of charts commute with frozen translations.

\Needspace{9\baselineskip}
\begin{theorem}\label{kr:right-reduction}
Let $U=D_{\rightarrow}$ or $D_{\leftarrow}$, with the corresponding intrinsic terms in~\eqref{kr:reference}.
\begin{enumerate}
\item In a paired chart with factor charts $t^{(a)}$, the total $U$ admits~\eqref{kr:shifted} if and only if each $I_a$ admits it in the following chart of $B_a$. For $D_{\rightarrow}$ use $t^{(a)}$. For $D_{\leftarrow}$ use
\[ J_{B_a,X_a}(t^{(a)}),\qquad X_a=B_1*\cdots*B_{a-1}, \]
where $J_{B_a,X_a}$ is the automorphism of Theorem~\ref{energy:unit-criterion}. For $a=1$ use $t^{(1)}$.
\item A formula exists in every chart of the gluing if and only if it exists in every chart of every factor.
\end{enumerate}
\end{theorem}
\begin{proof}
For one factor there is nothing to prove. Suppose $m\ge2$.

\emph{Finite minima and frozen increments.}
First drop the constant term requirement. By the preceding argument we may work in a paired chart. If $U$ has a formula, set all letters except $b_a$ equal to the unit. The inverse shear is linear and the unit rules give $U=I_a(b_a)$, so each $I_a$ is a finite minimum of integral linear forms.

To check its frozen part, add an exterior unit $e_f$ to the initial degree. Every exchange fixes exterior colors, so the same unit is added in every terminal chart. In the last factor it adds $e_f$. In the first factor it adds $e_{p_Y^{-1}(f)}$ by the shear, where $Y$ is the entire suffix after that factor. Thus for each move the increment of the final letter is a frozen unit, and all frozen directions occur as $f$ varies. The interaction sum has constant increment by Theorem~\ref{global:prefix-cancel}. Start with units everywhere except possibly at $a$. All other final letters change from units to fixed frozen letters. Subtracting their contributions from the constant increment of $U$ gives constant frozen increments of $I_a$.

Conversely, given the individual finite minima with common frozen parts, Lemma~\ref{kr:concavity} and~\eqref{kr:sum-Q} make $U$ concave and piecewise linear with finitely many integral pieces. The same exterior translations give constant frozen increments. In either direction these increments give the frozen coefficients of every full-dimensional linear piece, by taking small translations in its interior and clearing denominators. This proves the equivalence without the constant term condition.

\emph{The paired orthant.}
We now identify the image of the nonnegative orthant under each final projection. Across any cut the shear gives cluster monomials $x,y$ in the two grouped factors. In fact the right coordinates are nonnegative, and the shear adds the lower lengths of $y$ to the joining coordinates on the left. At cut $d$ this gives $\nu_i(x)=g_{s_{d,i}}+\varphi_i(y)\ge\varphi_i(y)$. The same calculation applies inside a consecutive group, since projection preserves nonnegativity and leaves its internal joining coordinates unchanged.

For a rightward move take $x=b_a$ and let $y$ be the suffix. By grouping and~\eqref{energy:inverse-cone}, the final letter is $x-\wt(y)$. Its inner coordinates are unchanged and its frozen coordinates are $g_{s_{a,i}}+\epsilon_i(y)$. For a leftward move take $x$ to be the prefix and $y=b_a$. The same formula gives $J_{B_a,X_a}y$ as the final letter. Empty moves leave the letter unchanged. These projections are linear on the orthant in the charts of part~(1), since the largest exponents in a sink or source chart add under multiplication. They map onto the whole factor orthants. Indeed it suffices to use degrees supported on the inner vertices of factor $a$ and the $s_{a,i}$, including $s_{m,i}=f_i$. The suffix then consists of units and $b_a$ ranges over all monomials of $t^{(a)}$.

End each move in the specified factor chart. Every $P_s^{w_a}$ is linear on the initial orthant by the greatest monomial property. If $U$ is linear there, each $Q_a$ is linear there as well. Indeed the individual superadditivity inequalities of Lemma~\ref{kr:concavity} sum to equality by~\eqref{kr:sum-Q}. Hence each $I_a(x_a)$ is linear on the orthant, and the surjections just proved give linearity on the indicated factor orthants by restriction to those coordinate subspaces. Conversely such linearity gives linearity of $U$ by the same projections. Lemma~\ref{kr:criterion} proves part~(1).

\emph{Arbitrary starting charts.}
Varying the paired charts proves necessity in part~(2), since each $J_{B_a,X_a}$ is a fixed automorphism. Conversely assume the individual formulas in every chart. Degree mutation along a word is linear on the starting orthant by coefficient separation and the greatest monomial property. Take $w_a$ as reference chart and project the cone of the transported starting cluster to the inner mutable positions of the moving factor. By the enough $g$-pairs theorem~\cite[Definition~4.5, Proposition~4.6 and Theorem~4.8]{CaoLiFaces}, this projection lies in a single cluster cone of the corresponding principal submatrix. We use the principal pattern of the full mutable matrix. Frozen degrees have zero mutable projection. Mutations confined to those inner positions act on the projection by the restricted degree mutations, so we can make the projected coordinates simultaneously nonnegative. The factor's frozen coordinates are then nonnegative by regularity, since a monomial in its inner variables has frozen orders zero. The intrinsic term is linear on this factor orthant. Thus $U$ is linear on the starting orthant by~\eqref{kr:sum-Q}, as required.
\end{proof}

\begin{proposition}\label{kr:some-chart}
With the weaker requirement $P\ne0$, a formula for $U$ exists in some chart if and only if one exists for each intrinsic term in some chart of its factor. These formulas then exist in every chart. For any such function $F$, the formula with constant term one exists in a prescribed chart exactly when
\[ F\Bigl(\sum_{j\ \mathrm{mutable}} e_j\Bigr)=\sum_{j\ \mathrm{mutable}} F(e_j). \]
\end{proposition}
\begin{proof}
The first assertions were proved above. Equality in the test means that a form minimizing at the sum minimizes at every mutable coordinate vector. Subtracting it makes all remaining exponents nonnegative and leaves the zero exponent. Taking each distinct monomial once gives constant term one. The converse follows from linearity on the nonnegative orthant.
\end{proof}

\subsection{Explicit exponents in arbitrary charts}

Return to the linearity hypothesis and the notation of~\eqref{kr:exponents}. For the two directions of Theorem~\ref{kr:right-reduction}, the exponents themselves have a fixed sign.

\begin{theorem}\label{kr:right-explicit}
Let $m\ge2$. For $U=D_{\rightarrow}$ or $D_{\leftarrow}$ suppose each corresponding intrinsic term is linear in some chart of its factor at all grades. End each move in such a chart for the moving factor. Then $h_a\ge0$ for every $a$ in~\eqref{kr:exponents}. In any starting chart, with $\beta_j=\deg_{Z_j}G$ and $c_U(j)=U(e_j)$, we have
\[ U(g)=\langle c_U,g\rangle+\operatorname{Trop}_{\min}\bigl(Z^\beta G(Z^{-1})\bigr)(g_{\rm mut}). \]
\end{theorem}
\begin{proof}
Fix $a$ and regard $w_a$ as a chart of the reordered tensor. Mutate at $j$ and use the resulting chart as a new starting chart. Return to $w_a$ by the same mutation. Apply Lemma~\ref{kr:extend} to the stationary factor at the chosen end in this order. Write $g$ for the degree in the neighboring chart. With the principal pattern based there, the single mutation gives $P_s^{w_a}(g)=\delta_{js}[g_j]_+$. Since the exchange row changes sign, the intrinsic term $\langle\omega_a,g^{w_a}\rangle$ is linear plus $(B_a^{\rm end}\omega_a)_j[g_j]_+$. Thus
\[ Q_a(g)\equiv-h_a(j)[g_j]_+ . \]
For a nonzero exchange row take the integral direction $z$ of Lemma~\ref{kr:wall} in the neighboring chart, using the grade of the stationary letter. Choose $g_0$ supported on the frozen vertices with coordinates large enough that both $g_0+z$ and $g_0-z$ are regular. This is possible by the source inequalities. The midpoint inequality at $g_0$ gives $h_a(j)|z_j|\ge0$ since $(g_0)_j=0$. As $z_j\ne0$, this proves the sign. A zero row gives it directly. The formula follows from Proposition~\ref{kr:total-linear} in the prescribed starting chart.
\end{proof}

The inequalities can be read in the individual factor. Let $E_a$ be its mutable rows, $\ell_a$ its intrinsic covector and $p_a$ its partner permutation. On the inner positions $B_a^{\rm end}\omega_a$ equals $E_a\ell_a$, and at the neighboring cut it is given by the joining row under the shear~\cite[Proposition~2.9 and Theorem~5.3]{Tensor}. All remaining entries vanish. Thus $E_a\ell_a\le0$ and
\[
\begin{aligned}
 (e_{p_a(i)}-g(N_i))\ell_a&\le\delta_{i0} &&\text{for }D_{\rightarrow},\\
 (e_i-g(M_i))\ell_a&\le\delta_{i0} &&\text{for }D_{\leftarrow}.
\end{aligned}
\]
Here $M_i,N_i$ are the boundary monomials of factor $a$. For $D_{\rm front}$ one tests the second inequality with the right reference. When it fails, Proposition~\ref{kr:total-linear} tests whether cancellation still gives a polynomial.

\section{Applications to affine crystals}\label{global:kr-setting}

\subsection{Recognition of the combinatorial \texorpdfstring{$R$}{R}-matrix}
We apply the results to Kirillov--Reshetikhin (KR) Cartan seeds~\cite{KRCartan} with a common connected affine diagram, gluing along every color. Assume the factors have exact partners, matching symmetrizers and reddening sequences, and that their regular points at each width form the indicated KR crystals. Cartan width is an invariant nonnegative grading with unit fiber at zero. A pair of widths gives a connected affine crystal with a unique pair of maximal classical weight~\cite[Section~5]{KRCartan}. We call each individual maximum the \emph{top} of its width.

\begin{corollary}\label{global:kr-reachability}
The normalized exchange of Theorem~\ref{energy:unit-criterion} realizes the combinatorial $R$-matrix at all widths. Formula~\eqref{energy:unit-energy} gives its local coenergy normalized to vanish at the pair of tops.
\end{corollary}
\begin{proof}
The exchange preserves each width on its own factor by Theorem~\ref{energy:balance} and the unit identities. Strictness and uniqueness of the top pair identify its image, and connectedness determines the map. Corollary~\ref{energy:top-agreement} gives the normalization.
\end{proof}

At positive width we use the following reference whenever it exists. Let $\ell(C)$ be the minimum of $\sum_i a_i^\vee\varphi_i$ on $C$, where $a_i^\vee$ are the comarks. Choose a minimizer $v_C$ satisfying $\varphi_i(v_C)=0$ for $i\ne0$. When $a_0^\vee=1$, this says $\varphi(v_C)=\ell(C)\Lambda_0$. Use the unit at width zero. For the choice of reference in untwisted type see~\cite[Theorem~7.1]{FeiXM}. In the first line of~\eqref{kr:reference} take $w$ to be width, set $\eta=0$ and subtract the value at the top. This gives the usual intrinsic coenergy $I=I^{\rightarrow}$. The rightward sum agrees with~\cite[(2.9)--(2.13)]{OSSVirtual} after the sign change for local energy. It is the negative of the energy in~\cite[(4.1)--(4.2)]{FeiXM} after reversing the written tensor order, which interchanges left and right actions and places the reference on the right.

For motion to the front, the sum of the interaction and the intrinsic terms evaluated at the new first letters also occurs in the study of quantum $R$-matrices~\cite[Section~4.4]{FeiLiuQuantum}. We specify the side of the reference in each application below.
\subsection{The first symplectic node}

For the first node of $C_n^{(1)}$, $n\ge2$, take the chart with inner variables $x_1,\ldots,x_n$ and frozen variables $c_0,\ldots,c_n$ in~\cite[Sections~2.1.2 and~6]{KRCartan}. The exchanges $x_i v_i=c_{i-1}+c_i$ are independent. The $x_i,v_i$ have width one, and the $c_i$ have width two. Thus at width $s$ the letters are
\[ b=c^{\mathbf q}\prod_{i=1}^n x_i^{[p_i]_+} v_i^{[-p_i]_+},
 \qquad s=\|p\|_1+2\sum_{i=0}^n q_i,\quad p\in\mathbb Z^n,\quad \mathbf q\in\mathbb N^{n+1}. \]

\begin{example}\label{kr:sym-transfer}
Both intrinsic coenergies with the references below equal $q_0$, a linear form in the $x$-chart. To see this, write
\[ \gamma_0(p)=[p_1]_+,\quad
 \gamma_i(p)=[-p_i]_++[p_{i+1}]_+\ (1\le i<n),\quad \gamma_n(p)=[-p_n]_+. \]
In the sink and source charts the boundary monomials $(M_i,N_i)$ are $(v_1^2,x_1^2)$, $(x_i v_{i+1},v_i x_{i+1})$ and $(x_n^2,v_n^2)$, respectively, for $i=0$, $0<i<n$ and $i=n$. Hence $\epsilon_i=q_i+\gamma_i(p)$ and $\varphi_i=q_i+\gamma_i(-p)$ by changing the indicated inner variables. The coordinate at $c_0$ in the $x$-chart is $q_0$ since $g(v_i)=e_{c_i}-e_{x_i}$. Finite raises preserve it. Indeed one reaches their sink charts without mutating $x_1$, and the raising shifts there have zero $c_0$-coordinate. The finite highest vertices are therefore $h_j=c_0^j x_1^{s-2j}$, $0\le j\le d=\lfloor s/2\rfloor$, one for each $q_0=j$.

Since all comarks are one, the level of $\varphi$ is $\sum_i\varphi_i=s-\sum_i q_i\ge\lceil s/2\rceil$. The letter $c_0^d v_1^{s-2d}$ attains this bound and has no finite lower steps, so we use it as reference. For $j<d$ we have $\epsilon_0(h_j)=s-j>\lceil s/2\rceil$. In the $v_1$-chart adding $2e_{v_1}-e_{c_0}$ takes $h_j$ to $h_{j+1}$. The exchange on equal copies is the identity by connectedness and uniqueness of the top pair. Each such raise acts on the left in both orders, so $I(h_{j+1})=I(h_j)+1$. Since $I(h_0)=0$, this proves the claim.

For the left reference take $h_d$, with $\epsilon(h_d)=\lceil s/2\rceil\Lambda_0$, and again normalize at $h_0$. The letters $z_j=c_0^jv_1^{s-2j}$ are in the same classical components as $h_j$, since raising to a finite highest vertex preserves $q_0$. For $j>0$ we have $\epsilon_0(z_j)=j$ and $\varphi_0(z_j)=s-j\ge\lceil s/2\rceil$. Thus a zero raise acts on the right in $(h_d,z_j)$ in both orders. It takes $z_j$ to $z_{j-1}$ and decreases the coenergy by one. Consequently $I^{\leftarrow}=I^{\rightarrow}=q_0$.

For $m$ factors in these charts Theorem~\ref{kr:right-explicit} needs just $m-1$ dual principal polynomials in either direction. In fact the column at $c_0$ in one factor is $-e_{x_1}$ and $g(N_i)_{c_0}=g(M_i)_{c_0}=0$ for all $i$. Hence the exponent vector for each move is the unit at $x_1$ in the factor at the chosen end. The stationary factor contributes the polynomial one.
\end{example}

\subsection{An obstruction in type \texorpdfstring{$G_2^{(1)}$}{G2(1)}}

We now move to the front while keeping the reference on the right. In type $G_2^{(1)}$ four cluster monomials suffice to rule out a shifted polynomial formula for $D_{\rm front}$.

\begin{proposition}\label{kr:g2-obstruction}
On $B^{1,12}\otimes B^{1,6}$ of type $G_2^{(1)}$, with node $1$ short, $D_{\rm front}$ is not the minimum of finitely many affine functions of the full degree in any chart of the amalgamation. This already holds on the vertices of classical weight zero.
\end{proposition}
\begin{proof}
We use the KR realization of~\cite[Theorems~4.22 and~5.6]{KRCartan}. Write $b=b_0$ and $c=b_2$ for the frozen letters of widths $3$ and $6$. Both have classical weight zero. The partner permutations are trivial. Let $M=M_0$ and $N=N_0$ be the letters obtained by raising and lowering $b$ in color zero, respectively. Take a $0$-source chart on the left and a $0$-sink chart on the right. Write $s=s_0$ for the new mutable variable and $f$ for the exterior variable of color zero. In this chart the exchange is
\[ ss'=m_++m_-,\qquad m_+=N^{\rm left} M^{\rm right},\qquad m_-=s_2 f . \]
Indeed, in the source chart $g(M)=e_c-g(N)$ by the calculation below. In the sink chart $g(N)=2e_b-g(M)$ by exactness. The shear takes the exchange row to $(e_b-g(M),e_b-g(N))$ in the two respective charts~\cite[(2.1)]{Tensor}. Since $\varphi(M)=2\Lambda_0$ and $\varphi(b)=\Lambda_0$, the inverse shear gives the stated row. In particular $g(s')=-e_s+g(m_+)$ in this chart.

\Needspace{10\baselineskip}
Set $A=(sf)^2$, $B=(s')^2$ and $C_\pm=fm_\pm$. The table gives the tensors obtained by the shear, their images under $\check R$ and the three contributions to $D_{\rm front}$.
\[
\begin{array}{c|cc|rrr|r}
 &x\otimes y& y'\otimes x'&H&I(x)&I(y')&D_{\rm front}\\ \hline
 A& b^4\otimes b^2&b^2\otimes b^4&12&12&6&30\\
 B& b^2N^2\otimes M^2&b^2\otimes c^2&10&10&6&26\\
 C_-&b^2c\otimes b^2&b^2\otimes b^2c&12&9&6&27\\
 C_+&b^3N\otimes bM&bM\otimes bcN&12&11&4&27
\end{array}
\]
In any reference chart the signed mutation rule for degrees gives $g(s)+g(s')=g(m_+)$ or $g(s)+g(s')=g(m_-)$. Indeed the sign of the principal coefficient column at $s$ selects one exchange monomial~\cite{NZ,NakanishiSync}. This includes exterior coordinates by completing the matrix and leaving those indices unmutated. Additivity on cluster monomials in a common cluster gives
\[ g(A)+g(B)=2g(C_+)\quad\text{or}\quad g(A)+g(B)=2g(C_-). \]
Either midpoint has value $27$, whereas concavity requires at least $(30+26)/2=28$.

\emph{Verification of the strings.}
Use the translated seed for the word $1212012120$ in~\cite[Section~2.1.1]{KRCartan}, numbering its mutable positions $1,\ldots,7,8$ with $\tau$ at $8$. The three frozen rows on these positions, in order $1,2,0$, are
\[ e_6-e_7,\qquad -e_5+e_7,\qquad e_5 . \]
The first seven entries of each row follow from~\cite[(1.3)]{KRCartan}. To check the last entries, the first variable has width one, being the first lowering of $\tau$~\cite[Section~4.2 and Proposition~4.7]{KRCartan}. Homogeneity in the first seven rows gives mutable widths $(1,3,3,6,3,3,6,1)$. The finite raising charts are reached by $136$ and $247$, respectively~\cite[Corollary~3.9 and Proposition~4.19]{KRCartan}. These paths leave the respective entries at $\tau$ unchanged. Away from $\tau$ the two sink monomials are the new variables at $6,7$, of widths $3,6$ respectively. They already have the full required widths. Hence both entries at $\tau$ vanish, and homogeneity of its row gives the third.

For colors $0,1,2$ use the sink words
\[ 631842653487625845,\qquad 136,\qquad 247 . \]
The resulting frozen rows on mutable positions are $-e_5,-e_6,-e_7$, respectively. Transporting $e_5$ back along the first word gives $e_c-e_5$, as asserted for $M$. To reproduce the table, read $\epsilon_i$ in the corresponding sink, add $k(e_{5+i}-e_{b_i})$ for $k$ raises and return by the reverse word. For $\varphi_i$ add the weight coordinate to $\epsilon_i$. The finite weights of the eight initial variables in fundamental coordinates are
\[ (-1,1),\ (0,1),\ (0,1),\ (3,0),\ (0,1),\ (1,0),\ (3,-1),\ (1,0). \]
These follow from homogeneity, the weights of the first variable and $\tau$, and the zero frozen weights. The affine coordinate of $(u,v)$ is $-u-2v$.

Apply maximal raises in the order $(02121)^4$ to both tensor columns. At color $i$ take $[\epsilon_i(x)-\varphi_i(y)]_+$ steps on the left, followed by $\epsilon_i(y)$ on the right. The total lengths match at each step and both columns reach the corresponding pairs of tops. Reversing the strings verifies the checked images. For each zero string let $k$ be its length and $l,r$ the numbers of left actions in the two columns. The successive triples are
\[
\begin{array}{c|cccc}
 A &(4,2,0)&(8,4,0)&(14,8,2)&(16,10,4)\\
 B &(2,2,2)&(6,2,0)&(12,6,0)&(16,10,4)\\
 C_- &(2,0,0)&(7,3,0)&(14,8,2)&(16,10,4)\\
 C_+ &(3,2,0)&(7,3,0)&(13,7,1)&(16,10,4).
\end{array}
\]
The starting $H$ is the sum of $k-l-r$ by~\eqref{combined:energy-cochain} and the top normalization.

At width $3h$ the reference is $b^h$~\cite[Corollary~6.3]{KRCartan}. Use maximal finite raises and $[\epsilon_0-h]_+$ zero raises. These act on the left against $b^h$, and the equal-factor switch is the identity. Thus each zero step increases $I$ by one. The word $02120$ takes $\tau^{3h}$ to $b^h$ with $3h$ zero steps. From $b^{h-j}N^j$ the word $0$ takes $j$ steps to $b^h$. From $b^{h-1}M$ and $b^{h-2}c$ the word $2121202120$ reaches $b^h$ with two and three zero steps, respectively. Subtracting these counts from $3h$ gives the intrinsic columns.
\end{proof}

\section{The mixed Grassmannian example}\label{grass:mixed-section}

We compare the two constructions on the cones over $\Gr(2,6)$ and $\Gr(3,6)$. First we compute the combinatorial $R$-matrix and the coenergy polynomial. We then lift the map to an extended seed with two spectral parameters and identify it with Frieden's refactorization, including the scales of the two representatives.

\subsection{The combinatorial exchange}\label{combined:column-join}

Index the colors by $\mathbb Z/6$, writing $6$ for $0$ in Pl\"ucker subscripts. For $d=2,3$ let $I_j^d=\{j+1,\ldots,j+d\}$ cyclically. In the Grassmannian seed of~\cite{ScottGrassmannian} the frozen minor $\Delta_{I_j^d}$ has partner $\Delta_{I_{j-d}^d}$. At Pl\"ucker degree $L$ the regular points give $B^{d,L}$~\cite[Sections~4--5]{KRCartan}. Write $N_i$ for the degree under scaling column $i$, $N_J=\sum_{i\in J}N_i$ and $[r]=\{1,\ldots,r\}$. Each $N_i$ is an exchange grading and $N_i(\Delta_K)=\mathbf1_{i\in K}$.

Let $\operatorname{rot}_t$ shift both sets of cyclic indices by $t$. By~\cite{ScottGrassmannian}, simultaneous cyclic rotation is a seed symmetry. Rotation by $-3$ restores the colors of $r_{12}$ and preserves widths. To see that $\psi_2$ preserves width, take successive normalized reddenings $t\rightsquigarrow v\rightsquigarrow w$. By the column formulas in the proof of Theorem~\ref{thetaR:frozen-cone}, the sum of the widths of the variables at a mutable position in $t,v$ is the sum of the upper lengths of the variable in $v$. For $v,w$ the corresponding sum is the sum of its lower lengths. These are equal by level zero, so the widths in $t,w$ agree. All frozen widths are one. Theorem~\ref{energy:balance} now gives the exchange of widths. Hence connectedness gives
\[ \check R=\operatorname{rot}_{-3}\circ r_{12}. \]

\begin{example}\label{grass:mixed-exchange}
Take the Pl\"ucker cones over $\operatorname{Gr}(2,6)$ and
$\operatorname{Gr}(3,6)$, in that order, as in
\cite[Section~7.2]{Tensor}. Write $p_I,q_K$ for the two
families of minors. We glue all six colors and write $f_j,f'_j$
for the exterior generators in the two orders. Theorem~\ref{thetaR:full} gives $R_{12}(f_j)=f'_{j+3}$.

In bidegree $(1,1)$ write $I\otimes K$ for the crystal element
of $p_I\otimes q_K$, and $K'\otimes I'$ for its image under $\check R$.
We abbreviate $\{1,2\}$ to $12$, and similarly for other index sets. The three classical highest vertices of~\cite[Section~7.2]{Tensor} determine $\check R$ and $H$ on this bidegree.
\[
\begin{array}{c|c|c|c}
 \text{highest weight} & I\otimes K & \check R(I\otimes K) & H\\ \hline
 \omega_2+\omega_3 & 12\otimes123 & 123\otimes12 & 0\\
 \omega_1+\omega_4 & 14\otimes123 & 134\otimes12 & 1\\
 \omega_5          & 45\otimes123 & 345\otimes12 & 2
\end{array}
\]
In the reversed order the right factor of a classical highest
pair must be $12$. Subtracting its multidegree from the total
determines the left factor. In the two tensor columns the raises with colors $0,1,5,4$ take the first row to the second, and $0,5$ take the second to the third. Both affine raises act on the left in both orders. This gives the indicated values of $H$. We can also read the last image from the seed.
The map $R_{12}$ takes $f_0$ to $f'_3$, and the rotation takes $f'_3$ to $f'_0$.
Under the two shears, $f_0$ and $f'_0$ correspond to
$45\otimes123$ and $345\otimes12$, respectively. In the
five-color amalgamation, $p_{45}\otimes q_{123}$ is the leading
tensor of the five-column determinant~\cite[Section~7.2]{Tensor}.

For example, the raises $3,2,3,2,1,4,3,5,4$ take $46\otimes145$ and $456\otimes14$ to the two entries of the second row. Hence
\[ \check R(46\otimes145)=456\otimes14,\qquad r_{12}(46\otimes145)=123\otimes14. \]
\end{example}

\subsection{The local coenergy polynomial}\label{grass:marked-polynomial}

We choose a chart in which the polynomial for local coenergy has nineteen terms. Starting from the six-color seed of~\cite[Section~7.2.3]{Tensor}, mutate successively at $3,10,11,13,10,12$. Assign the following new numbers to the old vertices $1,\ldots,13,f_0,\ldots,f_5$, respectively.
\[ (2,1,3,9,4,5,6,7,8,\;10,13,11,12,\;16,17,18,19,14,15). \]
The exterior vertices are now $14,\ldots,19$. The index sets of
the factor minors in this chart are
\[
\begin{array}{c|l}
 1,\ldots,9 &14,\ 13,\ 46,\ 23,\ 34,\ 45,\ 56,\ 16,\ 12\\
 10,\ldots,19 &146,\ 145,\ 124,\ 134,\ 156,\ 126,\ 123,\ 234,\ 345,\ 456 .
\end{array}
\]
For $A\in B^{2,L}$ and $B\in B^{3,M}$, write $g=g(A,B)$
for the full degree of $A\otimes B$ in the amalgamated chart.
The right grading $N_{[4]}(B)-M$ assigns the value
$|K\cap[4]|-1$ to the minor $q_K$.
The joining vertex of color $3=p_2^{-1}(0)$ is now $6$. Let $\mathcal P_6$ be the reflection of the principal $F$-polynomial at the marked vertex as in~\eqref{energy:spectral-shift}. With $a=y_3y_6y_7y_{12}$ and $u=y_1y_5$, we obtain
\begin{equation}\label{grass:local-projective-polynomial}
\begin{aligned}
 \mathcal P_6={}&1+y_7+y_3y_7(1+y_6)(1+y_8)+a(1+y_5)(1+y_8)+a u y_8\\
 &{}+a y_8 y_{10}\big((1+y_5)(1+y_7)
                         +u(1+y_7+y_3y_7(1+y_6))\big).
\end{aligned}
\end{equation}
Write $\mathcal P_6^{\max}=\operatorname{Trop}_{\max}\mathcal P_6$, evaluated on the mutable coordinates of a degree.

\begin{proposition}\label{kr:pseven-all}
In every bidegree the local coenergy is
\[ H(A,B)=N_{[4]}(B)-M-\mathcal P_6^{\max}(-g). \]
For fixed $B$, the shift $N_{[4]}(B)-M$ is the maximum of $H(A,B)$ over $A$ of all widths. In terms of minimum tropicalization the formula reads $H(A,B)=\operatorname{Trop}_{\min}(y^c\mathcal P_6)(g)$,
where $c$ vanishes on $1,\ldots,9$ and, on $10,\ldots,19$,
has entries $(1,1,2,2,0,1,2,2,1,0)$.
\end{proposition}
\begin{proof}
To check the numbering, start with the rectangular chart, whose minors at $10,11,12,13$
are $124,134,125,145$. Mutating at $13,10,11,12,13$ and
interchanging $10$ and $13$ gives the right chart
of~\cite[Section~7.2.3]{Tensor}. The five further mutations on the
right give $146,134,145,124$ before relabeling, as we see by following
the multidegrees with respect to the columns. On the left, mutation
replaces $15$ by $46$.

Let $B^\circ$ be the principal matrix. Set $d=(1,0,2,0,1,2,2,1,0,1,0,1,0)$. Starting from $[B^\circ\mid-\Id]$, the word
\[ 7,3,8,6,3,12,5,6,10,12,6,1,12 \]
gives $Q(Y)=Y^d\mathcal P_6(Y^{-1})$ at position $12$. To check this, give each initial mutable variable the value $1$ and keep the principal coefficients $Y$ independent. Write $X$ for the current variables, including coefficients, and $b_{ij}$ for the current matrix entries. At each step replace $X_k$ by
\[ \frac{\prod_j X_j^{[b_{kj}]_+}+\prod_j X_j^{[-b_{kj}]_+}}{X_k} \]
and mutate the matrix at $k$. The resulting nineteen exponents are $d-a$ for the exponents $a$ in~\eqref{grass:local-projective-polynomial}, each with coefficient one.
With the original frozen variables, transporting the coordinate
vector at terminal position $12$ back along the word gives
$e_{16}-e_6$. Here $6$ is the joining vertex of color $3=p_2^{-1}(0)$,
and $16$ the exterior vertex of color zero. By
\eqref{energy:primitive-seam} this is the degree of the pullback of the reversed joining variable of color $3$, which has color zero after the correction. The mutable degree $-e_6$ determines the corresponding variable with principal coefficients~\cite[Theorem~3.2]{CaoLiFaces}. Hence $Q$ is its principal polynomial. The mutable matrix is skew-symmetric, so the dual polynomial is also $Q$.

Choose a nondegenerate Jacobi-finite realization of the mutable quiver over $\mathbb C$ by~\cite[Theorem~3.4]{QPAmalgamation}, with Jacobian algebra $J$. A normalized reddening from this chart has the same mutable degree $-e_6$ at position $6$. Applying~\eqref{energy:seam-character-ratio} to that word gives $Q=F^{\rm quot}_{e_6J}$, $d=\dim e_6J$ and $\mathcal P_6=F^{\rm sub}_{e_6J}$. The only linear term of $Q$ is $Y_6$, whereas that of $\mathcal P_6$ is $Y_7$.

To compute the shift, restrict to $B=1$. On the first nine coordinate vectors the values of $L_3^{XY}=D_3(\,\cdot\,,1)$ are the first nine entries of $d$, since $Y^d$ is the greatest monomial of $Q$. Here $X,Y$ denote the two factors in their original order. These values agree with $N_{\{4,5,6\}}$ on the nine left minors. Both functions are exchange gradings, so they agree everywhere. Write $w(g)=N_{\{4,5,6\}}(A)$ and extend $d$ by zeros on the exterior vertices. By~\eqref{energy:unit-energy} and reflection,
\[ H(A,B)=w(g)-\langle d,g\rangle-\mathcal P_6^{\max}(-g). \]
By the shear the coefficient of $w$ at a right minor $q_K$ is the sum of $|I_j^2\cap\{4,5,6\}|$ over $j\in K$ with $j+1\notin K$. Thus the full coefficient vector of $w$ is
\[ (1,0,2,0,1,2,2,1,0;\ 2,1,3,2,0,1,2,2,1,0). \]
Subtracting $d$ gives exactly $N_{[4]}(B)-M$. The maximum assertion follows from Theorem~\ref{global:sharp-shift} with $S=\{2\}$.
\end{proof}

\begin{example}\label{energy:mixed-running}
Each classical highest tensor of Example~\ref{grass:mixed-exchange}
has right factor $123$, so the shift is two. For $A=12,14,45$,
respectively, $\mathcal P_6^{\max}(-g)$ takes the values $2,1,0$, giving
$H=0,1,2$. Thus $45$ attains the maximum with $123$ fixed. If we restrict the left width to zero, only the unit is available and the maximum drops to zero. The affinized $R$-matrix sends
$z^0(45)\otimes z^0(123)$ to $z^2(345)\otimes z^{-2}(12)$.
For $46\otimes145$ the shift is one and $\mathcal P_6^{\max}(-g)=0$, again
giving the coenergy of the second row.
\end{example}

The exterior coordinate vectors $e_{f_0},e_{f_3}$ have mutable degree zero. They represent $45\otimes123$ and $12\otimes456$. The formula gives values two and zero. Thus any shift has $c_{f_0}-c_{f_3}=2$. In particular a shift supported on the mutable vertices cannot work.

\subsection{Spectral parameters and Frieden's geometric \texorpdfstring{$R$}{R}-matrix}
\label{grass:frieden-comparison}\label{grass:mixed-spectral}

Frieden's geometric $R$-matrix reverses the order of the factors in
$\mathbb X_4\times\mathbb X_3$, where
$\mathbb X_d=\Gr(d,6)\times\mathbb C^\times$, by refactorizing
a product of loop matrices~\cite[Definition~5.1 and Theorem~5.4]{FriedenR}.
To compare it with the cluster map we must also specify the scales
of the two Pl\"ucker representatives.

Let $P=(p_I)$ and $Q=(q_K)$ be points of the cones over
$\Gr(2,6)$ and $\Gr(3,6)$, respectively. In the rectangular
cluster chart set
\[ x_j=p_{[j+1,j+2]},\qquad z_j=q_{[j+1,j+3]},\qquad f_j=x_{j+3}z_j \qquad(j\in\mathbb Z/6). \]
Intervals are cyclic and their Pl\"ucker subscripts are sorted in
increasing order. The left chart coordinates are those of $P$.
The amalgamated coordinate attached to a right chart minor $q_K$ is
$q_K\prod_{j\in K,\,j+1\notin K}x_j$, with indices read modulo six.
Dividing by these monomials recovers the right chart, so the nineteen coordinates of the amalgamated torus give birational coordinates on the product of cones. In this subsection $s,t$ denote independent invertible spectral parameters, one per factor. In the reversed order write $Q',P'$ for the points
of the two cones, $z'_j,x'_j$ for their cyclic minors, and
$f'_j=z'_{j+2}x'_j$ for the exterior generators.

The identification with Frieden's two Grassmannians depends on the
order of the factors. Write $\Delta_J(V)$ for the Pl\"ucker
coordinate indexed by $J$ and $w_0(i)=7-i$. Define the complementary
plane $\mu(V)$ and the cyclic shift $\rho$ on representatives by
\[ \Delta_J(\mu(V))=\Delta_{w_0(J^c)}(V),\qquad \Delta_J(\rho^a V)=\Delta_{J-a}(V). \]
Here $\rho$ is the twisted cyclic shift at parameter one.
We indicate the dimension and spectral parameter beneath each plane.
\begin{equation}\label{grass:spectral-dictionary}
 \underbrace{M=\mu(P),\quad N=\rho^4\mu(Q)}_{(4,s),\ (3,t)},
 \qquad
 \underbrace{N'=\mu(Q'),\quad M'=\rho^3\mu(P')}_{(3,t),\ (4,s)} .
\end{equation}
The shifts align the six products of cyclic minors in the two orders.
For a $d$-plane $V$ set $c_i(V)=\Delta_{[i-d+1,i]}(V)$.
If $h=1-j$, taking complements in \eqref{grass:spectral-dictionary}
gives
\begin{equation}\label{grass:spectral-cyclic}
 (c_h(M),c_h(N))=(x_{j+3},z_j),\qquad
 (c_h(N'),c_h(M'))=(z'_{j+2},x'_j).
\end{equation}

For a $d$-plane $V$ and a parameter $u$, let $g_d(V\mid u)(\lambda)$ be Frieden's folded loop matrix with loop indeterminate $\lambda$~\cite[Definition~3.13]{FriedenR}. Its $(i,j)$ entry is
\[ \frac{\Delta_{[j-d+1,j-1]\cup\{i\}}(V)}{c_{j-1}(V)} \begin{cases} 1 & j\le d,\\ u & j>d,\ i\ge j,\\ \lambda & j>d,\ i<j. \end{cases} \]
The numerator is zero if $i$ belongs to the cyclic interval. Set
\[ L(\lambda)=g_4(M\mid s)(\lambda)\,g_3(N\mid t)(\lambda), \qquad E=\det L(\lambda)_{\{4,5,6\},\{1,2,3\}} . \]
The minor $E$ is Frieden's geometric coenergy~\cite[Definition~6.3]{FriedenR}.
It is independent of $\lambda$, since $\lambda$ occurs neither in
the last three rows of the first matrix nor in the first three columns
of the second.

\begin{proposition}
\label{grass:mixed-spectral-lift}
On the dense open set where $st(s+t)\ne0$ and the chart formulas are defined, the following equations give a birational map to the extended torus in the reversed order. First take the planes
\begin{equation}\label{grass:spectral-planes}
 N'=g_4(M\mid s)(t)\,N,\qquad
 M'=g_3(N'\mid t)(-s)^{-1}M.
\end{equation}
Then choose their Pl\"ucker representatives by imposing
\begin{equation}\label{grass:spectral-scales}
 c_6(N')=c_6(N)E,\qquad c_6(M')=c_6(M)/E .
\end{equation}
Then $f'_j=f_j$ for each of the six colors. On forgetting the two
cone scales the map is Frieden's geometric $R$ on
$\mathbb X_4\times\mathbb X_3$. The map for the reverse order is
its inverse, including the two scales.
\end{proposition}
\begin{proof}
The determinants of $g_4(M\mid s)(\lambda)$ and $g_3(N\mid t)(\lambda)$ are $(s+\lambda)^2$ and $(t-\lambda)^3$, respectively.
At the zero of its determinant, each folded matrix has image equal
to the plane defining it~\cite[Proposition~3.17]{FriedenR}.
Frieden's refactorization theorem \cite[Theorem~5.4]{FriedenR} gives
\[ L(\lambda)=g_3(N'\mid t)(\lambda)\,g_4(M'\mid s)(\lambda). \]
Taking images at $t$ gives the first formula in
\eqref{grass:spectral-planes}. Taking images at $-s$ gives the
second, since $g_3(N'\mid t)(-s)$ is invertible.

At $\lambda=0$ the matrices are lower triangular, with $i$th
diagonal entry $u^{\mathbf1_{i>d}}c_i(V)/c_{i-1}(V)$.
Equating diagonal
entries of the two factorizations gives
\[ \frac{c_i(M)c_i(N)}{c_{i-1}(M)c_{i-1}(N)} =\frac{c_i(N')c_i(M')}{c_{i-1}(N')c_{i-1}(M')}. \]
Equation~\eqref{grass:spectral-scales} fixes the product at $i=6$. The other five products follow successively, and~\eqref{grass:spectral-cyclic} identifies them with the exterior generators. Refactorizing in reverse order preserves the same product matrix $L$ and hence the same minor $E$. The two changes of scale in~\eqref{grass:spectral-scales} then cancel, recovering the original representatives.
\end{proof}

For explicit computations the first three columns of $g_3(N\mid t)$
have minors $\Delta_I(N)/c_6(N)$
\cite[(3.13)]{FriedenR}. Consequently the Pl\"ucker
coordinates of $Q'$ are
\begin{equation}\label{grass:spectral-first-output}
 q'_K=c_6(N)\det L(t)_{w_0(K^c),\{1,2,3\}} .
\end{equation}
Indeed these columns after multiplication span $N'$, and their
bottom minor is $E$. The second formula of
\eqref{grass:spectral-planes} and its normalization in
\eqref{grass:spectral-scales} then determine $P'$. In particular
the specialization $s=t=1$ is regular at a generic chart point,
since the two determinant roots are $1$ and $-1$.

Figure~\ref{fig:grass-spectral} shows the symmetric six-color seed
of~\cite[Figure~2 and Section~7.2.3]{Tensor} with the two spectral
parameters adjoined as frozen variables. The joining vertices
$4,\ldots,9$ carry $x_0,\ldots,x_5$, respectively. The two new
arrows are $s\to x_0$ and $x_4\to t$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[crystal quiver,x=1.10cm,y=.86cm]
  \node[q left] (g1) at (-3.68,2.44) {\(1\)};
  \node[q left] (g2) at (0,3.06) {\(2\)};
  \node[q left] (g3) at (3.68,2.44) {\(3\)};
  \foreach \v/\x/\y in {4/-5.33/1.04,5/-3.15/.64,6/-1.10/.14,
                        7/1.10/.14,8/3.15/.64,9/5.33/1.04}
    \node[q seam] (g\v) at (\x,\y) {\(\v\)};
  \node[q right] (g13) at (0,-1.39) {\(13\)};
  \node[q right] (g11) at (-2.36,-1.64) {\(11\)};
  \node[q right] (g12) at (2.36,-1.64) {\(12\)};
  \node[q right] (g10) at (0,-3.48) {\(10\)};
  \foreach \i/\x/\y in {0/-4.64/-1.92,1/2.10/-2.91,2/5.04/-1.92,
                         3/0/-.44,4/-3.38/-.44,5/-.67/-2.51}
    \node[q right frozen] (f\i) at (\x,\y) {\(f_{\i}\)};
  \foreach \u/\v in {1/5,6/1,3/9,3/7,8/3,4/1,5/6,6/7}
    \draw[q left edge] (g\u) -- (g\v);
  \draw[q left edge] (g1) .. controls (-2.50,2.85) and (-1.28,3.06) .. (g2);
  \draw[q left edge] (g2) .. controls (1.28,3.06) and (2.50,2.85) .. (g3);
  \draw[q left edge] (g2) .. controls (-.51,2.24) and (-.95,1.24) .. (g6);
  \draw[q left edge] (g7) .. controls (.95,1.24) and (.51,2.24) .. (g2);
  \draw[q left edge] (g5) .. controls (-3.91,.68) and (-4.63,.81) .. (g4);
  \draw[q left edge] (g9) .. controls (4.63,.81) and (3.91,.68) .. (g8);
  \draw[q left edge] (g9) .. controls (4.55,5.05) and (-4.55,5.05) .. (g4);
  \foreach \u/\v in {13/6,6/11,8/12}
    \draw[q joint edge] (g\u) -- (g\v);
  \draw[q joint edge] (g11) .. controls (-2.51,-.89) and (-2.83,-.14) .. (g5);
  \draw[q joint edge] (g12) .. controls (3.52,-1.06) and (4.49,-.13) .. (g9);
  \draw[q joint edge] (g13) .. controls (1.16,-1.04) and (2.29,-.43) .. (g8);
  \draw[q joint edge] (g7) .. controls (.93,-.40) and (.46,-1.02) .. (g13);
  \draw[q joint edge] (g4) .. controls (-4.60,-1.44) and (-2.92,-2.94) .. (g10);
  \foreach \u/\v in {g10/g12,g11/g13,g12/g13,g13/g10,f4/g11,g12/f1,f2/g12,g13/f3}
    \draw[q right edge] (\u) -- (\v);
  \draw[q right edge] (g10) .. controls (-1.69,-2.78) and (-2.12,-2.34) .. (g11);
  \draw[q right edge] (g10) .. controls (-1.45,-3.53) and (-3.22,-2.99) .. (f0);
  \draw[q right edge] (f1) .. controls (1.56,-3.20) and (1.41,-3.39) .. (g10);
  \draw[q right edge] (f5) .. controls (-.65,-2.84) and (-.35,-2.94) .. (g10);
  \draw[q right edge] (g11) .. controls (-1.87,-1.83) and (-1.39,-2.10) .. (f5);
  \foreach \u/\v in {f0/g4,g5/f4,f3/g7,g9/f2}
    \draw[q boundary edge] (\u) -- (\v);
  \node[q frozen,fill=orange!35] (sp) at (-6.72,1.04) {$s$};
  \node[q frozen,fill=orange!35] (tp) at (4.13,1.34) {$t$};
  \draw[q arrows,draw=orange!70!black,line width=.83pt] (sp) -- (g4);
  \draw[q arrows,draw=orange!70!black,line width=.83pt] (g8) -- (tp);
\end{tikzpicture}
\caption{The full $\tau$-amalgamation for $\Gr(2,6)$ and $\Gr(3,6)$
in order $12$. The gold squares mark the spectral parameters
$s,t$. The six exterior variables are $f_j=x_{j+3}z_j$.}
\label{fig:grass-spectral}
\end{figure}

\begin{theorem}
\label{grass:spectral-mutations}
The color-corrected $R$-matrix lifts to the extended seed in
Figure~\ref{fig:grass-spectral}. In order
$21$ the spectral arrows are $t\longrightarrow z'_0$ and
$z'_3\longrightarrow s$. The induced rational map on the cones is
given by~\eqref{grass:spectral-planes}--\eqref{grass:spectral-scales}.
Consequently the induced map on the planes is Frieden's geometric
$R$-matrix, and the geometric coenergy is
\[ E=\frac{q'_{456}}{q_{234}}=\frac{p_{56}}{p'_{23}}. \]
\end{theorem}
The formula for $E$ follows from~\eqref{grass:spectral-cyclic} at $h=6$ and~\eqref{grass:spectral-scales}. Since $f_1=x_4q_{234}$, we obtain $E=x_4 q'_{456}/f_1$.
Thus a single terminal cluster variable and two initial variables
determine $E$.

\begin{proof}[Proof of Theorem~\ref{grass:spectral-mutations}]
We compare the two rational maps on the cluster generators. In Figure~\ref{fig:grass-spectral} the inner vertices are $1,2,3$ on the left and $10,11,12,13$ on the right. Use the mutation word
\begin{equation}\label{grass:spectral-word}
\begin{gathered}
 1,5,7,8,3,9,12,1,6,10,11,13,1,7,10,8,2,1,2,3,1,9,\\
 4,1,9,7,5,10,13,11,5,6,2,12,11,6,3,5,13,12,9,6,12,11 .
\end{gathered}
\end{equation}
With principal coefficients, the terminal variable in position $a$
has mutable degree $-e_{j_a}$, where
\[ (j_1,\ldots,j_{13})=(6,12,1,11,2,9,10,13,5,7,8,4,3). \]
Indeed, mutating the framed matrix along~\eqref{grass:spectral-word} gives these negative units as the columns of the terminal $g$-matrix. Relabeling by $a\mapsto j_a$ therefore gives the normalized reddening of Theorem~\ref{thetaR:full}. In this order the terminal spectral arrows are $4\to s$ and $t\to7$. The color correction carries $4,7$ to $z'_3,z'_0$, respectively, and fixes the six exterior variables after composition with the seed map.

Write $U_j$ for the terminal variable of mutable degree $-e_j$.
For each nonconsecutive pair $a,b$, set $Y'_{ab}=p'_{ab}z'_az'_b$.
In the reversed symmetric chart, rotation by three gives the
following identities.
\begin{equation}\label{grass:spectral-cluster-table}
\begin{array}{c|l}
 j & U_j\ \text{in the indicated order}\\ \hline
 1,2,3 & Y'_{35},\ Y'_{36},\ Y'_{13}\\
 4,\ldots,9 & q'_{456},\ q'_{156},\ q'_{126},\ q'_{123},\
                   q'_{234},\ q'_{345}\\
 10,\ldots,13 & q'_{145},\ q'_{146},\ q'_{245},\ q'_{124}
\end{array}
\end{equation}
We give the Laurent polynomial calculation for~\eqref{grass:spectral-cluster-table}. Work in the nineteen initial cluster variables and $s,t$, all independent. On the cluster side compute $U_j$ by the exchange relation of Section~\ref{grass:marked-polynomial} along~\eqref{grass:spectral-word}, using the extended ice matrix. On the loop matrix side first undo the interchange of $10$ and $13$ and mutate at $13,12,11,10,13$ to recover the rectangular charts. The left inner minors are $13,14,15$ and the right ones are $124,134,125,145$ after dividing out the left monomials of Section~\ref{grass:frieden-comparison}. To recover the remaining minors of either factor, repeatedly solve
\[ \Delta_{Iac}\Delta_{Ibd}=\Delta_{Iab}\Delta_{Icd}+\Delta_{Iad}\Delta_{Ibc} \]
for an unknown factor on the left whenever the other five minors are known. Here $a<b<c<d$ lie outside $I$ and $Iac$ abbreviates $I\cup\{a,c\}$.

By~\eqref{grass:spectral-first-output} and Cauchy--Binet, for every three-element set $K$ we have
\[ q'_K=\sum_{|J|=3}\det g_4(M\mid s)(t)_{w_0(K^c),J}\,\Delta_J(N). \]
Expanding these determinants by the entry formula in Section~\ref{grass:frieden-comparison} gives the same coefficients as the cluster calculation for $U_4,\ldots,U_{13}$. In order, the numbers of distinct Laurent monomials are
\[ 52,\ 44,\ 30,\ 42,\ 36,\ 44,\ 44,\ 68,\ 100,\ 72. \]
For example, $K=126$ gives rows $2,3,4$. The expansion has ten monomials independent of $t$ and twenty multiplied by $t$, all with coefficient one and independent of $s$. Setting the nineteen original variables to one therefore gives $10+20t$.

For the three remaining coordinates set $A=g_3(N'\mid t)(-s)$.
Let $\pi(a)$ be the representative of $10-a\bmod 6$ in
$\{1,\ldots,6\}$, and form $\bar A$ by multiplying column
$\pi(a)$ of $A$ by its denominator $z'_a$ for each $a$.
For a pair $I=\{a,b\}$ set
\[ H_I=\sum_{|D|=2}(-1)^{\sum D+\sum\pi(I)} \det\bar A_{D,\pi(I)}\,p_{w_0(D)} , \]
where the indices of each minor are in increasing order and
$\sum D$ denotes the sum of the elements of $D$.
The complementary minor identity for $M'=A^{-1}M$ gives $p'_I=C H_I/(z'_a z'_b)$, where the common factor $C$ accounts for the determinant of $A$ and the choice of representative. Since $p'_{12}=f_0/z'_2$, we have $C=f_0 z'_1/H_{12}$. Thus the remaining comparisons reduce to
\[ U_j H_{12}=f_0 z'_1 H_I,\qquad (j,I)=(1,35),(2,36),(3,13). \]
Substitute the preceding expansions for $q'_K$ in $\bar A$ and expand the two-by-two minors. After collecting like monomials the coefficients agree on both sides, with $2757$, $5277$ and $4914$ distinct terms, respectively. Together with the action on the frozen variables this verifies equality on the entire function field. The accompanying script \texttt{verify\_spectral.py} checks these coefficient identities in the twenty-one independent variables.
\end{proof}
Finally the two constructions agree on the abstract crystals
in every bidegree. In Frieden's positive coordinates on $\mathbb X_d$,
tropicalization at width $L$ gives $B^{6-d,L}$.
His geometric $R$-matrix tropicalizes to $\check R$, and $E$
to local coenergy with the normalization of this section
\cite[Definition~4.1, Theorems~5.12 and~6.6, and (2.2)]{FriedenR}.
Thus, after identifying the crystal elements in the two parametrizations, Frieden's formulas and ours give the same exchange and coenergy. For the change of tropical convention we use
$\operatorname{Trop}_{\min}(f)(u)=-\operatorname{Trop}_{\max}(f)(-u)$.

\appendix
\addtocontents{toc}{\protect\addvspace{.5\baselineskip}}
\makeatletter
\def\toclevel@section{0}\def\toclevel@subsection{1}\def\toclevel@subsubsection{2}
\makeatother
\section{Selected colors and the partner obstruction}\label{app:matching-calculations}

\subsection{Restrictions of the two seeds}\label{thetaR:partial-obstruction}

The map~\eqref{thetaR:mixed} identifies $\Sigma_{12}|_{p_2(I)}$ with $\Sigma_{21}|_I$. We ask when the same mutation sequence and identification of mutable vertices also give an isomorphism $\Sigma_{12}|_I\to\Sigma_{21}|_I$.

In the symmetric chart of $\Sigma_{12}$ let $a_i$ be the row of $f_i$ on the mutable columns and $d_i$ its symmetrizing integer. A permutation $q:I\to I$ identifies the selected exterior vertices after this sequence precisely when
$(d_i,a_i)=(d_{p_2(q(i))},a_{p_2(q(i))})$ for $i\in I$.
Indeed, mutation acts on each frozen row separately by a bijection.
By~\eqref{thetaR:mixed} this bijection sends $a_{p_2(j)}$ to the row
at $f'_j$ in $\Sigma_{21}|_I$. Equality of the symmetrizing integers gives
the reciprocal entries by skew-symmetrizability. Hence a permutation
exists precisely when the two lists of pairs indexed by $I$ and
$p_2(I)$ agree with multiplicities. If the pairs are distinct on
$I\cup p_2(I)$, this means $p_2(I)=I$ and
$q=p_2^{-1}|_I$.
There is also an obstruction independent of the mutation sequence. Let $\alpha_a$ be the partial injection on $I$ defined by $\alpha_a(i)=p_a(i)$ when $p_a(i)\in I$. The partner graphs of $\Sigma_{12}|_I$ and $\Sigma_{21}|_I$ are the directed graphs of $\alpha_2\alpha_1$ and $\alpha_1\alpha_2$, respectively. Indeed, Theorem~2.3 of~\cite{Tensor} determines each partner before specialization, and~\cite[Corollary~5.5]{FeiTheta} shows that a partner exists after specialization exactly when the original partner survives. By uniqueness of partners, any direct cluster isomorphism with frozen permutation $q$ must satisfy
\[ q(\alpha_2\alpha_1)q^{-1}=\alpha_1\alpha_2 \]
as partial maps, including equality of domains. In particular the numbers of directed paths of each length among the connected components must agree. An isolated color counts as a path of length zero.

\subsection{Matching seeds}\label{trop:matching-factors}

A \emph{matching} $p$ on $I$ is a fixed-point-free involution. Its \emph{matching seed} has one copy of $f\to x\leftarrow g$ for each pair $\{f,g\}$, with $x$ mutable and $f,g$ frozen. As in Section~\ref{group:sl2}, the relation $xx'=1+fg$ gives partner permutation $p$. Both sink monomials are $x'$, so the boundary Cartan matrix is $2\Id_I$.

For one pair, a regular degree $(u,a_f,a_g)$ in the source chart represents $x^{[u]_+}(x')^{[-u]_+}f^{a_f}g^{a_g}$. Set $d=|u|+a_f+a_g$. In the sink chart the degree is $(-u,k_f,k_g)$, where
\[ k_h=a_h+[u]_+,\qquad d-k_h=a_{p(h)}+[-u]_+\qquad(h=f,g). \]
These are the upper and lower string lengths, respectively. Raising in color $h$ adds $e_{x'}-e_h$ in the sink chart, so it decreases $k_h$ by one and fixes $k_{p(h)}$ and $d=k_f+k_g-u$. Conversely $u=k_f+k_g-d$ and $a_h=k_h-[u]_+$ recover a regular degree whenever $0\le k_f,k_g\le d$. Thus the tuple of integers $d$, one per pair, indexes the connected components. Each component is a product of square grids.

\begin{proposition}\label{prop:matching-R}
For two matching seeds on $I$, there is a unique strict color-preserving isomorphism to the reversed tensor product that interchanges the two tuples indexing the components of the factors. In a given color, let $m,n$ be the total string lengths and $k,l$ the upper string lengths. In reverse order the upper string lengths are
\begin{equation}\label{eq:matching-R}
 k'=j+[s-m]_+,\qquad l'=s-k',\qquad s=k+l,\qquad j=\min(k,n-l).
\end{equation}
\end{proposition}
\begin{proof}
The rank-one tensor rule places $(k,l)$ on the string of highest weight $m+n-2j$, at distance $s-j$ from its highest vertex $(j,0)$. In reverse order the first $m-j$ lowering steps act on the right. Thus the new left upper length is $j+[(s-j)-(m-j)]_+$, giving~\eqref{eq:matching-R}. Each possible highest weight occurs once in this rank-one tensor product. Since the colors act independently, the isomorphism is unique and agrees with the crystal commutor of~\cite{HeK} on each pair of components. Reversing the order gives the inverse, and if either factor is the unit the map interchanges the factors.
\end{proof}

Two distinct colors are paired exactly when their total string lengths agree on every component. Thus every crystal automorphism permuting the colors preserves the matching. If $p_1,p_2$ do not commute, no automorphism of the second crystal induces $p_1$. Proposition~\ref{prop:matching-R} still gives a color-preserving crystal commutor.

For example, take $p_1=(12)(34)(56)$ and $p_2=(23)(45)(61)$. Since $p_2p_1$ has order three, the matchings do not commute. The strict commutor of Proposition~\ref{prop:matching-R} cannot come from a cluster isomorphism on these two full seeds by Proposition~\ref{prop:exact-frozen-obstruction}.

\paragraph{An obstruction for every permutation.}
For a partial gluing we can even rule out every exterior permutation. First glue the preceding two matchings in full. The partner is $p_2p_1=(135)(264)$. Leave the old colors $1,6$ unselected and rename $3,5,4,2$ as $1,2,3,4$, respectively. Adjoin the disjoint matching $(56)(78)$, selecting all four new colors, to obtain the first factor $A$. For $B$ take the matching $(13)(26)(48)(5a)(7b)$ with $a,b$ unselected. The common selected matrix is $2\Id$ and the partial partner maps are
\[ \alpha=(1\to2)(3\to4)(56)(78),\qquad \beta=(13)(26)(48), \]
where omitted values are undefined. The arrows of $\beta\alpha$ are $1\to6,\ 3\to8,\ 5\to2,\ 7\to4$. The paths of $\alpha\beta$ are $1\to4\to7,\ 3\to2\to5$ and the isolated vertices $6,8$. Thus the two graphs cannot be identified. Both orders admit reddening by~\cite[Theorem~6.2]{Tensor}.

\section{Reconstruction from a monoid of degrees}
\label{app:reconstruction}

Here we prove the two assertions used in Theorem~\ref{energy:full-reconstruction} and show why the set of available degrees matters. Throughout, $\Omega$ is any additive submonoid of $\mathbb Z^m$ containing $\mathbb N^m$. When $\Omega=\mathbb Z^m$, the first assertion is the lattice form of Thurston's theorem on possibly asymmetric integral seminorms applied to $-h$~\cite[Theorem~6.1 of the arXiv version]{CossariniDehornoy}.

\begin{lemma}\label{energy:integral-majorants}
Let $h:\Omega\to\mathbb Z$ be positively homogeneous and superadditive with $h(e_j)=0$ and finite bounds $U_j$ as in Theorem~\ref{energy:full-reconstruction}. For every $v\in\Omega$ there is an $a\in\mathbb Z^m$ with $0\le a_j\le U_j$ such that
\[ \langle a,v\rangle=h(v),\qquad \langle a,w\rangle\ge h(w)\quad(w\in\Omega). \]
\end{lemma}
\begin{proof}
Superadditivity gives $h(w+e_j)\ge h(w)$. Let $q$ be any positively homogeneous superadditive integral function on $\Omega$ whose first differences in direction $e_j$ lie in $[0,U_j]$. For $u,w\in\Omega$ define
\[ q_u(w)=\lim_{n\to\infty}\big(q(nu+w)-nq(u)\big). \]
The sequence starts at $q(w)$ and is nondecreasing by superadditivity. Write $w=w^+-w^-$ for the decomposition into positive and negative parts. Adding $w^-$ to $nu+w$ and using the upper bounds starting at $nu$ gives
\[ q(nu+w)\le q(nu+w^+)\le nq(u)+\langle U,w^+\rangle . \]
Thus the sequence stabilizes. In particular $q_u$ is integral and majorizes $q$. The same first difference bounds pass to $q_u$. Taking the subsequence $dn$ in the limit for $q_u(dw)$ gives $q_u(dw)=dq_u(w)$ for each positive integer $d$. Applying superadditivity to $nu+w$ and $nu+w'$ and taking the limit at $2n$ gives superadditivity of $q_u$.

Reindexing gives $q_u(w+u)=q_u(w)+q(u)$. Any identity $q(w+b)=q(w)+\beta$ valid for all $w\in\Omega$ with fixed $b\in\Omega$ passes to $q_u$ with the same slope $\beta$. Starting with $h$, apply the construction successively along $v,e_1,\ldots,e_m$. The resulting function $r$ majorizes $h$, has $r(0)=0$ and $r(v)=h(v)$, and has constant first differences $a_j\in[0,U_j]\cap\mathbb Z$. Since $w+w^-=w^+$,
\[ r(w)+\langle a,w^-\rangle=r(w^+)=\langle a,w^+\rangle. \]
This proves the assertion using only translations by elements of $\Omega$.
\end{proof}

\begin{proposition}\label{energy:forced-support}
Suppose $h(v)=\operatorname{Trop}_{\min}P(v)$ on $\Omega$ for a polynomial as in Theorem~\ref{energy:full-reconstruction}. Define $E_H,K_{\min},K_H$ from $h$ by~\eqref{energy:forced-differences} and~\eqref{energy:intrinsic-polytope}. Then the assertions of that theorem about the support, vertices and Newton polytopes hold. Moreover
\[ K_H=K_{\min}+\Omega^\vee,\qquad \Omega^\vee=\{b\in\mathbb R^m:\langle b,v\rangle\ge0\text{ for all }v\in\Omega\}. \]
\end{proposition}
\begin{proof}
Write $A=\supp P$. If $b\in A$ minimizes at $w$ and $w\pm e_j\in\Omega$, then
\[ h(w+e_j)-h(w)\le b_j\le h(w)-h(w-e_j). \]
Thus at a point satisfying~\eqref{energy:forced-differences} every minimizing exponent equals $a$. This proves $E_H\subseteq A$ for every solution, and each such $a$ is a vertex of $\operatorname{conv}E_H$. Taking $w=(1,\ldots,1)$ gives $0\in E_H$.

Fix $v\in\Omega$. Choose $u\in\mathbb Z_{>0}^m$ separating the exponents of $A$ by their pairings with $u$, for instance by taking successive powers of a sufficiently large integer. For large $N$ the unique minimizer $a$ at $w=Nv+u$ also minimizes at $v$. For large $r$ the same exponent minimizes at $rw\pm e_j$ for every $j$, since the strict gaps at $w$ grow linearly with $r$. All these points lie in $\Omega$ because $ru\pm e_j\in\mathbb N^m$. The differences at $rw$ therefore recover $a$ by~\eqref{energy:forced-differences}, and $\langle a,v\rangle=h(v)$.

Consequently $E_H$ attains $h$ everywhere and is itself the support of a solution. Its largest $j$th coordinate is at most $U_j$ by~\eqref{energy:forced-differences}. The reverse inequality follows by bounding each forward difference by the $j$th coordinate of a minimizing exponent in $E_H$. Every solution satisfies~\eqref{energy:intrinsic-polytope}. Conversely $K_H$ lies in the nonnegative orthant by testing the coordinate vectors. Summing the monomials at the lattice points of any $Q$ in~\eqref{energy:intrinsic-polytope} therefore gives a solution.

The defining inequalities give $K_{\min}+\Omega^\vee\subseteq K_H$. If $b$ lies outside this closed convex sum, strict separation gives $v$ with
\[ \langle b,v\rangle<\inf_{a\in K_{\min}+\Omega^\vee}\langle a,v\rangle. \]
Finiteness of the infimum puts $v$ in the closed cone generated by $\Omega$, by the bipolar theorem. The strict inequality against the compact set $K_{\min}$ persists for a nearby nonnegative rational combination of elements of $\Omega$. Clearing denominators gives a direction in $\Omega$ violating the defining inequality for $K_H$.
\end{proof}

\begin{example}[A connected pair of type $A_1^{(1)}$]\label{energy:connected-obstruction}
Take mutable vertices $a,b,c,x,y,z$ and frozen vertices $f,g$. Use the skew-symmetric exchange matrix with $B_{fg}=0$ and mutable rows
\[
\begin{aligned}
 B_a&=-e_b+e_c+e_f-e_g, & B_x&=-e_b+e_c+3e_y-3e_z,\\
 B_b&=e_a-2e_c+e_x, & B_y&=-3e_x+3e_z,\\
 B_c&=-e_a+2e_b-e_x, & B_z&=3e_x-3e_y .
\end{aligned}
\]
The mutable quiver is connected. Mutating successively at $a,b,c$ gives
\[ aa'=cf+bg,\qquad bb'=fx+a'c,\qquad cc'=a'f+b'g. \]
On the mutable columns the frozen rows evolve as follows, with primed variables occupying the same positions as their predecessors.
\[
\begin{array}{c|cccc}
 &\text{initial}&\mu_a&\mu_b\mu_a&\mu_c\mu_b\mu_a\\ \hline
 f&-e_a&e_a-e_b&e_b-e_c&e_c\\
 g&e_a&-e_a+e_c&-e_a+e_c&-e_c
\end{array}
\]
Thus $M_f=N_g=a$ and $M_g=N_f=c'$ for the identity partner map. Tropical mutation in the forward direction for $a$ and in reverse for $c'$ gives
\[
\begin{aligned}
 a:\quad e_a&\longmapsto -e_a+e_b+e_g\longmapsto -e_b+e_c+e_g\longmapsto -e_c+2e_g,\\
 c':\quad e_c&\longmapsto e_a-e_c+e_f\longmapsto e_a-e_c+e_f\longmapsto -e_a+2e_f .
\end{aligned}
\]
These are the two exactness identities in the respective sink charts. Eliminating the intermediate variables gives
\[ ac'=f^2+g^2+fg\,\frac{b^2+c^2+ax}{bc}
       =f^2+g^2+fg\,\frac{(a')^2+(b')^2+c'x}{a'b'}. \]
The greatest $f$-exponent of $c'$ in the $f$-sink chart and the greatest $g$-exponent of $a$ in the $g$-sink chart are both two. Thus both off-diagonal Cartan entries are $-2$.

We claim that every mutable degree $v$ with finite principal lift satisfies
\begin{equation}\label{energy:triangle}
 L(v):=v_x+v_y+v_z\ge0.
\end{equation}
Following~\cite[Lemmas~1--2]{Speyer}, let $k$ be the rational function field in the remaining variables, including the principal coefficients. The lift is Laurent in the initial chart and the three charts obtained by mutating separately at $x,y,z$~\cite[Theorem~7.5]{GHKK}. Its initial monomial has degree $L(v)$ in $x,y,z$. We may argue one homogeneous component at a time. Indeed, the exchange $xx'=Ay^3+Bz^3$ with $A,B\in k^\times$ gives $x'$ degree two, and likewise for $y',z'$. Scaling $x,y,z$ simultaneously and comparing coefficients shows that each component is Laurent in all four charts.
Suppose a nonzero component of degree $d<0$ is $N/(x^i y^j z^\ell)$ with $N\in k[x,y,z]$ and minimal nonnegative denominator exponents. After a cyclic permutation we may assume $i=\max(i,j,\ell)>0$. Then $N(0,y,z)\ne0$. The coefficient of $(x')^i$ in the adjacent chart is
\[ \frac{N(0,y,z)}{y^jz^\ell(A y^3+B z^3)^i}\in k[y^{\pm1},z^{\pm1}]. \]
The binomial is coprime to $yz$, so its $i$th power divides $N(0,y,z)$ in $k[y,z]$. This contradicts $\deg N=d+i+j+\ell<3i$, proving~\eqref{energy:triangle}.

Glue two copies along both colors, using $x,y,z$ from the first copy in $L$. By~\eqref{energy:projection}, $L\ge0$ throughout $\Omega$. Thus $1$ and $1+(Y_xY_yY_z)^n$ give $H=0$ with zero shift for every $n\ge1$. The Newton polytopes have unbounded diameters.

To test the first difference bound take $s=s_f$ and define $H$ to depend only on $v$, with
\[ h(v)=\begin{cases}\min(0,v_s),&L(v)=0,\\0,&L(v)>0.\end{cases} \]
The shift is zero. This function is nonpositive and positively homogeneous. It is superadditive since a sum has $L=0$ exactly when both summands do, and $\min(0,v_s)$ is superadditive. At exterior degree $ne_f$ the shear sends the mutable degrees $-ne_s$ and $-ne_s+e_x$ to the regular pairs $(0,ne_f)$ and $(e_x,ne_f)$, respectively. Yet
\[ h(-ne_s+e_x)-h(-ne_s)=n . \]
Thus conditions~(1) and~(2) of Theorem~\ref{energy:full-reconstruction} alone do not imply existence.
\end{example}

\paragraph{Nonuniqueness for local coenergy.}
Adjoin to the first seed of Proposition~\ref{kr:pseven-all} a disjoint coefficient-free triangle with three arrows on each side, oriented cyclically. The principal theta series multiply for disjoint seeds. Indeed, wall crossings in different factors commute, and for a generic final point two broken lines combine uniquely by interleaving their bends. Projection recovers each line. Positivity and the initial terms give finiteness exactly when both series are finite.

Extend the exchange by the identity on the triangle, carrying it with its factor. Since the boundary operators preserve the triangle degree, each such degree with finite lift gives a copy of the original tensor crystal with the same local coenergy. Extend the shift by zero. By~\eqref{energy:triangle}, $\mathcal P_6$ and $\mathcal P_6(1+Y_xY_yY_z)$ give the same coenergy but have different Newton polytopes. Here we allow all polynomials in~\eqref{energy:full-newton-identity}.

Arbitrary component constants can also obstruct existence. Adjoin an isolated mutable vertex $s$ to the first factor. Powers of its two cluster variables realize every integer degree there. Add $h$ of Example~\ref{energy:connected-obstruction} with this $s$ to the coenergy. It is constant on each component and zero at the coordinate vectors. The sum still satisfies conditions~(1) and~(2) of Theorem~\ref{energy:full-reconstruction}, but its first differences in direction $e_x$ are unbounded.

The same reconstruction argument applies to a single seed. Its mutable projection consists of the degrees with finite principal lift, since large frozen translations ensure regularity. The triangle in Example~\ref{energy:connected-obstruction} persists after gluing, so uniqueness for $H=0$ fails even on the regular degrees of the glued seed.
\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.0 pro to explore proof arguments and revise the exposition. The author takes full responsibility for the mathematical content.

\bibliographystyle{amsplain}

\begin{thebibliography}{KKM+92}
\bibitem[BFZ05]{GroupBFZ} A.~Berenstein, S.~Fomin, and A.~Zelevinsky, \href{https://arxiv.org/abs/math/0305434}{\emph{Cluster algebras III. Upper bounds and double Bruhat cells}}, Duke Math. J. \textbf{126} (2005), 1--52.

\bibitem[Ber21]{Bergman} G.~M.~Bergman, \href{https://doi.org/10.1080/00927872.2021.1874400}{\emph{On core quandles of groups}}, Comm. Algebra \textbf{49} (2021), 2516--2537.

\bibitem[CL20]{CaoLiFaces} P.~Cao and F.~Li, \href{https://doi.org/10.1007/s00208-020-02033-1}{\emph{The enough $g$-pairs property and denominator vectors of cluster algebras}}, Math. Ann. \textbf{377} (2020), 1547--1572.

\bibitem[CD25]{CossariniDehornoy} M.~Cossarini and P.~Dehornoy, \href{https://doi.org/10.2140/agt.2025.25.4499}{\emph{Intersection norms on surfaces and Birkhoff sections for geodesic flows}}, Algebr. Geom. Topol. \textbf{25} (2025), no.~8, 4499--4545, \href{https://arxiv.org/abs/1604.06688v4}{arXiv:1604.06688v4}.

\bibitem[DWZ08]{DWZPotentials} H.~Derksen, J.~Weyman, and A.~Zelevinsky, \href{https://arxiv.org/abs/0704.0649}{\emph{Quivers with potentials and their representations I: Mutations}}, Selecta Math. (N.S.) \textbf{14} (2008), 59--119.

\bibitem[DWZ10]{DWZRep} H.~Derksen, J.~Weyman, and A.~Zelevinsky, \href{https://arxiv.org/abs/0904.0676}{\emph{Quivers with potentials and their representations II: Applications to cluster algebras}}, J.~Amer. Math. Soc. \textbf{23} (2010), 749--790.

\bibitem[Fei23a]{FeiI} J.~Fei, \href{https://arxiv.org/abs/2309.08326v4}{\emph{Crystal structure of upper cluster algebras}}, arXiv:2309.08326 (2023), version~4.

\bibitem[Fei26b]{FeiTheta} J.~Fei, \href{https://hexagonmath.org/pdf/2611.00790v3}{\emph{Crystal structures on theta bases}}, Hexagon 2611.00790v3 (2026).

\bibitem[Fei26c]{KRCartan} J.~Fei, \href{https://hexagonmath.org/pdf/2611.00816v2}{\emph{Kirillov--Reshetikhin crystals from cluster structures on KR Cartan algebras}}, Hexagon 2611.00816v2 (2026).

\bibitem[Fei26d]{QPAmalgamation} J.~Fei, \emph{$\tau$-amalgamation of quivers with potential}, Hexagon 2612.01222v3 (2026).

\bibitem[Fei26e]{Tensor} J.~Fei, \href{https://hexagonmath.org/2612.01224v4}{\emph{Cluster realization of tensor products of crystals}}, Hexagon 2612.01224v5 (2026).

\bibitem[Fei26f]{FeiXM} J.~Fei, \href{https://hexagonmath.org/pdf/2612.03887v2}{\emph{Cluster algebras, fusion products, and the $X=M$ conjecture}}, Hexagon 2612.03887v2 (2026).

\bibitem[FL26]{FeiLiuQuantum} J.~Fei and T.~Liu, \href{https://arxiv.org/abs/2612.19791}{\emph{Quantum cluster $R$-matrices and affine coenergy}}, arXiv:2612.19791 (2026).

\bibitem[FZ99]{GroupFZ} S.~Fomin and A.~Zelevinsky, \href{https://arxiv.org/abs/math/9802056}{\emph{Double Bruhat cells and total positivity}}, J.~Amer. Math. Soc. \textbf{12} (1999), 335--380.

\bibitem[FZ07]{FZIV} S.~Fomin and A.~Zelevinsky, \href{https://doi.org/10.1112/S0010437X06002521}{\emph{Cluster algebras IV: coefficients}}, Compos. Math. \textbf{143} (2007), 112--164.

\bibitem[Fri21]{FriedenR} G.~Frieden, \href{https://doi.org/10.1016/j.aim.2021.108000}{\emph{The geometric $R$-matrix for affine crystals of type $A$}}, Adv. Math. \textbf{392} (2021), 108000.

\bibitem[FG19]{FujiwaraGyoda} S.~Fujiwara and Y.~Gyoda, \href{https://doi.org/10.3842/SIGMA.2019.040}{\emph{Duality between final-seed and initial-seed mutations in cluster algebras}}, SIGMA \textbf{15} (2019), 040.

\bibitem[GHKK18]{GHKK} M.~Gross, P.~Hacking, S.~Keel, and M.~Kontsevich, \href{https://arxiv.org/abs/1411.1394}{\emph{Canonical bases for cluster algebras}}, J.~Amer. Math. Soc. \textbf{31} (2018), no.~2, 497--608.

\bibitem[HK06]{HeK} A.~Henriques and J.~Kamnitzer, \href{https://arxiv.org/abs/math/0406478}{\emph{Crystals and coboundary categories}}, Duke Math. J. \textbf{132} (2006), no.~2, 191--216.

\bibitem[ILP19]{ILP} R.~Inoue, T.~Lam, and P.~Pylyavskyy, \href{https://doi.org/10.4171/PRIMS/55-1-2}{\emph{On the cluster nature and quantization of geometric $R$-matrices}}, Publ. Res. Inst. Math. Sci. \textbf{55} (2019), no.~1, 25--78.

\bibitem[Mil17]{MilneAG} J.~S.~Milne, \href{https://www.jmilne.org/math/Books/iag.html}{\emph{Algebraic Groups}}, Cambridge University Press, 2017.

\bibitem[Nak21]{NakanishiSync} T.~Nakanishi, \href{https://doi.org/10.1112/jlms.12402}{\emph{Synchronicity phenomenon in cluster patterns}}, J.~Lond. Math. Soc. (2) \textbf{103} (2021), 1120--1152.

\bibitem[NZ12]{NZ} T.~Nakanishi and A.~Zelevinsky, \href{https://arxiv.org/abs/1101.3736}{\emph{On tropical dualities in cluster algebras}}, Contemp. Math. \textbf{565} (2012), 217--226.

\bibitem[OSS03]{OSSVirtual} M.~Okado, A.~Schilling, and M.~Shimozono, \href{https://arxiv.org/abs/math/0209082}{\emph{Virtual crystals and Kleber's algorithm}}, Comm. Math. Phys. \textbf{238} (2003), 187--209.

\bibitem[Qin24]{QinBases} F.~Qin, \href{https://doi.org/10.4171/JEMS/1308}{\emph{Bases for upper cluster algebras and tropical points}}, J. Eur. Math. Soc. \textbf{26} (2024), no.~4, 1255--1312.

\bibitem[QY26]{GroupQY} F.~Qin and M.~Yakimov, \href{https://arxiv.org/abs/2504.05134v3}{\emph{Partially compactified quantum cluster structures on simple algebraic groups and the full Berenstein--Zelevinsky conjecture}}, J.~Eur. Math. Soc. (JEMS), to appear, arXiv:2504.05134v3 (2026).

\bibitem[Sco06]{ScottGrassmannian} J.~S.~Scott, \href{https://arxiv.org/abs/math/0311148}{\emph{Grassmannians and cluster algebras}}, Proc. London Math. Soc. (3) \textbf{92} (2006), 345--380.

\bibitem[SW21]{GroupSW} L.~Shen and D.~Weng, \href{https://doi.org/10.1017/fms.2021.59}{\emph{Cluster structures on double Bott--Samelson cells}}, Forum Math. Sigma \textbf{9} (2021), Paper No.~e66.

\bibitem[Spe13]{Speyer} D.~E.~Speyer, \href{https://arxiv.org/abs/1305.6867}{\emph{An infinitely generated upper cluster algebra}}, arXiv:1305.6867 (2013).
\bibitem[Ste65]{SteinbergRegular} R.~Steinberg, \href{https://doi.org/10.1007/BF02684397}{\emph{Regular elements of semi-simple algebraic groups}}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{25} (1965), 49--80.

\bibitem[Wen20]{WengDT} D.~Weng, \href{https://arxiv.org/abs/1611.04186}{\emph{Donaldson--Thomas transformation of double Bruhat cells in semisimple Lie groups}}, Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{53} (2020), 353--436.
\end{thebibliography}
\makeatletter
\renewcommand{\@biblabel}[1]{\textup{[#1]}\hfill}
\makeatother

\end{document}